\documentclass[11pt]{amsart}
\usepackage[margin=1.15in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{url}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={A residually finite Kazhdan group with fixed points on finite-dimensional CAT(0) spaces, and vector buildings as Hadamard targets},pdfauthor={Tejasvi Singh Tomar}}

\providecommand{\N}{\mathbb{N}}
\providecommand{\Z}{\mathbb{Z}}
\providecommand{\Q}{\mathbb{Q}}
\providecommand{\R}{\mathbb{R}}
\providecommand{\C}{\mathbb{C}}
\providecommand{\F}{\mathbb{F}}
\providecommand{\E}{\mathbb{E}}
\providecommand{\V}{\mathcal{V}}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\Fix}{Fix}
\DeclareMathOperator{\gdim}{gdim}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\Cay}{Cay}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\PGL}{PGL}
\DeclareMathOperator{\PSL}{PSL}
\DeclareMathOperator{\Sp}{Sp}
\DeclareMathOperator{\EL}{EL}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Log}{Log}
\DeclareMathOperator{\Lip}{Lip}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\spn}{span}
\DeclareMathOperator{\Gr}{Gr}
\DeclareMathOperator{\arsinh}{arsinh}

\providecommand{\Had}{\mathrm{Had}}
\providecommand{\ip}[2]{\langle #1,#2\rangle}
\providecommand{\one}{\mathbf{1}}
\providecommand{\Gb}{\overline{\Gamma}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{question}[theorem]{Question}
\newtheorem*{theoremA}{Theorem A}
\newtheorem*{theoremAprime}{Theorem A$'$}
\newtheorem*{theoremB}{Theorem B}
\newtheorem*{corollaryC}{Corollary C}
\newtheorem*{theoremD}{Theorem D}
\newtheorem*{theoremE}{Theorem E}
\newtheorem*{theoremF}{Theorem F}
\newtheorem*{theoremG}{Theorem G}
\newtheorem*{theoremH}{Theorem H}
\newtheorem*{theoremI}{Theorem I}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\title[Fixed points in finite dimension and vector buildings]{A residually finite Kazhdan group with fixed points on finite-dimensional CAT(0) spaces, and vector buildings as Hadamard targets}
\author{Tejasvi Singh Tomar}
\date{}

\begin{document}

\begin{abstract}
For every large prime $p$ we construct an infinite, finitely generated, residually-$p$, $p$-torsion group with property (T) that fixes a point in every isometric action on a complete CAT(0) space of finite geometric dimension; it is a Golod--Shafarevich quotient of a Kazhdan group of Ershov and Jaikin-Zapirain. Assuming two recent preprints, we show that an infinite, finitely presented, residually finite, periodic Steinberg group with property (T) has the same fixed-point property. We also show that a box space of either group coarsely embeds into a CAT(0) space only if the group acts metrically properly on a complete CAT(0) space, necessarily of infinite geometric dimension, and that Kazhdan expanders of $\mathrm{EL}_n$ over function fields have Poincar\'e constants of the largest possible order against vector buildings of unbounded rank over a finite field; and we answer two questions of Eskenazis, Mendel and Naor. Finally, we show that the Izeki--Nayatani invariant vanishes for every complete CAT(0) space whose spaces of directions are CAT(1) $2$-spheres, for instance every CAT(0) piecewise Euclidean $3$-manifold with finitely many shapes; we bound it explicitly for quantitatively tripod-free spaces of geometric dimension at most $3$; and we show that inserting a spherical lune along a geodesic of length $\pi$ in a piecewise spherical CAT(1) $2$-sphere preserves the CAT(1) condition.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{Fixed points in finite dimension}\label{subsec:intro-fixed}
Which infinite finitely generated groups fix a point whenever they act isometrically on a complete CAT(0) space? Since Hilbert spaces are such spaces, these groups have Kazhdan's property~(T). Restricting the dimension of the space makes the question tractable and connects it with torsion. Norin, Osajda and Przytycki proved, under mild hypotheses on the complex, that finitely generated torsion groups fix a point in every action on a $2$-dimensional CAT(0) complex. They conjectured that a finitely generated group acting without a fixed point on a finite-dimensional CAT(0) complex contains an element of infinite order~\cite[Conjecture~1.5]{NOP22}; the groups of Theorems~A and~A$'$ below are consistent with this conjecture. Our first result produces a residually finite group with property~(T) that fixes a point in every isometric action on a complete CAT(0) space of finite dimension. We measure dimension by Kleiner's geometric dimension~\cite{Kleiner99}, which is at most the covering dimension and equals the usual dimension for polyhedral complexes.

\begin{theoremA}[Theorem~\ref{thm:A}]
Let $d\ge9$ and let $p>(d-1)^2$ be a prime. The group $G(K_d,\F_p)=\langle x_1,\dots,x_d\mid x_i^p,\ [x_i,x_j,x_i]\ (i\ne j)\rangle$ has an infinite, residually-$p$, $p$-torsion quotient $\Gb$ with property~(T) such that every isometric action of $\Gb$ on a complete CAT(0) space of finite geometric dimension has a global fixed point.
\end{theoremA}

Property~(T) of $G(K_d,\F_p)$ and the Golod--Shafarevich inequality for it are due to Ershov and Jaikin-Zapirain~\cite[Proposition~7.4]{EJZ10}, and the passage to an infinite residually-$p$ torsion quotient is Ershov's~\cite[Proposition~8.4]{Ershov08}. For each fixed $n$, Golod's nilpotency relators~\cite{Golod64,Golod68}, \cite[Theorem~3.3]{Ershov12} make every subgroup generated by $n+1$ elements finite, and a Helly theorem for convex sets then provides fixed points in dimension $n$. Applied to $G(K_d,\F_p)$ with $d$ large compared with $n$, this yields residually-$p$ torsion Kazhdan groups with fixed points in dimension at most $n$ (Remark~\ref{rem:fixedpoint-scope}). Theorem~A gives one group that works for all $n$ at once. Golod's relators cannot be imposed for all $n$ at once on the generators $x_i$. Instead, for each $n$ we impose them on a generating set of a finite-index subgroup whose generators have large degree in the Zassenhaus filtration. The Golod--Shafarevich weight of these relators is then small. The Helly step uses the topological Helly theorem of Kleiner and Caprace--Lytchak~\cite{Kleiner99,CL10} for geometric dimension, which is the notion of dimension that passes to ultralimits; Theorem~B below requires this.

Theorem~A has a finitely presented variant. It assumes the results~\ref{S:basis}--\ref{S:kernel} of the preprints~\cite{OpenAIper,OpenAIrf}, which construct the group and prove its algebraic properties (Section~\ref{subsec:fp}).

\begin{theoremAprime}[Theorem~\ref{thm:Aprime}]
Let $R$ be the finitely presented graded $\F_2$-algebra of~\cite{OpenAIper,OpenAIrf}, in which every square matrix over the augmentation ideal is nilpotent. The Steinberg group $\Delta=\mathrm{St}_{12}(R)$ is infinite, finitely presented, residually finite and periodic, and has property~(T)~\cite{OpenAIper,OpenAIrf}. Every isometric action of $\Delta$ on a complete CAT(0) space of finite geometric dimension has a global fixed point. Every such action of the finite-index subgroup $\Delta_2=\ker(\Delta\to\mathrm{St}_{12}(\F_2))$, the map being induced by the augmentation, also has a global fixed point; $\Delta_2$ is residually a finite $2$-group, and every element of $\Delta_2$ has $2$-power order.
\end{theoremAprime}

Its proof rests on a feature of $R$ established in~\cite{OpenAIrf}: for arbitrarily large odd $L$, long nonzero words carry start and end phases in $\Z/L$, which must match in nonzero products. Through an analogue of the homomorphism~(6.3) of~\cite{OpenAIrf}, these phases embed the subgroup of $\EL_{12}(R)$ generated by elementary matrices with long entries into $\EL_{12L}(R)$, so that suitable root generators lie on a single cycle through the $12L$ coordinates. Any $12L-1$ of them are then simultaneously upper unitriangular in a suitable ordering of the coordinates and generate a finite group, and a Helly theorem gives a fixed point in geometric dimension $12L-2$. Without phases the same argument gives only dimension~$10$, as in the cyclic argument of~\cite{Farb09,Bridson25}; for the image $\EL_{12}(R)$ this is also a theorem of Ye~\cite[Theorem~1.1]{Ye20}. Fixed points on trees, Hilbert spaces and finite-dimensional CAT(0) cube complexes follow from property~(T). Assuming the every-prime analogues of~\cite{OpenAIper,OpenAIrf} by Douglas and Mghirbi~\cite{DM26}, the same proof applies at every prime (Remark~\ref{rem:allprimes}).

Earlier examples with this fixed-point property are amenable, have no nontrivial finite quotients, or are not known to have infinitely many. Arzhantseva, Bridson, Januszkiewicz, Leary, Minasyan and \'Swi\k{a}tkowski~\cite{ABJLMS09} construct finitely generated groups, which can be chosen simple, periodic and Kazhdan, fixing a point in every action on a finite-dimensional mod-$p$ acyclic space. They have no nontrivial finite quotients, since no nontrivial finite group has this property; hence a nontrivial residually finite group never has it. The simple groups of Petrosyan~\cite{Petrosyan26} and the finitely presented group of Chatterji and Kassabov~\cite{CK09}, which fixes a point in simplicial actions on uniformly locally finite CAT(0) cell complexes, also have no nontrivial finite quotients. The infinite finitely presented simple amenable group of~\cite{OpenAIsimple}, combined with~\cite[Corollary~4.5]{HIJKW26}, gives a finitely presented example without nontrivial finite quotients. Izeki and Karlsson~\cite{IK26} prove that finitely generated torsion groups of subexponential growth, such as the Grigorchuk groups~\cite{Grigorchuk84}, fix a point in every complete CAT(0) space of finite dimension; these groups are residually finite but amenable, and hence do not have property~(T). Lupini~\cite{Lupini26}, starting from the construction of~\cite{OpenAIhyp}, obtains infinite torsion-free hyperbolic groups that fix a point in every action on a complete CAT(0) space, of any dimension; whether they have infinitely many finite quotients is not known. Residually finite Kazhdan groups were known to fix points in more restricted settings. Every group with property~(T) fixes a point in every action on a finite-dimensional CAT(0) cube complex~\cite{NR97}, and $\SL_n(\Z)$, $n\ge3$, fixes a point in every action by semisimple isometries on a complete CAT(0) space of finite dimension, and in every cellular action on a finite-dimensional piecewise Euclidean CAT(0) complex with finitely many shapes~\cite[Proposition~9.2 and Corollary~9.3]{Bridson25}. Bridson's lower bounds on the fixed-point dimension of $\SL_n(\Z)$ and of $\mathrm{Aut}(F_n)$~\cite[Proposition~9.4 and Theorem~A]{Bridson25}, combined with property~(T) of $\mathrm{Aut}(F_n)$ for $n\ge5$~\cite{KNO19,KKN21}, give residually finite Kazhdan groups with fixed points up to a dimension that grows with $n$. For semisimple actions there are also the finitely presented residually finite groups of Bridson~\cite{Bridson24}, which fix a point in every semisimple isometric action on a complete CAT(0) space of dimension at most a prescribed~$d$, and Thompson's group $T$ and its generalisations $T_n$, which are finitely presented and fix a point in every semisimple isometric action on a complete CAT(0) space of finite dimension~\cite{Kato19,Kato23}; the groups $T$ and $T_n$ are simple, hence not residually finite. Fixed-point theorems for locally elliptic actions, in which every element has a bounded orbit, form a closely related topic~\cite{LV20,HO21,Schillewaert26}. To our knowledge, $\Gb$ and $\Delta$ are the first residually finite groups with property~(T) known to fix a point in every isometric action on a complete CAT(0) space of finite geometric dimension, not only on polyhedral complexes, and $\Delta$ and $\Delta_2$ are the first infinite, finitely presented, residually finite groups with this property.

Two consequences concern the finite quotients of $\Gb$ and the question, recorded as Question~19 (second part) of~\cite{EMN19}, whether some expander family fails to coarsely embed into every CAT(0) space.

\begin{theoremB}[Theorem~\ref{thm:B}]
For each $n$ there is a constant $C_n$ such that, for every finite quotient $Q$ of $\Gb$, every isometric action of $Q$ on a complete CAT(0) space $Y$ of geometric dimension at most $n$, and every $y\in Y$,
\[
\max_{g\in Q}d(y,gy)^2\le8C_n\sum_{i=1}^dd(y,x_iy)^2.
\]
In particular, no family of finite quotients of $\Gb$ of unbounded order admits uniformly equivariant coarse embeddings into complete CAT(0) spaces of bounded geometric dimension.
\end{theoremB}

Some Cayley expanders, such as the Ramanujan graphs of Lubotzky, Phillips and Sarnak, do admit such embeddings into $2$-dimensional CAT(0) spaces (Remark~\ref{rem:sharp}), so Theorem~B does not follow from expansion alone. Theorem~B and Corollary~C below also hold for the group $\Delta$ of Theorem~A$'$ (Theorem~B$'$ and Corollary~C$'$, stated as Corollary~\ref{cor:BCprime}). Its finite quotients $\mathrm{St}_{12}(R/R_{\ge d})$ are explicit, and they form an expander family with respect to any finite generating set.

\begin{corollaryC}[Corollary~\ref{cor:C}]
If a box space of $\Gb$ coarsely embeds into a CAT(0) space, then $\Gb$ acts metrically properly on a complete CAT(0) space, and every complete CAT(0) space admitting such an action has infinite geometric dimension.
\end{corollaryC}

The first statement is a special case of a theorem of Mimura and Sako~\cite{MS19}.

Two further statements concern the hypothesis of finite geometric dimension. Proposition~\ref{prop:telescopic} shows that extending Theorem~A to spaces of finite telescopic dimension in the sense of~\cite{CL10} is equivalent to proving the fixed-point property for all complete CAT(0) spaces. Under two assumptions stated in Remark~\ref{rem:conditional}, no infinite, finitely generated, residually finite group fixes a point in every isometric action on a complete CAT(0) space.

\subsection{Questions of Eskenazis, Mendel and Naor}\label{subsec:intro-emn}
In~\cite{EMN25}, Eskenazis, Mendel and Naor study nonlinear Poincar\'e inequalities over CAT(0) spaces and ask several questions. We answer Questions~4.9 and~4.18 by arguments not contained in~\cite{EMN25}; for Question~4.9, the public research log~\cite{GHvpvnp} contains the key embedding over~$\F_2$ (see the discussion after Theorem~E). Answers to Questions~4.10 and~4.13 follow quickly from their constructions, and we also answer the latter in a stronger form, with Markov type~$2$. Blumenthal's theorem says that a geodesic space satisfying both the CAT(0) inequality and its reverse, the defining inequality of Alexandrov spaces of nonnegative curvature, is a convex subset of a Hilbert space. Eskenazis, Mendel and Naor showed that the $\frac12$-snowflake of a union of high-girth expanders embeds bi-Lipschitzly into both kinds of spaces but does not coarsely embed on average into Hilbert space~\cite[Theorem~4.6]{EMN25}. They asked for isometric embeddings (Question~4.9) and for geodesic examples (Question~4.10).

\begin{theoremD}[Theorem~\ref{thm:D}]
For every prime power $q$, the space of finitary matrices over $\F_q$ with the metric $\sqrt{2\rank(A-B)}$ embeds isometrically into a complete CAT(0) space and into an Alexandrov space of nonnegative curvature, but it does not coarsely embed on average into Hilbert space or into any $L_p$, $1\le p<\infty$.
\end{theoremD}

\begin{theoremE}[Theorem~\ref{thm:E}]
There are geodesic metric spaces, including proper ones, that embed bi-Lipschitzly into a CAT(0) space and into an Alexandrov space of nonnegative curvature, have sharp metric cotype $2$, Enflo type $2$ and Markov type $2$, and do not coarsely embed on average into Hilbert space.
\end{theoremE}

The CAT(0) embedding is the substantial part of Theorem~D, since the half-snowflake of every metric space embeds isometrically into an Alexandrov space of nonnegative curvature~\cite[\S1.4.1]{EMN19}. For $q=2$ and matrices of a fixed size $N$, \cite{GHvpvnp} gives this embedding, into the Bruhat--Tits building of $\GL_{2N}(\F_2((t)))$, together with a Poincar\'e-type bound, uniform in $N$, for Hilbert-space-valued maps on the rank-one Cayley graph of $M_N(\F_2)$; an equivalent embedding, into the building of $\SL_{2N}(\F_2((t)))$, also appears in~\cite{Stapleton26}. Theorem~D extends the embedding to every finite field and to the single infinite space of finitary matrices, shows that this space does not coarsely embed on average into any $L_p$, $1\le p<\infty$, and gives a negative answer to Question~4.9. Theorem~E answers Question~4.10 negatively and Question~4.13 positively. The negative answer to Question~4.10 is a short corollary of~\cite[Theorem~4.6]{EMN25} and of the edge-bulging lemma of~\cite[Lemma~5.14]{EMN25}, applied to geodesic targets. It also applies to our space of Theorem~D. Question~4.13 asks for sharp metric cotype $2$ and Enflo type $2$. This literal form follows from known facts, since every CAT(0) space has Enflo type $2$~\cite[Table~1]{EMN19}, \cite[Remark~4.1]{Naor14}, \cite{Ohta09b} (see Remark~\ref{rem:enflo}). Theorem~E also gives Markov type $2$, which fails for CAT(0) spaces in general. Together, Theorems~D and~E show that Blumenthal's theorem fails if either of its two hypotheses is omitted, even for the weaker conclusion of coarse embeddability on average.

\begin{theoremF}[Theorem~\ref{thm:F}]
Let $X$ be a CAT(0) space, $G$ a finite connected regular graph and $p,q\in[1,\infty)$. Then $\gamma_p(G,X)\le C_{p,q}\gamma_q(G,X)^{\max(1,p/q)}$, where $C_{p,q}$ depends only on $p$ and $q$.
\end{theoremF}

This answers Question~4.18 of~\cite{EMN25} positively, with the exponents of the Banach case~\cite{Matousek97,BLMN05,Mimura15,Cheng16,dLdlS21}. For arbitrary metric targets, Altschuler, Dodos, Tikhomirov and Tyros proved an extrapolation with constants depending on the degree and the Cheeger constant of $G$~\cite{ADTT}. For CAT(0) targets Theorem~F removes this dependence. We follow the tangent-cone argument of~\cite[\S8]{EMN25}, with one further ingredient: the tangent cone of $X$ at the barycentre of a configuration satisfies the Poincar\'e inequalities of $X$, so that we can apply radial power maps of that cone to pass between the two exponents in either direction.

\subsection{Vector buildings as Hadamard targets}\label{subsec:intro-vb}
For a field $k$, the vector building $\V(k^M)$ is the Euclidean cone over the spherical building of $\GL_M(k)$. Its points are weighted flags in $k^M$. Lemma~\ref{lem:dist} computes the distance between two weighted flags from their jump values and the dimensions of the intersections of their subspaces, and we derive the isometric embedding of Theorem~D from this formula. Over a fixed finite field and with $M\to\infty$, some expanders with property~(T) have unbounded Poincar\'e constants with respect to these spaces. For the Cayley graphs of $\SL_3(\F_2[x]/(f))$ with respect to $e_{ij}(1)$ and $e_{ij}(x)$, a lower bound $(3/8)\log_2|\SL_3(\F_2[x]/(f))|-5$ against half-snowflaked rank metrics, and hence against Bruhat--Tits buildings over $\F_2((t))$, is Theorem~M2 of~\cite[\S5.2]{GHmiddle}; remarks there assert, without separate proofs, extensions to odd characteristic and to $\SL_n$. Theorem~G(i) below improves this bound to order $\log^2|\SL_3(\F_2[x]/(f))|$, with proofs for every $n\ge3$ and every prime $p$; parts~(ii) and~(iii) are new. Recall that $\gamma_{\Had}(G)$ is the largest Poincar\'e constant of $G$ over all complete CAT(0) spaces. Eskenazis, Mendel and Naor ask whether Hadamard expanders exist, that is, infinite families of bounded-degree graphs along which $\gamma_{\Had}$ stays bounded~\cite[Question~4.17]{EMN25} (see also~\cite{EMN19,MN15}).

\begin{theoremG}[Theorem~\ref{thm:shiftflag}, Corollaries~\ref{cor:ff} and~\ref{cor:ur}, Theorem~\ref{thm:allff}]
\begin{enumerate}[label=(\roman*)]
\item For $n\ge3$ and $f\in\F_p[t]$ irreducible of degree $D\ge2$, the Cayley graphs of $\SL_n(\F_p[t]/(f))$ with respect to the elementary matrices $e_{ij}(\pm1)$ and $e_{ij}(\pm t)$ form a family of super-expanders with
\[
\gamma_{\Had}\ge\tfrac n3D(D+1)-2(D-1),
\]
which is of order $\log^2|V|$.
\item The same order $\log^2|V|$ holds for congruence quotients modulo primes of $\SL_N(O_S)$, $N\ge3$, and of $\Sp_{2N}(O_S)$, $N\ge2$, for every global function field, every nonempty finite set $S$ of places and every finite generating set.
\item The Cayley graphs of $\SL_{3k}(\F_p)$ with respect to the block elementary matrices $e_{ij}(I)$, $e_{ij}(\sigma)$ and $e_{ij}(E_{11})$, where $\sigma\in M_k(\F_p)$ is the cyclic shift, form an expander family by Kassabov's method~\cite{Kassabov07}, and they have $\gamma_{\Had}\gtrsim\log|V|$.
\end{enumerate}
\end{theoremG}

We prove the lower bounds of Theorem~G with weighted flags built from filtrations that are almost invariant under the generators, such as the degree filtration of $\F_p[t]/(f)$; Lubotzky and Zelmanov used this near-invariance in their work on dimension expanders~\cite{LZ08}. Super-expansion in (i) follows from de la Salle's strong Banach property~(T) for $\SL_n(\F_p[t])$~\cite[Theorem~1.4]{dlS19} together with Lafforgue's argument~\cite{Lafforgue08}.

We also relate Poincar\'e constants against vector buildings to dimension expanders, and treat coefficient algebras of polynomial growth and quotient cubes of codes. For an irreducible module $V$, Theorem~\ref{thm:bridge} shows that the orbit ratios on $\V(V)$ are bounded if and only if $V$ and $V^*$ are dimension expanders. Quantitatively, $1/(2\varepsilon)\le\sup R\le288|S|/\varepsilon^2$, where $\varepsilon\le1$ is the smaller of the dimension-expansion constants of $V$ and $V^*$, and the exponent $2$ is sharp (Remark~\ref{rem:exp2}). Let $R$ be a coefficient algebra of polynomial growth, such as $\F_q[x,y]$, or of subexponential growth, such as the group algebra $\F_q[\Lambda]$ of the Grigorchuk group $\Lambda$ with $q$ odd. For the finite quotients of $\EL_n(R)$ acting on $W^n$, with $W$ simple of dimension $D\to\infty$, Theorem~\ref{thm:bridge} shows that these expanders are not Hadamard expanders, and weighted flags of Krylov subspaces improve the rate obtained in this way to $\gamma_{\Had}\gtrsim D^{2/m}/(\log D)^2$ for growth of degree $m$ (Theorem~\ref{thm:polygrowth}). For quotient cubes of codes we give a Schur-product criterion (Theorem~\ref{thm:schur}), which yields asymptotically good codes whose quotient cubes satisfy $\gamma_H<2$ and $\gamma_{\Had}\ge n/756-1$ (Corollary~\ref{cor:AG}); this answers negatively, for these codes, Question~22 of~\cite{EMN19}.

Both positive characteristic and unbounded rank are needed for such lower bounds. Vector buildings of characteristic $0$ satisfy $\gamma\le2\gamma_H$ (Theorem~\ref{thm:dichotomy}), and Euclidean buildings of bounded dimension satisfy $\gamma\le C(n)\gamma_H$ for every thickness (Theorem~\ref{thm:boundedrank}). The order of growth in the rank is determined by the following result.

\begin{theoremH}[Theorem~\ref{thm:distortion}]
The Euclidean distortion and the radial distortion of $\V(k^n)$ are at most $2n$ for every field $k$, and at least $cn$ for every field of positive characteristic, with $c>0$ absolute. For the Bruhat--Tits building $Y$ of $\PGL_n$ over a discretely valued field with residue field of positive characteristic, $\sup_G\gamma(G,Y)/\gamma_H(G)$ is of order $n^2$.
\end{theoremH}

This corrects the explicit bounds of~\cite[Proposition~4.4]{IKN12}, which assert radial distortion $O(\sqrt n)$ and an upper bound on the Izeki--Nayatani invariant $\delta$ of the form $1-\delta\gtrsim1/n$ for the tangent cones of the buildings of $\PGL_{n+1}(\Q_r)$. Remark~\ref{rem:IKN} discusses the correction and explains why the fixed-point theorem of~\cite{IKN12} for random groups acting on buildings of bounded rank is unaffected. \cite[\S3.3(a)]{GHideas} observes that the Izeki--Nayatani invariant of the buildings of $\GL_n(\F_2((t)))$ tends to $1$ as $n\to\infty$, with $1-\delta\le4/(N-1)$ for $\GL_{2N}$, through the rank-one Cayley graphs of $M_N(\F_2)$, which have unbounded degree and Poincar\'e constants of order $N$ against these buildings. This paper contributes the orders $n$ and $n^2$ in Theorem~H (the latter attained by bounded-degree graphs), the distortion bounds, and the correction of~\cite{IKN12}. In the other direction, Theorem~\ref{thm:tripodfree} bounds the Izeki--Nayatani invariant of quantitatively tripod-free Hadamard spaces of geometric dimension at most~$3$ by an explicit constant depending only on the tripod parameter, without the precompactness assumption of~\cite{Toyoda10}. Corollary~\ref{cor:spheres} shows that it vanishes when every space of directions is a CAT(1) $2$-sphere. The proof uses Schlenker's convex surfaces to build Hadamard manifolds whose asymptotic cones are the Euclidean cones over smooth $2$-spheres of curvature less than $1$ with closed geodesics longer than $2\pi$ (Proposition~\ref{prop:filling}), and passes to arbitrary CAT(1) $2$-spheres by smoothing (Theorem~\ref{thm:spheres}). If all closed geodesics of a CAT(1) $2$-sphere are longer than $2\pi$, its Euclidean cone is the asymptotic cone of a single Hadamard manifold, by the realization theorem of~\cite{PaperH} (Corollary~\ref{cor:singlecone}). Together with the fixed-point criterion of Izeki and Nayatani~\cite{IN05}, Corollary~\ref{cor:spheres} shows that groups acting properly and cocompactly on thick $\tilde A_2$ buildings fix a point in every isometric action on a Hadamard space all of whose spaces of directions are CAT(1) $2$-spheres (Corollary~\ref{cor:A2}). Motivated by the case of dimension~$4$, Theorem~\ref{thm:lune} shows that inserting a spherical lune along a geodesic of length~$\pi$ in a piecewise spherical CAT(1) $2$-sphere keeps it CAT(1).

\subsection{Coarse embeddings in positive characteristic}
The orbit maps that witness Theorem~G are coarse embeddings.

\begin{theoremI}[Theorem~\ref{thm:coarse}]
Let $\Gamma=\mathbf G(K)\cap\SL_M(O_S)$ be a finitely generated $S$-arithmetic group over a global function field $K$. Then the box space of congruence quotients of $\Gamma$ coarsely embeds into a complete CAT(0) space, for every finite generating set.
\end{theoremI}

This includes the super-expanders of Theorem~G(i), which come from the non-uniform lattices $\SL_n(\F_p[t])$. Consequently, congruence quotients of $S$-arithmetic groups in positive characteristic do not answer Question~19 of~\cite{EMN19}. For the families of Theorem~G(i) with $n=3$ the compression of the orbit maps is of order $\sqrt s$, and this is optimal for these maps (Corollary~\ref{cor:dls}).

\subsection{Dependence and organisation}\label{subsec:intro-dep}
Theorem~A$'$ and the results of Section~\ref{subsec:fp} other than Lemma~\ref{lem:STV}, namely Lemmas~\ref{lem:phase}--\ref{lem:walks}, Proposition~\ref{prop:fpindex} and Corollary~\ref{cor:BCprime}, assume the results of the preprints~\cite{OpenAIper,OpenAIrf} listed as~\ref{S:basis}--\ref{S:kernel} in Section~\ref{subsec:fp}, and so do the statements about $\Delta$ in Remark~\ref{rem:fpcontext}(b),(c). Remark~\ref{rem:allprimes} assumes the results of the preprint~\cite{DM26} listed there, together with~\ref{S:kernel}. Remark~\ref{rem:conditional} assumes Theorem~7.1 of the preprint~\cite{OpenAItapes} and the variable-count Weak Exponential Time Hypothesis. All other results are unconditional. The groups of~\cite{Lupini26,OpenAIhyp,OpenAIsimple} serve only as points of comparison.

Section~\ref{sec:prelim} collects facts on CAT(0) spaces, geometric dimension and Poincar\'e constants. Section~\ref{sec:fixed} proves Theorems~A, A$'$ and~B and Corollary~C. Section~\ref{sec:vb} introduces vector buildings, Section~\ref{sec:emn} proves Theorems~D, E and~F, and Section~\ref{sec:targets} proves Theorems~G and~H and the results on quotient cubes, dimension expanders, coefficient algebras of polynomial growth, tripod-free targets and spheres of directions. Section~\ref{sec:coarse} proves Theorem~I, and Section~\ref{sec:open} lists open problems. Appendix~\ref{app:lean} summarises a partial formalisation of the paper in Lean.
\section{Preliminaries}\label{sec:prelim}

\subsection{CAT(0) spaces and fixed points}
We follow~\cite{BH}, and metric spaces are assumed nonempty. A \emph{Hadamard space} is a complete CAT(0) space. An isometric action of a group $\Gamma$ on a metric space $X$ is \emph{metrically proper} if $\{g\in\Gamma: d(x,gx)\le r\}$ is finite for every $x\in X$ and $r\ge0$. For an isometry $g$ of a Hadamard space $X$, the set $\Fix(g)$ is closed and convex. We use two standard facts~\cite[Proposition~II.2.7 and Corollary~II.2.8]{BH}.

\begin{enumerate}[label=(F\arabic*),leftmargin=*]
\item\label{F:circ} Every nonempty bounded subset $Y$ of a Hadamard space has a unique circumcentre. Consequently, if a group acting isometrically on a Hadamard space has a bounded orbit, then it has a fixed point. In particular, every finite group of isometries of a Hadamard space has a fixed point.
\item\label{F:fi} If a subgroup of finite index in $\Gamma$ fixes a point $x$, then the orbit $\Gamma x$ is finite, so $\Gamma$ has a fixed point by~\ref{F:circ}.
\end{enumerate}

Bounded closed convex subsets of a Hadamard space have the finite intersection property: if every finite subfamily of a family of such sets has nonempty intersection, then so does the whole family~\cite[proof of Theorem~B]{LS97}, \cite[Theorem~14]{Monod06}.

\subsection{Geometric dimension}
Kleiner~\cite{Kleiner99} defines the \emph{geometric dimension} $\gdim X$ of a space with an upper curvature bound inductively: discrete spaces have dimension $0$, and $\gdim X=\sup_{x\in X}(\gdim S_xX+1)$, where $S_xX$ is the space of directions at $x$. We use the following facts.
\begin{enumerate}[label=(G\arabic*),leftmargin=*]
\item\label{G:top} $\gdim X$ is the supremum of the topological dimensions of the compact subsets of $X$~\cite[Theorem~A]{Kleiner99}. Hence $\gdim X$ is at most the covering dimension of $X$, and a CAT(0) polyhedral complex of dimension $n$ has geometric dimension $n$.
\item\label{G:scale} $\gdim(X,\lambda d)=\gdim(X,d)$ for $\lambda>0$, since spaces of directions do not change under rescaling. Convex subsets of $X$ have geometric dimension at most $\gdim X$~\cite[\S2.1]{CL10}.
\item\label{G:ultra} If $(X_i,x_i)$ are pointed CAT(0) spaces of geometric dimension at most $n$, then every ultralimit $\lim_\omega(X_i,x_i)$ has geometric dimension at most $n$~\cite[Lemma~11.1]{Lytchak05}, quoted in~\cite[\S2.1]{CL10}. A self-contained alternative is the characterisation of $\gdim X\le n$ by Jung's inequality~\cite[Theorem~1.3]{CL10}. Its proof shows that if $\gdim X>n$, then Jung's inequality fails for some set of $n+2$ points. Jung's inequality for finite sets passes to ultralimits.
\item\label{G:helly} (Topological Helly theorem~\cite[Lemma~2.2]{CL10}, a consequence of~\cite[Proposition~5.3]{Kleiner99}.) Let $X$ be a CAT(0) space with $\gdim X\le n$, and let $U_1,\dots,U_k$ be open convex subsets. If every subfamily of at most $n+1$ of them has a common point, then $U_1\cap\dots\cap U_k\neq\emptyset$.
\end{enumerate}

\subsection{Ultralimits}
Fix a nonprincipal ultrafilter $\omega$ on $\N$. For pointed metric spaces $(X_i,x_i)$ the ultralimit $X_\omega=\lim_\omega(X_i,x_i)$ consists of the sequences $(y_i)$ with $\sup_i d(y_i,x_i)<\infty$, modulo $d_\omega((y_i),(z_i))=\lim_\omega d(y_i,z_i)=0$. It is complete~\cite[Lemma~I.5.53]{BH}, and an ultralimit of CAT(0) spaces is CAT(0)~\cite[Corollary~II.3.10]{BH}. If a group $\Gamma$ generated by a finite set $S$ acts isometrically on each $X_i$ and $\sup_i\max_{s\in S}d(x_i,sx_i)<\infty$, then $g\cdot[(y_i)]=[(gy_i)]$ is a well-defined isometric action of $\Gamma$ on $X_\omega$.

\subsection{Poincar\'e constants}
Let $G=(V,E)$ be a finite connected regular graph, let $(X,d)$ be a metric space and $p>0$. As in~\cite[Definition~4.14]{EMN25}, $\gamma_p(G,X)$ is the least $\gamma\in[0,\infty]$ such that
\begin{equation}\label{eq:poincare}
\E_{u,v\in V}\,d(f(u),f(v))^p\le\gamma\,\E_{uv\in E}\,d(f(u),f(v))^p\qquad\text{for all }f\colon V\to X,
\end{equation}
where the left side averages over uniform ordered pairs and the right side over uniform edges. We write $\gamma(G,X)=\gamma_2(G,X)$, $\gamma_H(G)=\gamma(G,\R)$ and $\gamma_{\Had}(G)=\sup_X\gamma(G,X)$ over all Hadamard spaces $X$. The constant $\gamma_H(G)$ equals $1/(1-\lambda_2)$ for the second largest eigenvalue $\lambda_2$ of the normalised adjacency operator. For maps into a Hilbert space the constant is $\gamma_H(G)$, by applying~\eqref{eq:poincare} to coordinates. An infinite family of bounded-degree graphs with $\sup\gamma_{\Had}<\infty$ is a \emph{Hadamard expander}~\cite[\S4.3]{EMN25}.

\begin{lemma}\label{lem:poincare-basic}
Let $G=\Cay(Q,S)$ be the Cayley graph of a finite group, with edges $\{g,gs\}$, $s\in S=S^{-1}$.
\begin{enumerate}[label=(\roman*)]
\item If $Q$ acts isometrically on a metric space $X$ and $x\in X$, the orbit map $g\mapsto gx$ has Poincar\'e ratio
\[R(x):=\frac{\E_{g\in Q}d(x,gx)^2}{\E_{s\in S}d(x,sx)^2},\qquad\text{so } \gamma(G,X)\ge R(x)\text{ whenever }R(x)\text{ is defined.}\]
\item $\gamma(G,X)\le|S|\diam(G)^2$ for every metric space $X$.
\item If $(X_i,x_i)$ are pointed metric spaces and $\lambda_i>0$, then
\[
\gamma\bigl(G,\lim\nolimits_\omega(X_i,\lambda_id_i,x_i)\bigr)\le\sup_i\gamma(G,X_i).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(i) $d(gx,hx)=d(x,g^{-1}hx)$, so the pair average is $\E_kd(x,kx)^2$, and $d(gx,gsx)=d(x,sx)$, so the edge average is $\E_sd(x,sx)^2$.

(ii) For $h\in Q$ fix a geodesic word $h=s_1\cdots s_\ell$, $\ell\le\diam(G)$. For each $u$, the triangle inequality and Cauchy--Schwarz along the path $u,us_1,\dots,uh$ give $d(f(u),f(uh))^2\le\ell\sum_{i=1}^\ell d(f(u_i),f(u_is_i))^2$ with $u_i=us_1\cdots s_{i-1}$. Averaging over $u$ (each $u_i$ is then uniform) gives $\E_ud(f(u),f(uh))^2\le\ell^2\max_s\E_ud(f(u),f(us))^2\le\diam(G)^2|S|\,\E_{s}\E_ud(f(u),f(us))^2$. Average over $h$.

(iii) A map $f\colon V\to X_\omega$ is represented by maps $f_i\colon V\to X_i$, and both sides of~\eqref{eq:poincare} are finite sums of squared distances, which are $\omega$-limits of the corresponding sums for $\lambda_id_i$. If the edge energy of $f$ vanishes then $f$ is constant, because $G$ is connected. Otherwise the ratio for $f$ is the $\omega$-limit of the ratios for the $f_i$, which are at most $\sup_i\gamma(G,X_i)$ by scale invariance.
\end{proof}

\subsection{Barycentres and tangent cones}\label{sec:bary}
Let $X$ be a Hadamard space. Every finitely supported probability measure $\mu$ on $X$ has a unique barycentre $b(\mu)$, the minimiser of $z\mapsto\int d(z,y)^2\,d\mu(y)$, and the variance inequality
\begin{equation}\label{eq:variance}
\int d(z,y)^2\,d\mu(y)\ge d(z,b(\mu))^2+\int d(b(\mu),y)^2\,d\mu(y)\qquad(z\in X)
\end{equation}
holds~\cite[Proposition~4.3 and Theorem~4.9]{Sturm03}, see also~\cite[Theorem~6.18 and Proposition~6.19]{EMN25}. The barycentre is $1$-Lipschitz for the Wasserstein-$1$ distance~\cite[Theorem~6.3]{Sturm03}. In particular $d(z,b(\mu))\le\int d(z,y)\,d\mu(y)$ for every $z$. Averaging~\eqref{eq:variance} over $z\sim\mu$ gives
\begin{equation}\label{eq:pairs-var}
\iint d(y,y')^2\,d\mu(y)\,d\mu(y')\ge2\int d(b(\mu),y)^2\,d\mu(y).
\end{equation}

For $b\in X$, the tangent cone $T_bX$ is the Euclidean cone over the space of directions $S_bX$, the completion of the set of directions at $b$ with the Alexandrov angle metric~\cite[Definition~II.3.18]{BH}, see also~\cite[Definition~6.14]{EMN25}. It is a Hadamard space: $S_bX$ is CAT(1) by Nikolaev's theorem~\cite[Theorem~II.3.19]{BH}, so its cone is CAT(0)~\cite[Theorem~II.3.14]{BH}, and the cone is complete because $S_bX$ is~\cite[Proposition~I.5.9]{BH}. The logarithm $\Log_b\colon X\to T_bX$, $\Log_b(x)=(d(b,x),[x]_b)$, satisfies $|\Log_bx|=d(b,x)$, where $|\cdot|$ is the distance to the apex $0$. For $x,y\ne b$, the cone metric gives $d_{T_bX}(\Log_bx,\Log_by)^2=d(b,x)^2+d(b,y)^2-2d(b,x)d(b,y)\cos\angle_b(x,y)$. Let $\lambda[b,x]$ be the point of $[b,x]$ at distance $\lambda d(b,x)$ from $b$. The comparison angle at $b$ of the triangle with vertices $b,\lambda[b,x],\lambda[b,y]$ is nondecreasing in $\lambda$ and tends to $\angle_b(x,y)$ as $\lambda\to0$~\cite[Proposition~II.3.1]{BH}. The Euclidean law of cosines then yields
\begin{equation}\label{eq:tangent-limit}
d_{T_bX}(\Log_bx,\Log_by)=\lim_{\lambda\to0}\lambda^{-1}d(\lambda[b,x],\lambda[b,y])\le d(x,y),
\end{equation}
so $\Log_b$ is $1$-Lipschitz (compare~\cite[Lemma~6.17 and~(64)]{EMN25}).

If $b$ is the barycentre of a finitely supported probability measure $\mu$ on $X$, then the apex is the barycentre of $(\Log_b)_\#\mu$. Indeed, let $z\ne b$ and let $c$ be the geodesic from $b$ to $z$. By the first variation formula~\cite[Corollary~II.3.6]{BH}, the function $t\mapsto\int d(c(t),y)^2\,d\mu(y)$ has right derivative $-2\int_{y\ne b}d(b,y)\cos\angle_b(z,y)\,d\mu(y)$ at $t=0$, and this derivative is nonnegative because $b$ minimises the function. For $v=(s,[z]_b)\in T_bX$ the cone metric then gives
\begin{align*}
\int d_{T_bX}(v,\Log_by)^2\,d\mu(y)&=s^2-2s\int_{y\ne b}d(b,y)\cos\angle_b(z,y)\,d\mu(y)+\int|\Log_by|^2\,d\mu(y)\\
&\ge\int|\Log_by|^2\,d\mu(y).
\end{align*}
The points $(s,[z]_b)$ are dense in $T_bX$ and both sides are continuous in $v$, so the apex minimises $v\mapsto\int d_{T_bX}(v,\Log_by)^2\,d\mu(y)$. It is the barycentre by uniqueness. The statement is~\cite[Proposition~6.20]{EMN25}.

All our upper bounds on Poincar\'e constants come from the following form of the Izeki--Nayatani principle~\cite{IN05}, \cite[Proposition~4.3]{IKN12}.

\begin{lemma}\label{lem:IN}
Let $X$ be a Hadamard space and $K\ge1$. Suppose that for every $b\in X$ there is a map $\iota_b\colon T_bX\to H_b$ into a Hilbert space with $|\iota_b(v)|=|v|$, $\Lip(\iota_b)\le1$ and $|\iota_b(v)-\iota_b(w)|\ge K^{-1}d(v,w)$. Then $\gamma(G,X)\le2K^2\gamma_H(G)$ for every finite connected regular graph $G$.
\end{lemma}

\begin{proof}
Let $f\colon V\to X$, let $b$ be the barycentre of $f_\#(\mathrm{unif}_V)$, and put $F=\Log_b\circ f$ and $g=\iota_b\circ F$. By the preceding paragraph, the barycentre of $F_\#(\mathrm{unif}_V)$ is the apex, so~\eqref{eq:pairs-var} in $T_bX$ gives $\E_{u,v}d(F(u),F(v))^2\ge2\E_v|F(v)|^2$. Hence
\begin{align*}
\E_v|g(v)-\E g|^2&=\tfrac12\E_{u,v}|g(u)-g(v)|^2\ge\tfrac{1}{2K^2}\E_{u,v}d(F(u),F(v))^2\\
&\ge K^{-2}\E_v|F(v)|^2=K^{-2}\E_vd(b,f(v))^2.
\end{align*}
On the other hand $\E_v|g(v)-\E g|^2=\tfrac12\E_{u,v}|g(u)-g(v)|^2\le\tfrac12\gamma_H(G)\E_{uv\in E}|g(u)-g(v)|^2\le\tfrac12\gamma_H(G)\E_{uv\in E}d(f(u),f(v))^2$, since $g$ is $1$-Lipschitz. Finally $\E_{u,v}d(f(u),f(v))^2\le4\E_vd(b,f(v))^2$ by the triangle inequality. The claim follows from the three estimates.
\end{proof}

For a Riemannian Hadamard manifold, $T_bX$ is the Euclidean tangent space and we may take $\iota_b=\mathrm{id}$, so $\gamma(G,X)\le2\gamma_H(G)$.
\section{Fixed points in finite geometric dimension}\label{sec:fixed}

\subsection{Golod--Shafarevich groups}\label{sec:GS}
We recall the facts we need from~\cite[\S2]{Ershov08} and~\cite[\S3]{Ershov12}. Fix a prime $p$ and a finite set $X=\{x_1,\dots,x_d\}$, and let $F=F(X)$ be the free group. The Magnus embedding $x_i\mapsto1+u_i$ embeds $F$ into the group of units of the power series ring $\F_p\langle\!\langle u_1,\dots,u_d\rangle\!\rangle$. For $f\in F\setminus\{1\}$ the \emph{degree} $D(f)\ge1$ is the degree of the lowest nonzero homogeneous term of $f-1$, and $D(1)=\infty$. We write $[a,b]=a^{-1}b^{-1}ab$, $[a,b,c]=[[a,b],c]$, and in general $[t_1,\dots,t_m]=[[t_1,\dots,t_{m-1}],t_m]$ for left-normed commutators. The results below hold for either convention. By~\cite[(2.1)]{Ershov08},
\begin{equation}\label{eq:degree}
D([f,h])\ge D(f)+D(h)\quad\text{and}\quad D(f^p)=p\,D(f).
\end{equation}
The \emph{Zassenhaus filtration} is $D_eF=\{f\in F:D(f)\ge e\}$. For a group $\Gamma=F/N$ one puts $D_e\Gamma=(D_eF)N/N$, which does not depend on the presentation~\cite[\S2.2]{Ershov08}. Since $F/D_eF$ embeds into the units of the finite ring $\F_p\langle\!\langle u\rangle\!\rangle/(u)^e$, the group $\Gamma/D_e\Gamma$ is a finite $p$-group. In particular $D_e\Gamma$ has finite index in $\Gamma$, and it is finitely generated if $\Gamma$ is.

A presentation $\langle X\mid R\rangle$, with $R\subseteq F$ finite or countable, satisfies the \emph{Golod--Shafarevich condition} if
\[
1-|X|\tau+H_R(\tau)<0\quad\text{for some }\tau\in(0,1),\qquad H_R(\tau)=\sum_{r\in R}\tau^{D(r)}.
\]
\begin{theorem}[Golod--Shafarevich; see~{\cite[Theorem~3.1 and the remark preceding it]{Ershov12}}]\label{thm:GS}
If $\langle X\mid R\rangle$ satisfies the Golod--Shafarevich condition, then the pro-$p$ completion of the group $F/\langle\!\langle R\rangle\!\rangle$ is infinite.
\end{theorem}

For $d\ge2$ let $G(K_d,\F_p)=\langle x_1,\dots,x_d\mid x_i^p,\ [x_i,x_j,x_i]\ (i\ne j)\rangle$, with $[a,b,c]=[[a,b],c]$ as above. This is the basic Kac--Moody--Steinberg group of the complete graph $K_d$.

\begin{theorem}[{Ershov--Jaikin-Zapirain~\cite[Proposition~7.4]{EJZ10}}]\label{thm:EJZ}
If $d\ge6$ and $p>(d-1)^2$ is a prime, then $G(K_d,\F_p)$ has property~(T).
\end{theorem}

\subsection{Two lemmas}
\begin{lemma}[Helly's theorem for closed convex sets]\label{lem:helly}
Let $X$ be a Hadamard space with $\gdim X\le n$, and let $C_1,\dots,C_k$ be closed convex subsets of $X$. If every subfamily of at most $n+1$ of them has a common point, then $C_1\cap\dots\cap C_k\ne\emptyset$.
\end{lemma}

\begin{proof}
For each set $B\subseteq\{1,\dots,k\}$ with $|B|\le n+1$ choose a point $w_B\in\bigcap_{i\in B}C_i$, and choose a closed ball $\bar B$ containing all the $w_B$. The sets $C_i'=C_i\cap\bar B$ are nonempty, closed, convex and bounded, and every subfamily of at most $n+1$ of them has a common point. For $\varepsilon>0$, the open neighbourhood $U_i^\varepsilon=\{x:d(x,C_i')<\varepsilon\}$ is convex, because the distance to a convex set is a convex function~\cite[Corollary~II.2.5]{BH}. Every subfamily of at most $n+1$ of the $U_i^\varepsilon$ contains a common point $w_B$, so $\bigcap_iU_i^\varepsilon\ne\emptyset$ by~\ref{G:helly}. Therefore $K_\varepsilon=\bigcap_i\{x:d(x,C_i')\le\varepsilon\}$ is a nonempty bounded closed convex set. The family $(K_\varepsilon)_{\varepsilon>0}$ is decreasing, so it has the finite intersection property, and $\bigcap_{\varepsilon>0}K_\varepsilon\ne\emptyset$ by the finite intersection property of bounded closed convex sets (Section~\ref{sec:prelim}). A point of this intersection lies in every $C_i'$, since the $C_i'$ are closed.
\end{proof}

This is the argument in the proof of~\cite[Lemma~3.1]{CL10}. For covering dimension, a closed-set Helly theorem with complete proofs is in~\cite[Corollary~2.4]{Bridson25}. We need geometric dimension because it is stable under ultralimits~\ref{G:ultra}.

\begin{lemma}\label{lem:nilpotent}
Let $H$ be a group generated by a set $T$, and let $m\ge1$. If every left-normed commutator $[t_1,\dots,t_m]$ with all $t_i\in T$ is trivial, then $H$ is nilpotent of class less than $m$. If moreover $T$ is finite and $H$ is a torsion group, then $H$ is finite.
\end{lemma}

\begin{proof}
Induction on $m$. For $m=1$ the hypothesis says $T=\{1\}$. For $m\ge2$, each $c=[t_1,\dots,t_{m-1}]$ commutes with every $t\in T$, hence with $H=\langle T\rangle$, so $c$ lies in the centre $Z(H)$. In $H/Z(H)$, generated by the image of $T$, all left-normed commutators of length $m-1$ in the generators are trivial, so $H/Z(H)$ is nilpotent of class less than $m-1$ by induction, and $H$ is nilpotent of class less than $m$. A finitely generated nilpotent torsion group is finite, since it is polycyclic and each cyclic factor in a polycyclic series is finite.
\end{proof}

\subsection{The group}
\begin{theorem}\label{thm:A}
Let $d\ge9$ and let $p>(d-1)^2$ be a prime. Then $G(K_d,\F_p)$ has a quotient $\Gb$ with the following properties.
\begin{enumerate}[label=(\roman*)]
\item $\Gb$ is infinite, residually-$p$ and $p$-torsion, and it has property~(T).
\item For every $n\ge1$ there is a subgroup $\Lambda_n\le\Gb$ of finite index, generated by a finite set $S_n$, such that every subset of $S_n$ with at most $n+1$ elements generates a finite subgroup.
\item Every isometric action of $\Gb$ on a complete CAT(0) space of finite geometric dimension has a global fixed point.
\end{enumerate}
\end{theorem}

\begin{proof}
Let $F$ be free on $x_1,\dots,x_d$ and let $R_0=\{x_i^p,[x_i,x_j,x_i]:i\ne j\}$, so that $\Gamma:=G(K_d,\F_p)=F/\langle\!\langle R_0\rangle\!\rangle$. Put $\tau_0=2/d$. All degrees are degrees in $F$.

\emph{Step 1 (the base presentation).} Since $D(x_i^p)=p$ and $D([x_i,x_j,x_i])\ge3$,
\[
1-d\tau_0+H_{R_0}(\tau_0)\le1-d\tau_0+d(d-1)\tau_0^3+d\tau_0^p=-1+\frac{8(d-1)}{d^2}+d\Bigl(\frac2d\Bigr)^p.
\]
For $d\ge9$ we have $8(d-1)/d^2\le64/81$, and $d(2/d)^p\le9(2/9)^{65}<10^{-40}$ because $p\ge65$ and $d\mapsto d(2/d)^p$ decreases for $d\ge9$. Hence $1-d\tau_0+H_{R_0}(\tau_0)<-0.2$.

\emph{Step 2 (torsion relators).} Enumerate $F=\{f_1,f_2,\dots\}$ and choose $a_k\ge1$ with $\tau_0^{p^{a_k}}\le0.05\cdot2^{-k}$. Let $R_{\mathrm{tor}}=\{f_k^{p^{a_k}}:k\ge1\}$. By~\eqref{eq:degree}, $D(f_k^{p^{a_k}})=p^{a_k}D(f_k)\ge p^{a_k}$, so $H_{R_{\mathrm{tor}}}(\tau_0)\le0.05$.

\emph{Step 3 (Helly relators).} Fix $n\ge1$. Choose $e_n\ge1$ with $(n+1)\tau_0^{e_n}\le\frac12$. The subgroup $D_{e_n}\Gamma=(D_{e_n}F)\langle\!\langle R_0\rangle\!\rangle/\langle\!\langle R_0\rangle\!\rangle$ has finite index in $\Gamma$ and is finitely generated (Section~\ref{sec:GS}), so we can choose a finite set $\widehat S_n\subseteq D_{e_n}F$ whose image generates $D_{e_n}\Gamma$. Every $t\in\widehat S_n$ has $D(t)\ge e_n$. Choose $m_n\ge|\widehat S_n|+n+5$, and let $R_n$ be the set of all left-normed commutators $[t_1,\dots,t_{m_n}]$ with all $t_i$ in a common subset $T\subseteq\widehat S_n$ of size $|T|\le n+1$. By~\eqref{eq:degree} such a commutator has degree at least $\sum_iD(t_i)$, so
\begin{align*}
H_{R_n}(\tau_0)&\le\sum_{T}\ \sum_{(t_1,\dots,t_{m_n})\in T^{m_n}}\tau_0^{D(t_1)+\dots+D(t_{m_n})}=\sum_T\Bigl(\sum_{t\in T}\tau_0^{D(t)}\Bigr)^{m_n}\\
&\le2^{|\widehat S_n|}\bigl((n+1)\tau_0^{e_n}\bigr)^{m_n}\le2^{-n-5}.
\end{align*}
Thus $\sum_{n\ge1}H_{R_n}(\tau_0)\le2^{-5}<0.05$. The sets $\widehat S_n$, the integers $e_n,m_n$ and the relators are all chosen in $F$ before any quotient is taken.

\emph{Step 4 (the quotient).} Let $R=R_0\cup R_{\mathrm{tor}}\cup\bigcup_nR_n$ and $\Gamma_\infty=F/\langle\!\langle R\rangle\!\rangle$, a quotient of $\Gamma$. By Steps 1--3, $1-d\tau_0+H_R(\tau_0)<-0.2+0.05+0.05<0$, so the pro-$p$ completion $\widehat\Gamma_\infty$ is infinite by Theorem~\ref{thm:GS}. Let $\Gb$ be the image of $\Gamma_\infty$ in $\widehat\Gamma_\infty$, that is, $\Gamma_\infty$ modulo the intersection of its normal subgroups of $p$-power index. The image is dense. If it were finite, it would be closed and hence all of $\widehat\Gamma_\infty$, so $\Gb$ is infinite. It is finitely generated and residually-$p$ by construction. It has property~(T) as a quotient of $\Gamma$ (Theorem~\ref{thm:EJZ}). Every element of $\Gb$ is the image of some $f_k$, so it has order dividing $p^{a_k}$. This proves (i).

\emph{Step 5 (finite subgroups).} Let $S_n$ be the image of $\widehat S_n$ in $\Gb$ and $\Lambda_n=\langle S_n\rangle$, the image of $D_{e_n}\Gamma$. It has finite index in $\Gb$. A subset $T\subseteq S_n$ with $|T|\le n+1$ is the image of a subset $\widehat T\subseteq\widehat S_n$ of the same size, and every left-normed commutator of length $m_n$ in elements of $\widehat T$ lies in $R_n$. Hence every left-normed commutator of length $m_n$ in elements of $T$ is trivial in $\Gb$, and $\langle T\rangle$ is finite by Lemma~\ref{lem:nilpotent}, because $\Gb$ is a torsion group. This proves (ii).

\emph{Step 6 (fixed points).} Let $\Gb$ act isometrically on a Hadamard space $Y$ with $\gdim Y\le n$. The sets $\Fix(s)$, $s\in S_n$, are closed and convex. For $T\subseteq S_n$ with $|T|\le n+1$, the finite group $\langle T\rangle$ has a fixed point by~\ref{F:circ}, so $\bigcap_{s\in T}\Fix(s)\neq\emptyset$. By Lemma~\ref{lem:helly}, $\Lambda_n$ fixes a point. Since $\Lambda_n$ has finite index, $\Gb$ has a fixed point by~\ref{F:fi}.
\end{proof}

\begin{remark}\label{rem:fixedpoint-scope}
By~\ref{G:top}, part~(iii) applies to complete CAT(0) spaces of finite covering dimension and to finite-dimensional complete CAT(0) polyhedral complexes. Golod's argument~\cite{Golod64,Golod68}, \cite[Theorem~3.3]{Ershov12} applied to $G(K_d,\F_p)$ for $d$ sufficiently large in terms of $n$ gives, for a single $n$, residually-$p$ torsion Kazhdan quotients in which every $(n+1)$-generated subgroup is finite. By Lemma~\ref{lem:helly} these fix a point on every Hadamard space of geometric dimension at most $n$. The obstacle to a single group is that the Golod--Shafarevich weight of the commutator relators in $n+1$ elements of degree $1$ is about $((n+1)\tau)^m$, which requires $(n+1)\tau<1$. Step~3 bypasses it by passing to the finite-index subgroups $D_{e_n}\Gamma$, whose generators have large degree.
\end{remark}

\subsection{A uniform displacement bound}
For an isometric action of a group generated by a finite symmetric set $S$ and a point $y$, put $\delta(y)=\bigl(\sum_{s\in S}d(y,sy)^2\bigr)^{1/2}$.

\begin{proposition}\label{prop:uniform}
Let $\Gamma$ be generated by a finite symmetric set $S$, and let $\mathcal C$ be a class of Hadamard spaces that is closed under rescaling of the metric and under pointed ultralimits. Suppose that every isometric action of $\Gamma$ on a member of $\mathcal C$ has a fixed point. Then there is $C<\infty$ such that
\[
d(y,\Fix\Gamma)^2\le C\,\delta(y)^2
\]
for every isometric action of $\Gamma$ on every $Y\in\mathcal C$ and every $y\in Y$.
\end{proposition}

The proof is the standard scaling-limit argument of~\cite[\S3]{Gromov03}. Closely related statements are in~\cite[\S\S5--6]{HIJKW26}.

\begin{proof}
The function $\delta$ is continuous, since $|\delta(y)-\delta(y')|\le2|S|^{1/2}d(y,y')$. Suppose that no $C$ works. Then for each $m\ge1$ there are an action on some $Y_m\in\mathcal C$ and $y_m\in Y_m$ with $d(y_m,\Fix\Gamma)^2>m\,\delta(y_m)^2$, so in particular $\delta(y_m)>0$. Put $r_m=\sqrt m/4$.

\emph{Descent.} Set $z_0=y_m$. If $z_i$ is defined and some $w$ satisfies $d(w,z_i)\le r_m\delta(z_i)$ and $\delta(w)<\delta(z_i)/2$, let $z_{i+1}$ be such a $w$, and otherwise stop. Then $\delta(z_i)\le2^{-i}\delta(y_m)$ and $d(z_i,z_{i+1})\le r_m2^{-i}\delta(y_m)$, so $d(y_m,z_i)\le2r_m\delta(y_m)<d(y_m,\Fix\Gamma)$ for all $i$. In particular no $z_i$ is fixed, so $\delta(z_i)>0$. If the process never stopped, $(z_i)$ would be a Cauchy sequence whose limit $z$ satisfies $\delta(z)=0$ and $d(y_m,z)<d(y_m,\Fix\Gamma)$, which is absurd. So the process stops at a point $z_m$ with $\delta(z_m)>0$ such that $\delta(w)\ge\delta(z_m)/2$ whenever $d(w,z_m)\le r_m\delta(z_m)$.

\emph{Limit.} Let $Y_m'$ be $Y_m$ with the metric divided by $\delta(z_m)$. It lies in $\mathcal C$, and in it $\delta'(z_m)=1$ and $\delta'(w)\ge\frac12$ whenever $d'(w,z_m)\le r_m$. Each $s\in S$ moves $z_m$ by at most $1$, so $\Gamma$ acts isometrically on $Y_\omega=\lim_\omega(Y_m',z_m)\in\mathcal C$. For $w=[(w_m)]\in Y_\omega$ we have $\sup_md'(w_m,z_m)<\infty$, hence $d'(w_m,z_m)\le r_m$ for $\omega$-almost all $m$, and $\delta_\omega(w)=\lim_\omega\delta'(w_m)\ge\frac12$. Thus $\Gamma$ has no fixed point in $Y_\omega$, a contradiction.
\end{proof}

By~\ref{G:scale} and~\ref{G:ultra}, the class $\mathcal C_n$ of Hadamard spaces of geometric dimension at most $n$ satisfies the hypotheses, and so does the class of all Hadamard spaces.

\begin{theorem}\label{thm:B}
Let $\Gb$ be the group of Theorem~\ref{thm:A}, with generating set $S=\{x_1^{\pm1},\dots,x_d^{\pm1}\}$, and let $n\ge1$. There is $C_n<\infty$ with the following properties.
\begin{enumerate}[label=(\roman*)]
\item For every isometric action of $\Gb$ on a Hadamard space $Y$ with $\gdim Y\le n$ and every $y\in Y$, we have $d(y,\Fix\Gb)^2\le C_n\delta(y)^2$.
\item For every finite quotient $Q$ of $\Gb$, every isometric action of $Q$ on such a space $Y$ and every $y\in Y$, we have $\max_{g\in Q}d(y,gy)^2\le4C_n\delta(y)^2=8C_n\sum_{i=1}^dd(y,x_iy)^2$.
\item Let $Q_k$ be finite quotients of $\Gb$ with $|Q_k|\to\infty$, with word metrics $|\cdot|_k$ defined by the image of $S$. There are no isometric actions of the $Q_k$ on Hadamard spaces $Y_k$ with $\gdim Y_k\le n$, points $y_k\in Y_k$, and functions $\rho,\Omega\colon[0,\infty)\to[0,\infty)$ with $\rho(r)\to\infty$, such that $\rho(|g|_k)\le d(y_k,gy_k)\le\Omega(|g|_k)$ for all $k$ and all $g\in Q_k$.
\end{enumerate}
\end{theorem}

\begin{proof}
(i) is Proposition~\ref{prop:uniform} for the class $\mathcal C_n$, whose hypothesis is Theorem~\ref{thm:A}(iii). For (ii), let $\Gb$ act on $Y$ through $Q$, and let $z$ be a fixed point with $d(y,z)^2\le C_n\delta(y)^2$. Then $d(y,gy)\le d(y,z)+d(gz,gy)=2d(y,z)$. For (iii), suppose such actions exist. By (ii), $\rho(|g|_k)\le d(y_k,gy_k)\le2(C_n|S|)^{1/2}\Omega(1)=:r$ for all $g\in Q_k$. Since $\rho\to\infty$, the diameters of the Cayley graphs of the $Q_k$ are bounded, and so are their orders, since the degree is $|S|$. This contradicts $|Q_k|\to\infty$.
\end{proof}

Part~(iii) applies in particular to the quotients $Q_k=\Gb/N_k$ for a chain of finite-index normal subgroups $N_k$ with trivial intersection, whose Cayley graphs form an expander family by property~(T)~\cite[Proposition~3.3.1]{Lubotzky94}.

\begin{remark}[Expansion alone does not suffice]\label{rem:sharp}
The analogue of Theorem~\ref{thm:B}(iii) fails for some Cayley expanders in dimension $2$. Let $G_k=\Cay(Q_k,S_k)$ be Cayley graphs of bounded degree with girth $g_k\ge c\,\diam(G_k)$ for a constant $c\in(0,1]$, such as the Ramanujan graphs of Lubotzky--Phillips--Sarnak~\cite{LPS88}. Let $\Sigma_k$ be the metric graph of $G_k$ with edges of length $2\pi/g_k$. It has no closed geodesic of length less than $2\pi$, so it is CAT(1), and its Euclidean cone $C(\Sigma_k)$ is a Hadamard space~\cite[Theorem~II.3.14]{BH} of geometric dimension $2$, since its spaces of directions are metric graphs, circles and suspensions of finite sets. The group $Q_k$ acts on $\Sigma_k$ by left multiplication and hence isometrically on $C(\Sigma_k)$, fixing the apex. Place each vertex $h$ at the point $y_k(h)$ of radius $g_k/\pi$ above $h$. This map is equivariant. If $h,h'$ are at graph distance $j$, then $d(y_k(h),y_k(h'))=(2g_k/\pi)\sin(\min(\pi j/g_k,\pi/2))$, which lies between $(2c/\pi)j$ and $2j$. This is the cone embedding of~\cite[Lemma~3.9]{MN15}. So these Cayley graphs, although expanders, satisfy the hypothesis of Theorem~\ref{thm:B}(iii), with $n=2$ and linear $\rho,\Omega$.
\end{remark}

\subsection{Box spaces}
\begin{corollary}\label{cor:C}
Let $\Gb$ be the group of Theorem~\ref{thm:A}, and let $N_1\supseteq N_2\supseteq\cdots$ be finite-index normal subgroups with $\bigcap_kN_k=\{1\}$. If the box space $\bigsqcup_k\Cay(\Gb/N_k,S)$ coarsely embeds into a CAT(0) space, then $\Gb$ admits a metrically proper isometric action on a Hadamard space, and every Hadamard space admitting such an action has infinite geometric dimension.
\end{corollary}

\begin{proof}
The marked groups $(\Gb/N_k,S)$ converge to $(\Gb,S)$ in the space of marked groups, since every ball of $\Cay(\Gb,S)$ injects into $\Gb/N_k$ for large $k$. A coarse embedding of the box space restricts to a coarse embedding of the disjoint union of the $\Cay(\Gb/N_k,S)$, hence to a fibred coarse embedding in the sense of Mimura--Sako. By~\cite[Theorem~A(i)(1)]{MS19} with the class $\mathcal M$ of complete CAT(0) spaces and $q=2$, together with~\cite[Lemma~4.8]{MS19}, which shows that this class is stable under the operations used there, $\Gb$ admits an equivariant coarse embedding into a Hadamard space $Z$, that is, a metrically proper isometric action on $Z$. If $Z$ had finite geometric dimension, $\Gb$ would fix a point of $Z$ by Theorem~\ref{thm:A}, and all orbits would be bounded, which is impossible for a metrically proper action of an infinite group.
\end{proof}

The construction of~\cite{MS19} passes to the scaled $\ell^2$-products $L^2(\Gb/N_k,Y)$ and then to an ultralimit. This multiplies dimension by $|\Gb/N_k|$, so Corollary~\ref{cor:C} gives no bound on $\gdim Z$. Corollary~\ref{cor:C} shows that if $\Gb$ admits no metrically proper isometric action on a Hadamard space, then these box spaces answer Question~19 of~\cite{EMN19}.

\subsection{Telescopic dimension}
Caprace and Lytchak~\cite{CL10} define the telescopic dimension of a CAT(0) space as the supremum of the geometric dimensions of its asymptotic cones. Theorem~\ref{thm:A}(iii) cannot be extended to finite telescopic dimension without proving the fixed-point property for all Hadamard spaces.

\begin{proposition}\label{prop:telescopic}
For a finitely generated group $\Gamma$ the following are equivalent.
\begin{enumerate}[label=(\alph*)]
\item Every isometric action of $\Gamma$ on a Hadamard space has a fixed point.
\item Every isometric action of $\Gamma$ on a Hadamard space of telescopic dimension at most $1$ has a fixed point.
\end{enumerate}
\end{proposition}

\begin{proof}
Only (b)$\Rightarrow$(a) needs proof. Suppose $\Gamma$ acts on a Hadamard space $Y$ without a fixed point. Then all orbits are unbounded by~\ref{F:circ}. Let $Z=\R\times_{e^t}Y$ be the warped product with base $\R$, fibre $Y$ and warping function $t\mapsto e^t$. It is CAT($-1$) by~\cite[Theorem~11.7(b)]{AKP} (see also~\cite{AB04}), and $\Gamma$ acts isometrically on $Z$ by $g(t,y)=(t,gy)$. By the fibre-independence theorem~\cite[Theorem~11.3]{AKP}, the distance between $(t,y)$ and $(t',y')$ equals the distance in $\R\times_{e^t}\R$ between $(t,0)$ and $(t',d_Y(y,y'))$, and the latter space is the hyperbolic plane in horospherical coordinates. It follows that $Z$ is complete, and that $d_Z((0,y),(0,y'))=2\arsinh(d_Y(y,y')/2)$. Hence the orbits of $\Gamma$ in $Z$ are unbounded, and $\Gamma$ has no fixed point in $Z$. A CAT($-1$) space is Gromov hyperbolic, so $Z$ has telescopic dimension at most $1$~\cite[\S1]{CL10}.
\end{proof}

Telescopic dimension also admits no analogue of Theorem~\ref{thm:B}: an action of a finite group preserves every closed ball around the circumcentre of an orbit, and such a ball is a Hadamard space of telescopic dimension $0$ containing the orbit.

\subsection{A conditional complement}
The following remark explains why the finite-dimension hypothesis is needed for residually finite groups. Recall that the variable-count Weak Exponential Time Hypothesis (Weak ETH) asserts that for no fixed $0<\varepsilon<1$ is there a deterministic algorithm deciding $3$-SAT on $v$ variables in time $2^{O(v^{1-\varepsilon})}$ times a polynomial in the input length.

\begin{remark}[conditional]\label{rem:conditional}
Assume Theorem~7.1 of~\cite{OpenAItapes}, and assume Weak ETH. Then every finitely generated group with the fixed-point property for all Hadamard spaces has only finitely many finite quotients. In particular, for residually finite groups the hypothesis of finite geometric dimension in Theorem~\ref{thm:A}(iii) cannot be removed.

\emph{Proof.} Let $\Gamma$ have the fixed-point property, with finite symmetric generating set $S$, and let $C$ be the constant of Proposition~\ref{prop:uniform} for the class of all Hadamard spaces. Let $Q$ be a finite quotient and $X$ a Hadamard space. The space $L^2(Q,X)$ of maps $Q\to X$ with $d(f,f')^2=\E_{h\in Q}d(f(h),f'(h))^2$ is a Hadamard space~\cite[Proposition~6.4]{EMN25}, on which $\Gamma$ acts isometrically through $Q$ by $(g\cdot f)(h)=f(hg)$. The fixed points are the constant maps, so $d(f,\Fix\Gamma)^2=\inf_x\E_hd(f(h),x)^2\ge\frac14\E_{h,h'}d(f(h),f(h'))^2$, while $\delta(f)^2=|S|\,\E_{s\in S}\E_hd(f(h),f(hs))^2$. Proposition~\ref{prop:uniform} gives $\gamma(\Cay(Q,S),X)\le4C|S|$. This passage from fixed points to Poincar\'e inequalities on finite quotients is standard and appears as~\cite[Proposition~21.4]{Lupini26}. Lupini also notes there the resulting dichotomy for his groups: either their finite quotients answer~\cite[Question~19]{EMN19}, or the groups are not residually finite.

In~\cite[\S7.1]{OpenAItapes}, $\mathcal X$ is a class of complete CAT(0) spaces, namely those carrying compatible spectral prices for rational tensors. Characteristic zero \emph{admits ports} if there are a constant $C'$ and symmetric regular multigraphs of arbitrarily large order with a common bound on their degrees such that $\E d(x_U,x_V)^2\le C'\,\E d(x_I,x_J)^2$ for every placement $u\mapsto x_u$ of every such graph in $\mathcal X$. Here $U,V$ are independent uniform vertices and $(I,J)$ is a uniform directed arc, with a diagonal arc counted once in the degree. The definition allows multigraphs and asks for no explicitness of the family. Since the members of $\mathcal X$ are complete CAT(0) spaces, a Poincar\'e inequality over all Hadamard spaces implies one over $\mathcal X$, whatever further structure the members of $\mathcal X$ carry. For $\Cay(Q,S)$, a symmetric regular multigraph of degree $|S|$, a uniform directed arc is a uniform edge in the normalisation of~\eqref{eq:poincare}. Theorem~7.1 of~\cite{OpenAItapes} states that if characteristic zero admits ports, then for some $\varepsilon>0$ a deterministic algorithm decides $3$-SAT on $v$ variables in $2^{O(v^{1-\varepsilon})}$ bit operations times a polynomial in the input length.

If $\Gamma$ had infinitely many finite quotients, their orders would be unbounded, because a finitely generated group has finitely many subgroups of each finite index. Their Cayley graphs would then show that characteristic zero admits ports, with $C'=4C|S|$, which contradicts Weak ETH by~\cite[Theorem~7.1]{OpenAItapes}. The second sentence of the remark follows because an infinite residually finite group has infinitely many finite quotients.
\end{remark}

\subsection{A finitely presented example}\label{subsec:fp}
The group $\Gb$ of Theorem~\ref{thm:A} is finitely generated. It is not known to be finitely presented, since Steps~2--4 impose infinitely many relations. A finitely presented example comes from the periodic Steinberg groups of~\cite{OpenAIper,OpenAIrf}. We use the following results of these preprints as assumed inputs and do not reprove them.

For a unital ring $B$ and $n\ge3$, the Steinberg group $\mathrm{St}_n(B)$ has generators $x_{ij}(a)$, $a\in B$, $1\le i\ne j\le n$, and relations
\begin{gather*}
x_{ij}(a)x_{ij}(b)=x_{ij}(a+b),\qquad[x_{ij}(a),x_{lt}(b)]=1\ (j\ne l,\ i\ne t),\\
[x_{ij}(a),x_{jt}(b)]=x_{it}(ab)\ (i,j,t\text{ distinct}),
\end{gather*}
where $[X,Y]=XYX^{-1}Y^{-1}$. Sending $x_{ij}(a)$ to the elementary matrix $e_{ij}(a)$ defines a surjection $\pi$ onto the elementary group $\EL_n(B)\le\GL_n(B)$, with kernel $J_n(B)$. Let $R$ be the unital $\F_2$-algebra of~\cite[Theorem~3.7]{OpenAIper}, \cite[Proposition~2.1]{OpenAIrf}.
\begin{enumerate}[label=(S\arabic*),leftmargin=*]
\item\label{S:basis} \cite[Proposition~2.2 and (2.3)]{OpenAIrf} $R$ is presented by finitely many letters, finitely many relations $v=v'$ between words of equal length and finitely many relations $v=0$, and it is graded by word length. Thus $R_0=\F_2$, every $R_d$ is finite-dimensional, and $R$ is generated in degree~$1$. The nonzero classes of words form a basis of $R$. A subword of a nonzero word is nonzero, and the product of two basis classes is either $0$ or the class of their concatenation. For $d\ge1$ the subspace $R_{\ge d}=\bigoplus_{e\ge d}R_e$ is a two-sided ideal, and $R/R_{\ge d}$ is finite.
\item\label{S:phase} \cite[Lemma~2.3 and Corollary~2.4]{OpenAIrf} There are arbitrarily large odd integers $L$ with the following property. For each such $L$ there is $N\ge1$ such that every nonzero word $w$ with $|w|\ge N$ has a start phase $\sigma(w)\in\Z/L$ and an end phase $\tau(w)=\sigma(w)+|w|$, both depending only on the class of $w$. If $u,v$ are nonzero words of length at least $N$ and $uv\ne0$, then $\tau(u)=\sigma(v)$, $\sigma(uv)=\sigma(u)$ and $\tau(uv)=\tau(v)$.
\item\label{S:central} \cite[Proposition~7.1(ii)]{OpenAIrf} The kernel $J_r(R)$ is central in $\mathrm{St}_r(R)$ for $r\ge6$.
\item\label{S:finite} \cite[Proposition~8.1]{OpenAIrf} For every $d\ge1$ the group $\mathrm{St}_{12}(R/R_{\ge d})$ is finite, and the maps $\mathrm{St}_{12}(R)\to\mathrm{St}_{12}(R/R_{\ge d})$ separate the elements of $\mathrm{St}_{12}(R)$.
\item\label{S:group} \cite[Theorem~1.1 and Corollary~1.2]{OpenAIper}, \cite[\S8]{OpenAIrf} The group $\Delta:=\mathrm{St}_{12}(R)$ is infinite, finitely presented and periodic, and has property~(T). Let $\Delta_2$ be the kernel of the map $\Delta\to\mathrm{St}_{12}(\F_2)$ induced by $R\to R/R_{\ge1}=\F_2$. It is a subgroup of finite index that is infinite, finitely presented and residually finite, and every element of $\Delta_2$ has finite $2$-power order.
\item\label{S:kernel} \cite[proof of Lemma~6.3]{OpenAIrf} For a two-sided ideal $\mathfrak a$ of a unital ring $B$ and $n\ge3$, the kernel of $\mathrm{St}_n(B)\to\mathrm{St}_n(B/\mathfrak a)$ is the normal closure of the roots $x_{ij}(a)$ with $a\in\mathfrak a$. The argument there, by the Steinberg presentation, works in every rank.
\end{enumerate}

\begin{theorem}[Theorem~A$'$]\label{thm:Aprime}
Assume the results~\ref{S:basis}--\ref{S:kernel} of~\cite{OpenAIper,OpenAIrf}. The groups $\Delta$ and $\Delta_2$ of~\ref{S:group} are infinite, finitely presented and residually finite, and have property~(T). The group $\Delta$ is periodic, and $\Delta_2$ is residually-$2$ with every element of $2$-power order. Every isometric action of $\Delta$ or of $\Delta_2$ on a complete CAT(0) space of finite geometric dimension has a global fixed point.
\end{theorem}

The algebraic properties come from~\ref{S:finite} and~\ref{S:group}. Property~(T) passes to the finite-index subgroup $\Delta_2$. Every finite quotient of $\Delta_2$ is a finite group whose elements have $2$-power order, hence a $2$-group, so $\Delta_2$ is residually-$2$. For geometric dimension at most~$10$ see Remark~\ref{rem:fpcontext}(b). The rest of this subsection proves the fixed-point statement. Fix an odd $L$ and its $N$ as in~\ref{S:phase}, and let $A_N=\F_2\cdot1\oplus R_{\ge N}$, a unital subalgebra of $R$. Index the coordinates of $R^{12L}$ by pairs $(i,s)\in\{1,\dots,12\}\times\Z/L$, and write $E_{s,t}$ for the matrix units of $M_L(R)$.

\begin{lemma}\label{lem:phase}
The linear map $\rho\colon A_N\to M_L(R)$ with $\rho(1)=I_L$ and $\rho(w)=w\,E_{\sigma(w),\tau(w)}$ for nonzero classes $w$ of length at least $N$ is an injective homomorphism of unital rings. Applied entrywise, it gives an injective homomorphism $\rho_*\colon\GL_{12}(A_N)\to\GL_{12L}(R)$. For such $w$ and $i\ne j$, $\rho_*(e_{ij}(w))$ is the elementary matrix with entry $w$ in position $((i,\sigma(w)),(j,\tau(w)))$.
\end{lemma}

\begin{proof}
Let $u,v$ be nonzero classes of length at least $N$. If $uv\ne0$, then by~\ref{S:phase}, $\rho(u)\rho(v)=uv\,E_{\sigma(u),\tau(u)}E_{\sigma(v),\tau(v)}=uv\,E_{\sigma(u),\tau(v)}=\rho(uv)$. If $uv=0$, both sides vanish. By~\ref{S:basis} the linear extension is multiplicative. It is injective because the degree-$0$ part of $\rho(c+\sum c_ww)$ is $cI_L$, and the positive-degree part of its $(s,t)$ entry is $\sum c_ww$ over the classes with $(\sigma(w),\tau(w))=(s,t)$. The statements about $\rho_*$ follow. For the choice of standard basis columns and rows made at the end of the proof of~\cite[Lemma~6.1]{OpenAIrf}, the homomorphism~(6.3) there is the restriction of $\rho$ to $\F_2\oplus R_{\ge M}$ for a larger threshold~$M$. The proof above uses only~\ref{S:basis} and~\ref{S:phase}.
\end{proof}

The \emph{links} on the $12L$ coordinates are $(i,s)\to(i+1,s)$ for $1\le i\le11$ and $(12,s)\to(1,s+1)$, for $s\in\Z/L$. Every coordinate has exactly one outgoing and one incoming link, and starting from $(1,0)$ the links pass through every coordinate once before returning. So they form a single directed cycle $Z_L$ of length $12L$. Choose $a_0\ge1$ with $La_0\ge N$. Let $W_0$ and $W_1$ be the sets of nonzero classes of words of length $La$ and $La+1$, respectively, with $a_0\le a\le2a_0$, and put
\[
S_L=\{x_{i,i+1}(u):1\le i\le11,\ u\in W_0\}\cup\{x_{12,1}(u):u\in W_1\}\subseteq\Delta_2.
\]
The set $S_L$ is finite by~\ref{S:basis}, and it lies in $\Delta_2$ because all entries have positive degree. Since $\tau(u)=\sigma(u)+|u|$, Lemma~\ref{lem:phase} sends $\pi(x_{i,i+1}(u))$, $u\in W_0$, to an elementary matrix at the link $(i,\sigma(u))\to(i+1,\sigma(u))$, and $\pi(x_{12,1}(u))$, $u\in W_1$, to one at the link $(12,\sigma(u))\to(1,\sigma(u)+1)$.

\begin{lemma}\label{lem:cycle}
Say that $T\subseteq S_L$ \emph{misses} a link if no element of $T$ is sent by $\rho_*\pi$ to an elementary matrix at that link. If $T$ misses at least one link of $Z_L$, then $\langle T\rangle$ is finite. In particular, every subset of $S_L$ with at most $12L-1$ elements generates a finite subgroup.
\end{lemma}

\begin{proof}
Let $c\to c'$ be a missed link, and number the coordinates $c'=c_0,c_1,\dots,c_{12L-1}=c$ along $Z_L$. Every other link goes from some $c_k$ to $c_{k+1}$, so in this ordering $\rho_*\pi(T)$ consists of upper unitriangular matrices over $R$. The unitriangular group is nilpotent of class at most $12L-1$. In characteristic~$2$, $(I+X)^{2^a}=I+X^{2^a}=I$ for strictly upper triangular $X$ once $2^a\ge12L$. So $\rho_*\pi\langle T\rangle$ is a finitely generated nilpotent group of finite exponent, hence finite by the last sentence of Lemma~\ref{lem:nilpotent}, and $\pi\langle T\rangle$ is finite because $\rho_*$ is injective. The subgroup $\langle T\rangle\cap J_{12}(R)$ has finite index in the finitely generated group $\langle T\rangle$, so it is finitely generated. It is abelian by~\ref{S:central} and torsion by~\ref{S:group}, hence finite. So $\langle T\rangle$ is finite. A set with at most $12L-1$ elements meets at most $12L-1$ links.
\end{proof}

\begin{lemma}\label{lem:walks}
Let $M'=24L^2a_0+2L$. Then $x_{ij}(a)\in\langle S_L\rangle$ for all $i\ne j$ and all $a\in R_{\ge M'}$.
\end{lemma}

\begin{proof}
A \emph{walk} of $s\ge1$ steps from $i$ to $j\ne i$ is a sequence $i=v_0,v_1,\dots,v_s=j$ with $v_{t+1}\equiv v_t+1\pmod{12}$. Its step $t$ is a \emph{wrap} if $v_{t-1}=12$. A nonzero word $w$ is \emph{factored} along the walk if $w=u_1\cdots u_s$ as words, with the class of $u_t$ in $W_1$ for wraps and in $W_0$ otherwise. All pieces are nonzero by~\ref{S:basis}.

If $w$ is factored along a walk from $i$ to $j$, then $x_{ij}(w)\in\langle S_L\rangle$. Indices are read modulo~$12$. This is clear for $s=1$. For $s\ge2$, choose $0<t<s$ with $v_t\notin\{i,j\}$: take $t=1$ if $v_1\ne j$; otherwise $j\equiv i+1$ and $s\ge13$, and take $t=2$, since $v_2\equiv i+2\not\equiv i,i+1$. Then $v_t\notin\{i,j\}$, and the prefix walk and the suffix walk carry the factorisations $u_1\cdots u_t$ and $u_{t+1}\cdots u_s$. By induction and the relation $[x_{iv_t}(a),x_{v_tj}(b)]=x_{ij}(ab)$, together with~\ref{S:basis}, we get $x_{ij}(w)\in\langle S_L\rangle$.

Now let $|w|=\ell\ge M'$. Let $s_0\in\{1,\dots,11\}$ with $s_0\equiv j-i\pmod{12}$, and let $\varepsilon=1$ if $i>j$ and $\varepsilon=0$ otherwise. The walk of $s_0+12q$ steps has exactly $q+\varepsilon$ wraps. A factorisation with pieces of lengths $La_t$ at non-wraps and $La_t+1$ at wraps, $a_0\le a_t\le2a_0$, exists if $\ell\equiv q+\varepsilon\pmod L$ and $A:=(\ell-q-\varepsilon)/L$ lies in $[sa_0,2sa_0]$, where $s=s_0+12q$. The pieces are then cut from $w$ consecutively.

Choose $q_0\in[0,L-1]$ with $q_0\equiv\ell-\varepsilon\pmod L$, and for $\nu\ge1$ put $q(\nu)=q_0+L\nu$, $s(\nu)=s_0+12q(\nu)$ and $A(\nu)=(\ell-q(\nu)-\varepsilon)/L$. Since $s(1)<24L$ and $q(1)+\varepsilon\le2L$, the bound $\ell\ge M'$ gives $s(1)a_0\le A(1)$. As $A(\nu)$ decreases and $s(\nu)$ increases, $\nu^*=\max\{\nu\ge1:s(\nu)a_0\le A(\nu)\}$ exists. Maximality gives $A(\nu^*)\le s(\nu^*)a_0+12La_0\le2s(\nu^*)a_0$, since $s(\nu^*)\ge12L$. So $q=q(\nu^*)$ works. Finally, $R_{\ge M'}$ is spanned by the classes of nonzero words of length at least $M'$, and $x_{ij}$ is additive.
\end{proof}

The next lemma is the Stein--Tits--Vaserstein generation theorem; see~\cite{Tits76} and~\cite[Lemma~1]{VZ20} for commutative rings. Since $R$ is not commutative, we include a proof for $n\ge5$.

\begin{lemma}\label{lem:STV}
Let $B$ be an associative ring with $1$, $K$ a two-sided ideal, and $n\ge5$. The normal closure $\EL_n(B,K)$ of $\{e_{ij}(a):a\in K\}$ in $\EL_n(B)$ is generated by the elements $z_{ij}(a,c)=e_{ji}(c)e_{ij}(a)e_{ji}(-c)$ with $a\in K$, $c\in B$ and $i\ne j$.
\end{lemma}

\begin{proof}
Let $N_K$ be the subgroup generated by these elements. Then $N_K\subseteq\EL_n(B,K)$, and $N_K$ contains every $e_{ij}(a)$ with $a\in K$ (take $c=0$). It remains to show that each generator $e_{kl}(r)$ of $\EL_n(B)$ normalises $N_K$ (its inverse $e_{kl}(-r)$ is again a generator), that is, that $ge_{ij}(a)g^{-1}\in N_K$ for $g=e_{kl}(r)e_{ji}(c)$ and $a\in K$.

Choose $h\notin\{i,j,k,l\}$, possible since $n\ge5$. Then $ge_{ij}(a)g^{-1}=[U,V]$ with $U=ge_{ih}(a)g^{-1}$ and $V=ge_{hj}(1)g^{-1}$.
\begin{itemize}
\item From $e_{ji}(c)e_{ih}(a)e_{ji}(-c)=e_{jh}(ca)e_{ih}(a)$, and since conjugation by $e_{kl}(r)$ sends $e_{xh}(b)$ to $e_{kh}(rb)e_{xh}(b)$ if $l=x$ and fixes it otherwise, $U$ is a product of commuting elements $e_{yh}(b_y)$, $y\ne h$, with all $b_y\in K$.
\item Similarly $e_{ji}(c)e_{hj}(1)e_{ji}(-c)=e_{hi}(-c)e_{hj}(1)$. Conjugation by $e_{kl}(r)$ sends $e_{hx}(b)$ to $e_{hl}(-br)e_{hx}(b)$ if $k=x$ and fixes it otherwise. So $V=\prod_{x\ne h}e_{hx}(s_x)$, again with commuting factors.
\end{itemize}
Since $U\in N_K$ and $[U,V]=U\cdot VU^{-1}V^{-1}$, it suffices to show $Ve_{yh}(b)V^{-1}\in N_K$ for $b\in K$ and $y\ne h$. Write $V=V'e_{hy}(s_y)$ with $V'=\prod_{x\ne y,h}e_{hx}(s_x)$. Then $e_{hy}(s_y)e_{yh}(b)e_{hy}(-s_y)=z_{yh}(b,s_y)$. For $x\notin\{y,h\}$, the element $e_{hx}(s)$ commutes with $e_{hy}(s_y)$, and $e_{hx}(s)e_{yh}(b)e_{hx}(-s)=e_{yx}(-bs)e_{yh}(b)$. Hence
\[
e_{hx}(s)\,z_{yh}(b,s_y)\,e_{hx}(-s)=e_{hx}(-s_ybs)\,e_{yx}(-bs)\,z_{yh}(b,s_y).
\]
The first two factors lie in $N_K$. Moreover $e_{hx'}(s')$ commutes with $e_{hx}(\cdot)$ and with $e_{yx}(\cdot)$ for $x'\ne y$. Conjugating by the factors of $V'$ one at a time therefore stays in $N_K$.
\end{proof}

\begin{proposition}\label{prop:fpindex}
Let $\Lambda_L=\langle S_L\rangle$ and $\Lambda_L'=\Lambda_LJ_{12}(R)=\pi^{-1}(\pi(\Lambda_L))$. Then $[\Delta:\Lambda_L']\le|\mathrm{St}_{12}(R/R_{\ge2M'})|<\infty$. Moreover $\Lambda_L'$ is generated by $S_L$ together with finitely many elements of $J_{12}(R)$, and $\Lambda_L'\cap\Delta_2=\Lambda_L(J_{12}(R)\cap\Delta_2)$ is generated by $S_L$ together with finitely many elements of $J_{12}(R)\cap\Delta_2$.
\end{proposition}

\begin{proof}
Let $m=M'$. By~\ref{S:basis}, every nonzero word of length at least $2m$ is a product of two nonzero words of length at least $m$, so every $a\in R_{\ge2m}$ is a sum $\sum_kb_kb_k'$ with $b_k,b_k'\in R_{\ge m}$, and $z_{ij}(a,r)=\prod_kz_{ij}(b_kb_k',r)$. For $h\notin\{i,j\}$ we have $e_{ij}(bb')=[e_{ih}(b),e_{hj}(b')]$, so
\[
z_{ij}(bb',r)=[e_{jh}(rb)e_{ih}(b),\,e_{hi}(-b'r)e_{hj}(b')],
\]
whose entries lie in the ideal $R_{\ge m}$. By Lemmas~\ref{lem:STV} and~\ref{lem:walks}, $\EL_{12}(R,R_{\ge2m})\subseteq\langle e_{ij}(a):a\in R_{\ge m}\rangle\subseteq\pi(\Lambda_L)$. Let $\mathcal K$ be the normal closure of $\{x_{ij}(a):a\in R_{\ge2m}\}$ in $\Delta$. Then $\pi(\mathcal K)=\EL_{12}(R,R_{\ge2m})\subseteq\pi(\Lambda_L)$, so $\mathcal K\subseteq\Lambda_L'$, and $\Delta/\mathcal K\cong\mathrm{St}_{12}(R/R_{\ge2m})$ by~\ref{S:kernel}, which is finite by~\ref{S:finite}. This gives the index bound. By the modular law, $\Lambda_L'\cap\Delta_2=\Lambda_L(J_{12}(R)\cap\Delta_2)$, since $\Lambda_L\le\Delta_2$. Finite-index subgroups of the finitely generated groups $\Delta$ and $\Delta_2$ are finitely generated, and since $S_L\subseteq\Delta_2$, each generator can be taken of the form $\lambda z$ with $\lambda\in\Lambda_L$ and $z$ in $J_{12}(R)$, respectively $J_{12}(R)\cap\Delta_2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:Aprime}]
Let $\Delta$ act isometrically on a Hadamard space $Y$ with $\gdim Y\le n$, and choose $L$ as in~\ref{S:phase} with $12L-1\ge n+1$. Every $s\in S_L$ has order~$2$. So $\Fix(s)$ is closed and convex, being the fixed set of an isometry, and it is nonempty by~\ref{F:circ}. If $T\subseteq S_L$ and $|T|\le n+1$, then $\langle T\rangle$ is finite by Lemma~\ref{lem:cycle}, so $\bigcap_{s\in T}\Fix(s)\ne\emptyset$. By Lemma~\ref{lem:helly}, $C=\bigcap_{s\in S_L}\Fix(s)=\Fix(\Lambda_L)$ is nonempty. By Proposition~\ref{prop:fpindex}, $\Lambda_L'=\Lambda_L\Xi$ for a subgroup $\Xi\le J_{12}(R)$ generated by finitely many elements, which are central by~\ref{S:central} and torsion by~\ref{S:group}. So $\Xi$ is finite, and in particular $\Lambda_L$ itself has finite index in $\Delta$. As $\Xi$ commutes with $\Lambda_L$, it preserves the closed convex set $C$, which is itself a Hadamard space, and it fixes a point of $C$ by~\ref{F:circ}. This point is fixed by $\Lambda_L'$, and $\Delta$ has a fixed point by~\ref{F:fi}. For $\Delta_2$, repeat the argument with $\Lambda_L'\cap\Delta_2$, which has finite index in $\Delta_2$.
\end{proof}

\begin{corollary}[Theorem~B$'$ and Corollary~C$'$]\label{cor:BCprime}
Assume~\ref{S:basis}--\ref{S:kernel}. Theorem~\ref{thm:B} holds with $\Gb$ replaced by $\Delta$ and $\{x_1^{\pm1},\dots,x_d^{\pm1}\}$ replaced by any finite symmetric generating set $S$ of $\Delta$, with part~(ii) in the form $\max_{g\in Q}d(y,gy)^2\le4C_n\delta(y)^2$. Corollary~\ref{cor:C} holds with $\Gb$ replaced by $\Delta$. The finite quotients $Q_d=\mathrm{St}_{12}(R/R_{\ge d})$ satisfy $|Q_d|\to\infty$, and their Cayley graphs with respect to the image of $S$ form an expander family.
\end{corollary}

\begin{proof}
The proofs of Theorem~\ref{thm:B} and Corollary~\ref{cor:C} apply verbatim.
\begin{itemize}
\item Part~(i) of Theorem~\ref{thm:B} is Proposition~\ref{prop:uniform} for the class $\mathcal C_n$, whose hypothesis is now Theorem~\ref{thm:Aprime}. Parts~(ii) and~(iii) follow from~(i) as before.
\item Corollary~\ref{cor:C} uses only finite generation, residual finiteness, the theorem of Mimura and Sako, and the fixed-point property of Theorem~\ref{thm:Aprime} for the infinite group $\Delta$.
\item The kernels of $\Delta\to Q_d$ have finite index, are nested since $\Delta\to Q_d$ factors through $Q_{d+1}$, and intersect trivially by~\ref{S:finite}. So $|Q_d|\to\infty$ because $\Delta$ is infinite, and the Cayley graphs form an expander family by property~(T)~\cite[Proposition~3.3.1]{Lubotzky94}.
\end{itemize}
\end{proof}

\begin{remark}\label{rem:fpcontext}
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item We add some details to the comparison in Section~\ref{subsec:intro-fixed}. Hou, Izeki, Ji, Karlsson and Wu~\cite{HIJKW26} treat amenable groups and torsion groups of bounded exponent; infinite examples of the latter are not residually finite, by Zelmanov's solution of the restricted Burnside problem~\cite{Zelmanov90,Zelmanov91}, combined with the reduction of Hall and Higman~\cite{HallHigman56}. For groups with property~(T), they upgrade almost fixed points to fixed points on geodesically complete spaces of bounded geometry. Farb~\cite{Farb09} attributes the argument for $\SL_n(\Z)$ to Shalom, and $\SL_n(\Z)$ acts without a fixed point on its symmetric space. Every action of a torsion group is locally elliptic. Leder and Varghese~\cite{LV20} prove a fixed-point theorem for locally elliptic actions on finite-dimensional CAT(0) cube complexes. Haettel and Osajda~\cite{HO21} conjecture such a theorem for finitely generated groups acting on finite-dimensional nonpositively curved complexes, and prove it for many classes of complexes, among them Helly complexes and many Euclidean buildings. Concurrently, Schillewaert~\cite{Schillewaert26} proves a local-to-global fixed-point theorem on complete CAT(0) spaces of finite geometric dimension under a uniform elliptic gap.
\item With $L=1$ no phases are needed, and the proof above becomes the cyclic Helly argument of~\cite{Farb09,Bridson25}, applied to the root elements $x_{i,i+1}(u)$ and $x_{12,1}(u)$. It gives fixed points in geometric dimension at most $10$. For the image $\EL_{12}(R)$ this also follows from a theorem of Ye~\cite[Theorem~1.1]{Ye20}, which gives a fixed point for every isometric action of the extended elementary group $\EL'_n(B)$, over any unital ring $B$, on a complete CAT(0) space of dimension less than $n-1$; in characteristic~$2$ this group is $\EL_n(B)$. Since~\ref{S:phase} provides phases for arbitrarily large odd $L$, the proof above gives fixed points in geometric dimension $12L-2$ for all these $L$ within one finitely presented group, whereas the construction of Theorem~\ref{thm:A} imposes further relators for each dimension.
\item Theorem~\ref{thm:Aprime} is consistent with the conjecture of Norin, Osajda and Przytycki~\cite[Conjecture~1.5]{NOP22} and with the CAT(0) case of the conjecture of Haettel and Osajda~\cite{HO21} for torsion groups. It verifies their conclusion for $\Delta$ and $\Delta_2$, and it does not bear on these conjectures in general. It says nothing about the non-CAT(0) complexes in the class of Haettel and Osajda, such as Helly or systolic complexes.
\end{enumerate}
\end{remark}

\begin{remark}[Every prime]\label{rem:allprimes}
Douglas and Mghirbi~\cite{DM26} extend the construction of~\cite{OpenAIper,OpenAIrf} to every prime~$p$.
They construct a finitely presented graded unital $\F_p$-algebra $R_p$ and show the following.
The group $\Gamma_p=\mathrm{St}_{12}(R_p)$ is infinite, finitely presented, periodic and residually finite.
The kernel $G_p=\ker(\Gamma_p\to\mathrm{St}_{12}(\F_p))$ is an infinite, finitely presented, residually finite subgroup
of finite index in which every element has $p$-power order.
Both groups have property~(T)~\cite[Theorem~B, Proposition~8.15 and Corollary~8.16]{DM26}.
This is the analogue of~\ref{S:group}.
The analogues of~\ref{S:basis}--\ref{S:finite} for $R_p$ are also in~\cite{DM26}:
\ref{S:basis} is~\cite[Lemma~2.1, Proposition~8.1(a) and the paragraph after it]{DM26};
\ref{S:phase} is~\cite[Definition~8.2, Lemma~8.3 and Corollary~8.5]{DM26}, with phases modulo
$L_0L_1\cdots L_d$, where $L_j=2^{h_j+1}+1$, so that the moduli are odd and unbounded;
\ref{S:central} is~\cite[Proposition~6.3]{DM26}, which applies because $R_p$ is of matrix-nil
type~\cite[Proposition~8.1(b)]{DM26};
and \ref{S:finite} is~\cite[Proposition~8.15]{DM26}.
The input~\ref{S:kernel} and Lemma~\ref{lem:STV} hold over every ring.

Assume these results of~\cite{DM26}. Then the proof of Theorem~\ref{thm:Aprime} applies to $\Gamma_p$ and $G_p$,
with $\F_2$ replaced by $\F_p$ and $2$ by $p$ in $R_0$, in $A_N$, in the definition of $G_p$ and in the element orders.
Characteristic~$2$ enters the argument at only two further points.
In Lemma~\ref{lem:cycle}, $(I+X)^{p^a}=I+X^{p^a}=I$ for strictly upper triangular $X$ of size $12L$ once $p^a\ge12L$.
In the proof of Theorem~\ref{thm:Aprime}, the elements of $S_L$ have order~$p$; only the finiteness of this order is used.
The proof needs the moduli $L$ to be unbounded, but not odd or prime to~$p$.
Douglas and Mghirbi pass to the part of $L_0\cdots L_d$ prime to~$p$~\cite[Lemmas~8.4 and~8.6]{DM26} only for their
detection theorem.
Hence $\Gamma_p$ and $G_p$ fix a point in every isometric action on a complete CAT(0) space of finite geometric dimension.
As for $\Delta_2$, every finite quotient of $G_p$ is a $p$-group, so $G_p$ is residually-$p$.
Thus, assuming~\cite{DM26}, for every prime~$p$ the group $G_p$ is an infinite, finitely presented, residually-$p$ group
with property~(T), in which every element has $p$-power order, and with this fixed-point property.
Kitamura~\cite{Kit26} independently constructs infinite, finitely presented, residually finite $p$-groups for every
prime. We have checked the inputs above only against~\cite{DM26}.
\end{remark}

\section{Vector buildings}\label{sec:vb}

\subsection{The space}
Let $k$ be a field and $V$ a $k$-vector space of dimension $M\ge2$. A \emph{frame} is a decomposition $A$ of $V$ into a direct sum of $M$ lines. A function $\lambda\colon A\to\R$ with $\sum_{L\in A}\lambda(L)=0$ defines the decreasing filtration $V^{\ge s}=\bigoplus_{\lambda(L)\ge s}L$, $s\in\R$. Two such functions, on possibly different frames, are equivalent if they define the same filtration, that is, the same flag of jump subspaces with the same jump values. The set of equivalence classes is the \emph{vector building} $\V(V)$; its elements are \emph{weighted flags}. For each frame $A$, the classes with a representative on $A$ form the \emph{apartment} $E_A\cong\R^M_0=\{\lambda\in\R^A:\sum\lambda=0\}$.

\begin{proposition}[{\cite[Theorems~II.10A.4 and~II.3.14]{BH}, \cite[\S4]{KL97}, \cite{Cornut20}}]\label{prop:vb}
There is a unique metric on $\V(V)$ whose restriction to every apartment is the Euclidean metric of $\R^M_0$. With this metric $\V(V)$ is isometric to the Euclidean cone over the spherical building $\Delta(V)$ of $\GL(V)$ with its standard metric. It is a Hadamard space, proper if $k$ is finite. Any two points lie in a common apartment, and $\GL(V)$ acts isometrically by transport of frames.
\end{proposition}

We recall the identification. The building $\Delta(V)$ is the flag complex of proper nonzero subspaces of $V$, and its apartment for the frame $A$ is the Coxeter complex of $S_M$, realised on the unit sphere of $\R^M_0$ and cut by the hyperplanes $\lambda(L)=\lambda(L')$. The vertex of a subspace $W=\bigoplus_{L\in I}L$, $I\subseteq A$, $|I|=j$, is the unit vector in the direction of $\one_I-(j/M)\one$, and the cone over the simplex of a flag $W_1\subset\dots\subset W_r$ consists of the combinations $\sum_ic_i(\one_{I_i}-(|I_i|/M)\one)$ with $c_i\ge0$. Such a combination is the frame function $\lambda(L)=\sum_{i:L\subseteq W_i}c_i-\mathrm{const}$, whose jump subspaces are the $W_i$. Thus the points of the cone are exactly the weighted flags, independently of the apartment. Spherical buildings are CAT(1)~\cite[Theorem~II.10A.4]{BH}, so the cone is CAT(0) by Berestovskii's theorem~\cite[Theorem~II.3.14]{BH}, and it is complete. Two points lie in a common apartment because any two chambers do. The space $\V(V)$ is the vector building of~\cite[\S4]{KL97} and the vectorial building of~\cite{Cornut20}; for $k$ finite it is the tangent cone at a vertex of the Bruhat--Tits building of $\PGL_M$ over any field with a discrete valuation and residue field $k$.

\subsection{The distance formula}
Let $F_0\subseteq F_1\subseteq\dots\subseteq F_\ell=V$ be a filtration with $m_a=\dim F_a$. For a line $L$ of a frame adapted to it, the \emph{level} of $L$ is the least $a$ with $L\subseteq F_a$. The \emph{level point} $x(F_\bullet)\in\V(V)$ is the class of $\lambda(L)=-\mathrm{level}(L)+c$, with $c$ chosen so that $\sum\lambda=0$. It does not depend on the adapted frame. Any two filtrations have a common adapted frame~\cite[\S\S4.3, 6.5]{AB08}.

\begin{lemma}[distance formula]\label{lem:dist}
\begin{enumerate}[label=(\roman*)]
\item Let $x,y\in\V(V)$ have jump subspaces $F_1\subsetneq\dots\subsetneq F_r=V$ and $G_1\subsetneq\dots\subsetneq G_{r'}=V$ with jump values $\lambda_1>\dots>\lambda_r$ and $\mu_1>\dots>\mu_{r'}$, and put $F_0=G_0=0$. Then $d(x,y)^2=\sum_{a,b}n_{ab}(\lambda_a-\mu_b)^2$, where $n_{ab}=\dim(F_a\cap G_b)-\dim(F_{a-1}\cap G_b)-\dim(F_a\cap G_{b-1})+\dim(F_{a-1}\cap G_{b-1})$. In particular $d(x,y)$ depends only on the jump values and the integers $\dim(F_a\cap G_b)$.
\item If $F_\bullet$ and $G_\bullet$ are filtrations $F_0\subseteq\dots\subseteq F_\ell=V$ and $G_0\subseteq\dots\subseteq G_\ell=V$ with $\dim F_a=\dim G_a=m_a$ for all $a$, then
\[
d(x(F_\bullet),x(G_\bullet))^2=2\sum_{a,b=0}^{\ell-1}\bigl(m_{\min(a,b)}-\dim(F_a\cap G_b)\bigr),
\]
and every summand is nonnegative.
\end{enumerate}
\end{lemma}

\begin{proof}
Take a frame $A$ adapted to both filtrations. Then $x,y\in E_A$, and $F_a\cap G_b$ is spanned by the lines of $A$ that lie in both, so $\dim(F_a\cap G_b)=\#\{L\in A:L\subseteq F_a,\ L\subseteq G_b\}$. Hence $n_{ab}$ counts the lines with $x$-level $a$ and $y$-level $b$, and (i) is the Euclidean distance in $E_A$. For (ii), the two centring constants agree because the dimension profiles agree, so $d^2=\sum_L(\alpha(L)-\beta(L))^2$, where $\alpha(L)=\sum_{i=0}^{\ell-1}[L\not\subseteq F_i]$ and $\beta(L)=\sum_{i=0}^{\ell-1}[L\not\subseteq G_i]$. Write $f_i=[L\subseteq F_i]$ and $g_i=[L\subseteq G_i]$. Then $\alpha-\beta=\sum_i(g_i-f_i)$, and expanding,
\[
d^2=\sum_{i,j=0}^{\ell-1}\sum_L\bigl(f_if_j+g_ig_j-f_ig_j-g_if_j\bigr)=\sum_{i,j}\bigl(2m_{\min(i,j)}-\dim(F_i\cap G_j)-\dim(G_i\cap F_j)\bigr),
\]
which is the formula after exchanging $i$ and $j$ in the last term. Nonnegativity holds because $\dim(F_a\cap G_b)\le\min(m_a,m_b)$.
\end{proof}

\begin{corollary}\label{cor:grass}
\begin{enumerate}[label=(\roman*)]
\item For $j$-dimensional subspaces $W,W'\subseteq V$ and their level points $x_W=x(0\subseteq W\subseteq V)$, $d(x_W,x_{W'})^2=2(j-\dim(W\cap W'))$.
\item Let $U,U'$ be finite-dimensional, and for $T\in\Hom(U,U')$ let $\Gamma_T=\{(u,Tu)\}\subseteq U\oplus U'$. Then $d(x_{\Gamma_T},x_{\Gamma_{T'}})^2=2\rank(T-T')$ in $\V(U\oplus U')$.
\item If $k\subseteq k'$ is a field extension, then $x\mapsto x\otimes k'$ is an isometric embedding $\V(V)\to\V(V\otimes k')$.
\item The map $\V(k^M)\to\V(k^{M+1})$ that extends frame functions by the value $0$ on a fixed complementary line is an isometric embedding.
\item The annihilator map $x\mapsto x^\perp$, which sends the jump subspaces $F_a$ to $F_a^\perp\subseteq V^*$ with the same gaps in reversed order, is an isometry $\V(V)\to\V(V^*)$, equivariant for the contragredient action.
\end{enumerate}
\end{corollary}

\begin{proof}
(i) is Lemma~\ref{lem:dist}(ii) with $\ell=2$. For (ii), $\Gamma_T\cap\Gamma_{T'}\cong\ker(T-T')$, so $\dim(\Gamma_T\cap\Gamma_{T'})=\dim U-\rank(T-T')$. For (iii), $(F\otimes k')\cap(G\otimes k')=(F\cap G)\otimes k'$, so all intersection dimensions are preserved, and Lemma~\ref{lem:dist}(i) applies. For (iv), two points of $\V(k^M)$ lie in a common apartment $E_A$, their images lie in $E_{A\cup\{L_0\}}$ for the added line $L_0$, and the Euclidean distance is unchanged. For (v), if $A$ is adapted to $x$ and $y$, the dual frame $A^*$ is adapted to $x^\perp$ and $y^\perp$, and $F_a^\perp$ is spanned by the dual lines of the lines not in $F_a$; so in $E_{A^*}$ the centred level functions of $x^\perp,y^\perp$ are the negatives of those of $x,y$, and distances are preserved.
\end{proof}

Let $d_{\Gr}(W,W')=j-\dim(W\cap W')$ be the Grassmann graph metric on the $j$-dimensional subspaces. By (i) and (ii), the metrics $\sqrt{2d_{\Gr}}$ and $\sqrt{2\rank(T-T')}$, the latter on $\Hom(U,U')$, embed isometrically into Hadamard spaces.

\subsection{Orbits}
\begin{proposition}[cocycle principle]\label{prop:cocycle}
Let $Q$ be a finite group with symmetric generating set $S$, let $\rho_1,\rho_2$ be representations of $Q$ on finite-dimensional $k$-spaces $U,U'$, let $Q$ act on $\Hom(U,U')$ by $g\cdot T=\rho_2(g)T\rho_1(g)^{-1}$, and let $c\colon Q\to\Hom(U,U')$ satisfy $c(gh)=c(g)+g\cdot c(h)$. Then
\[
\gamma(\Cay(Q,S),\V(U\oplus U'))\ge\frac{\E_{g\in Q}\rank c(g)}{\E_{s\in S}\rank c(s)}.
\]
For abelian $Q$ and trivial $\rho_i$, $c$ can be any additive map $Q\to\Hom(U,U')$.
\end{proposition}

\begin{proof}
The cocycle identity makes $\rho(g)(u,u')=(\rho_1(g)u,\rho_2(g)u'+c(g)\rho_1(g)u)$ a representation, and $\rho(g)\Gamma_0=\Gamma_{c(g)}$. By Corollary~\ref{cor:grass}(ii) the orbit of $x_{\Gamma_0}$ has $d(x_{\Gamma_0},gx_{\Gamma_0})^2=2\rank c(g)$. Apply Lemma~\ref{lem:poincare-basic}(i).
\end{proof}

\begin{lemma}[bounded shifts]\label{lem:shift}
Let $F_0\subseteq\dots\subseteq F_\ell=V$ be a filtration with level point $x$, put $F_a=V$ for $a>\ell$, and let $g\in\GL(V)$ satisfy $gF_a\subseteq F_{a+A}$ and $g^{-1}F_a\subseteq F_{a+A}$ for all $a$. Then $d(x,gx)^2\le A^2\dim V$.
\end{lemma}

\begin{proof}
The point $gx$ is the level point of $gF_\bullet$. In a frame adapted to $F_\bullet$ and $gF_\bullet$, let a line $L$ have levels $\alpha$ and $\beta$. From $L\subseteq F_\alpha\subseteq gF_{\alpha+A}$ we get $\beta\le\alpha+A$, and from $L\subseteq gF_\beta\subseteq F_{\beta+A}$ we get $\alpha\le\beta+A$. Hence $d(x,gx)^2=\sum_L(\alpha-\beta)^2\le A^2\dim V$.
\end{proof}
\section{Questions of Eskenazis, Mendel and Naor}\label{sec:emn}

We use the numbering of~\cite{EMN25}, version~1. In~\cite{EMN25}, CAT(0) spaces and Alexandrov spaces of nonnegative curvature are geodesic by definition~\cite[Definitions~6.1 and~6.2]{EMN25}: an Alexandrov space of nonnegative curvature is a geodesic space in which the CAT(0) inequality holds in reverse along every geodesic.

\begin{definition}[{\cite[Definition~4.4]{EMN25}}]\label{def:avg}
A metric space $X$ \emph{coarsely embeds on average} into a metric space $Y$ if there are nondecreasing $\omega,\sigma,\Omega\colon[0,\infty)\to[0,\infty)$ with $\omega(0)=\sigma(0)=0$ and $\omega,\sigma,\Omega\to\infty$, such that every Borel probability measure $\mu$ on $X$ admits $f_\mu\colon\operatorname{supp}\mu\to Y$ with $d_Y(f_\mu x,f_\mu y)\le\Omega(d_X(x,y))$ for $x,y\in\operatorname{supp}\mu$ and
\[
\iint d_Y(f_\mu x,f_\mu y)\,d\mu(x)\,d\mu(y)\ge\sigma\Bigl(\iint\omega(d_X(x,y))\,d\mu(x)\,d\mu(y)\Bigr).
\]
\end{definition}

If $X$ coarsely embeds on average into $Y$ and $X'\subseteq X$ is closed, then $X'$ coarsely embeds on average into $Y$, since a measure on $X'$ is a measure on $X$ with the same support.

\subsection{Isometric embeddings: Question~4.9}
\begin{question}[{\cite[Question~4.9]{EMN25}}]\label{q:emn49}
Does every separable metric space that embeds isometrically in some Aleksandrov space of nonnegative curvature and in some CAT(0) space must coarsely embed on average in Hilbert space?
\end{question}

Eskenazis, Mendel and Naor proved that the bi-Lipschitz analogue fails~\cite[Theorem~4.6]{EMN25}, with a counterexample obtained by $\frac12$-snowflaking high-girth expanders. By Blumenthal's theorem~\cite[Theorem~4.7]{EMN25}, \cite{Blumenthal53}, a geodesic space in which both the CAT(0) condition and its reverse hold is isometric to a convex subset of a Hilbert space.

Let $q$ be a prime power and $M_{\mathrm{fin}}(\F_q)=\bigcup_mM_m(\F_q)$, with $M_m(\F_q)$ embedded in the upper left corner. Put
\[
\varrho_q(A,B)=\sqrt{2\rank(A-B)},\qquad E_q=(M_{\mathrm{fin}}(\F_q),\varrho_q).
\]
Since rank is subadditive and unchanged by padding with zeros, $2\rank(A-B)$ is a metric on $M_{\mathrm{fin}}(\F_q)$ and $\varrho_q$ is its $\frac12$-snowflake.

\begin{theorem}\label{thm:D}
The countable metric space $E_q$ has the following properties.
\begin{enumerate}[label=(\alph*)]
\item It embeds isometrically into a complete CAT(0) space.
\item It embeds isometrically into an Alexandrov space of nonnegative curvature.
\item It does not coarsely embed on average into Hilbert space, nor into $L_p$ for any $1\le p<\infty$.
\end{enumerate}
Hence Question~4.9 has a negative answer.
\end{theorem}

\begin{lemma}\label{lem:bilinear}
Let $H_m=\Cay(M_m(\F_q),R_1)$, where $R_1$ is the set of rank-one matrices. The eigenvalue of the normalised adjacency operator at the character $A\mapsto\psi(\tr B^{\mathsf T}A)$, for a nontrivial additive character $\psi$ of $\F_q$ and $\rank B=r$, is $(q^{2m-r}-2q^m+1)/(q^m-1)^2$. Consequently
\[
\gamma_H(H_m)=\frac{(q^m-1)^2}{(q-1)q^{2m-1}}<\frac{q}{q-1}\le2.
\]
\end{lemma}

The graph $H_m$ is the bilinear forms graph, and its eigenvalues are classical~\cite{Delsarte78}, \cite[\S9.5A]{BCN89}. We include the short computation.

\begin{proof}
Each rank-one matrix is $uv^{\mathsf T}$ for exactly $q-1$ pairs $(u,v)$ of nonzero vectors, and $\tr(B^{\mathsf T}uv^{\mathsf T})=u^{\mathsf T}Bv$. Now $\sum_{u,v\in\F_q^m}\psi(u^{\mathsf T}Bv)=\sum_uq^m[B^{\mathsf T}u=0]=q^{2m-r}$; removing the terms with $u=0$ or $v=0$ gives $q^{2m-r}-2q^m+1$. Dividing by $(q-1)|R_1|=(q^m-1)^2$ yields the eigenvalue. It decreases in $r$, so $\lambda_2$ is the value at $r=1$, and $1-\lambda_2=(q-1)q^{2m-1}/(q^m-1)^2$.
\end{proof}

\begin{lemma}\label{lem:ranktail}
For uniform $A\in M_m(\F_q)$ and $1\le s\le m$, $\Pr(\rank A\le m-s)\le C_qq^{-s^2}$, where $C_q=\prod_{i\ge1}(1-q^{-i})^{-1}\le3.47$. In particular $\Pr(\rank A\ge m-1)>\frac12$.
\end{lemma}

\begin{proof}
$\rank A\le m-s$ if and only if $A$ vanishes on some $s$-dimensional subspace $U$. For fixed $U$ this has probability $q^{-sm}$, and the number of such $U$ is $\prod_{i=0}^{s-1}\frac{q^{m-i}-1}{q^{s-i}-1}\le C_qq^{s(m-s)}$. For $s=2$ the bound is $C_qq^{-4}\le3.47/16<\frac12$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:D}]
(a) By Corollary~\ref{cor:grass}(ii), $\phi_N(A)=x_{\Gamma_A}$ is an isometric embedding of $(M_N(\F_q),\varrho_q)$ into $\V(\F_q^{2N})$. For $A\in M_n(\F_q)$ and $N\ge n$ we write $\phi_N(A)$ for $\phi_N$ of the zero-padding of $A$. Let $X_\infty=\lim_\omega(\V(\F_q^{2N}),\phi_N(0))$ and $\Phi(A)=[(\phi_N(A))_N]$, defined for $N\ge n$; since $d(\phi_N(A),\phi_N(0))=\varrho_q(A,0)$ is bounded, $\Phi(A)\in X_\infty$, and $\Phi$ is isometric. The space $X_\infty$ is a complete CAT(0) space (Section~\ref{sec:prelim}).

(b) For every metric space $(Y,d_Y)$, the space $(Y,d_Y^{1/2})$ embeds isometrically into an ultrapower $\mathcal W$ of the Wasserstein space $P_2(\R^3)$, and $\mathcal W$ is an Alexandrov space of nonnegative curvature~\cite[\S1.4.1]{EMN19}. This rests on~\cite{ANN18} and on~\cite{Otto01,Sturm06,LV09}. Apply this to $Y=M_{\mathrm{fin}}(\F_q)$ with $d_Y=2\rank(A-B)$. The passage from $P_2(\R^3)$ to $\mathcal W$ can be checked as follows. For points $p\notin\{x,y\}$ of a metric space let $\tilde\angle(p;x,y)\in[0,\pi]$ be the angle at $\tilde p$ of a Euclidean triangle $\tilde p\tilde x\tilde y$ with the same side lengths. It depends continuously on the three distances. The geodesic space $P_2(\R^3)$ satisfies the reversed CAT(0) inequality along geodesics~\cite[Theorem~7.3.2]{AGS08}. Hence every quadruple $p,x_1,x_2,x_3$ in $P_2(\R^3)$ with $p\notin\{x_1,x_2,x_3\}$ satisfies the $(1+3)$-point comparison~\cite[Definition~8.2 and Theorem~8.14]{AKP}
\[
\tilde\angle(p;x_1,x_2)+\tilde\angle(p;x_2,x_3)+\tilde\angle(p;x_3,x_1)\le2\pi.
\]
By continuity, the same holds in the complete geodesic space $\mathcal W$. Let $m\in\mathcal W$ be a metric midpoint of $y\ne z$ and let $x\ne m$. Then $\tilde\angle(m;y,z)=\pi$, so $\tilde\angle(m;x,y)+\tilde\angle(m;x,z)\le\pi$, and the law of cosines turns this into
\[
d(x,m)^2\ge\tfrac12d(x,y)^2+\tfrac12d(x,z)^2-\tfrac14d(y,z)^2,
\]
which is trivial if $y=z$ or $x=m$. This reversed midpoint inequality, which is the definition used in~\cite{EMN19}, implies~\cite[Definition~6.2]{EMN25}: if $\varphi$ is a geodesic from $y$ to $z$ and $x$ is a point, the reversed midpoint inequality on subsegments says that the continuous function $t\mapsto d(x,\varphi(t))^2-t^2d(y,z)^2$ is midpoint concave, hence concave, and concavity is the reversed inequality along $\varphi$.

(c) Suppose $\omega,\sigma,\Omega$ witness a coarse embedding on average of $E_q$ into a Hilbert space. Let $\mu_m$ be uniform on $M_m(\F_q)$ and $f=f_{\mu_m}$. Rank-one edges have $\varrho_q=\sqrt2$, so $\|f(A)-f(A+R)\|\le\Omega(\sqrt2)$ for $R\in R_1$. By Lemma~\ref{lem:bilinear} and Cauchy--Schwarz,
\[
\E_{A,B}\|f(A)-f(B)\|\le\bigl(\gamma_H(H_m)\,\E_{A,R}\|f(A)-f(A+R)\|^2\bigr)^{1/2}\le\sqrt2\,\Omega(\sqrt2).
\]
By Lemma~\ref{lem:ranktail} and monotonicity, $\E_{A,B}\,\omega(\varrho_q(A,B))\ge\frac12\omega(\sqrt{2m-2})$, so the left side is at least $\sigma(\frac12\omega(\sqrt{2m-2}))\to\infty$, a contradiction for large $m$.

For $1\le p\le2$, $L_p$ embeds isometrically into $L_1$~\cite{BDK66}, and on a finite set an $L_1$-metric is a nonnegative combination of cut semimetrics $|\one_W(x)-\one_W(y)|$~\cite{DezaLaurent97}. Since $|\one_W(x)-\one_W(y)|=|\one_W(x)-\one_W(y)|^2$, the scalar Poincar\'e inequality gives $\E_{A,B}\|f(A)-f(B)\|_1\le\gamma_H(H_m)\E_{A,R}\|f(A)-f(A+R)\|_1$, and the argument concludes as before. For $2<p<\infty$ the same conclusion follows from Matou\v{s}ek's extrapolation in the form~\cite[Proposition~7.2]{EMN25} (from~\cite[Lemma~52]{Naor21}), which bounds $\E_{A,B}\|f(A)-f(B)\|_p$ by a constant depending on $p$ and $\gamma_H(H_m)$ times $\max_{A,R}\|f(A)-f(A+R)\|_p$; finite subsets of $L_p$ embed into $\ell_p$ with distortion arbitrarily close to $1$.
\end{proof}

\begin{remark}\label{rem:D}
(i) The space $E_q$ has Markov type $2$ with constant $1$, because $\varrho_q^2$ is a metric. It has sharp metric cotype $2$ by~\cite{EMN19}, since it lies in a CAT(0) space. For the same reason as for Markov type, $E_q$ is Markov $2$-convex in the sense of~\cite{LNP09}, with constant at most $2$. Indeed, let $(Z_t)_{t\in\Z}$ be a Markov chain on a finite state space, $f$ a map from the state space to $E_q$, and $(\tilde Z_t)$ the chain that agrees with $(Z_t)$ up to time $s=t-2^k$ and then evolves independently. The triangle inequality for $\varrho_q^2$ along both chains gives
\[
\E\,\varrho_q(f(Z_t),f(\tilde Z_t))^2\le2\sum_{j=s+1}^{t}\E\,\varrho_q(f(Z_j),f(Z_{j-1}))^2,
\]
and summing over $t$ with weight $4^{-k}$ and then over $k\ge0$ bounds the square of the constant by $\sum_{k\ge0}2^{1-k}=4$. The same argument applies to the half-snowflake of every metric space. Theorem~\ref{thm:D} is therefore an isometric form of~\cite[Corollary~4.12]{EMN25}. The isometric embedding of $(M_N(\F_2),\varrho_2)$ into the Bruhat--Tits building of $\GL_{2N}(\F_2((t)))$ mentioned in~\S\ref{subsec:intro-emn}, from~\cite[\S2]{GHvpvnp}, sends $A$ to the lattice $t\mathcal O^{2N}+\mathcal O\{(x,Ax):x\in\F_2^N\}$, where $\mathcal O=\F_2[[t]]$; Stapleton~\cite{Stapleton26} gives an equivalent embedding into the building of $\SL_{2N}(\F_2((t)))$. For $q=2$ the vector building $\V(\F_2^{2N})$ used in~(a) is the tangent cone of the building of $\PGL_{2N}(\F_2((t)))$ at the vertex $[\mathcal O^{2N}]$~\cite[\S II.10A]{BH}.

(ii) A proper variant. Let $Y=\bigsqcup_mM_m(\F_q)$ with $d_Y(A,B)=2\rank(A-B)$ inside $M_m(\F_q)$ and $d_Y(A,B)=2\max(m,m')$ for $A\in M_m(\F_q)$, $B\in M_{m'}(\F_q)$, $m\ne m'$. This is a metric with finite balls. The map sending $A\in M_m(\F_q)$ to the point with $x_{\Gamma_A}$ in the $m$-th factor and the apex in the others, $\sqrt{m/2}\,e_m$ in $\ell_2$, and $\one_{[0,m]}$ in $L_2[0,\infty)$ is an isometric embedding of $(Y,d_Y^{1/2})$ into $(\prod_m\V(\F_q^{2m}))_{\ell_2}\times\ell_2\times L_2[0,\infty)$. Indeed the apex is at distance $\sqrt{m/2}$ from $x_{\Gamma_A}$, and across clusters the squared distance is $\frac m2+\frac{m'}2+\frac m2+\frac{m'}2+|m-m'|=2\max(m,m')$. So $(Y,d_Y^{1/2})$ is a countable proper metric space with properties (a)--(c).

(iii) The vector building $\V(\F_q^n)$, $n\ge4$, has Euclidean distortion greater than $\sqrt{(\lfloor n/2\rfloor-1)/2}$, uniformly in $q$. Indeed, let $m=\lfloor n/2\rfloor$, so that $(M_m(\F_q),\varrho_q)\subseteq\V(\F_q^{2m})\subseteq\V(\F_q^n)$ by Corollary~\ref{cor:grass}. A map into a Hilbert space with $|x-y|\le\|h(x)-h(y)\|\le c|x-y|$ gives $2\E_{A,B}\rank(A-B)\le c^2\gamma_H(H_m)\cdot2$, while $\E|\ker A|=1+(q^m-1)q^{-m}<2$ and Jensen's inequality give $\E\rank A>m-\log_q2\ge m-1$. Hence $c^2>(m-1)/\gamma_H(H_m)>(m-1)/2$. Theorem~\ref{thm:distortion} determines the sharp order.
\end{remark}

\subsection{Geodesic examples: Questions~4.10 and~4.13}\label{subsec:geodesic}
\begin{question}[{\cite[Question~4.10]{EMN25}}]\label{q:emn410}
Does every geodesic metric space that embeds bi-Lipschitzly in some Alexandrov space of nonnegative curvature and in some CAT(0) space must coarsely embed on average in Hilbert space?
\end{question}

\begin{question}[{\cite[Question~4.13]{EMN25}}]\label{q:emn413}
Does there exist a geodesic metric space with both sharp metric cotype~$2$ and Enflo type~$2$ that does not embed coarsely on average in Hilbert space?
\end{question}

A \emph{metric graph with geodesic edges} is a metric graph $K$ with vertex set $S$ in which every edge $[a,b]$ has length equal to $d_K(a,b)$. The basic example is the \emph{metric hull} $K(S)$ of a metric space $(S,\varrho)$: the complete graph on $S$ with an edge of length $\varrho(a,b)$ for each pair $a\ne b$. Since $\varrho$ satisfies the triangle inequality, $d_{K(S)}=\varrho$ on $S$, and every edge is a geodesic. In a metric graph with geodesic edges, a shortest path from an interior point of an edge leaves the edge through an endpoint; so if $p,p'$ lie on different edges, then
\begin{equation}\label{eq:graphdist}
d_K(p,p')=\min_{u,w}\bigl(d_K(p,u)+d_K(u,w)+d_K(w,p')\bigr),
\end{equation}
over the endpoints $u$ of the edge of $p$ and $w$ of the edge of $p'$. In particular $K(S)$ is a geodesic space for every metric space $S$, and $S$ is a closed subset of it. For a point $p$ of an edge, let $h(p)$ be its distance to the nearer endpoint.

The following lemma is the edge-bulging construction of~\cite[Lemma~5.14]{EMN25}, which is stated there for Hilbert space targets. Its proof works for geodesic targets without change. This type of extension was studied in~\cite{MMMR18}, where it was called a bi-Lipschitz outer extension.

\begin{lemma}\label{lem:bulge}
Let $K$ be a metric graph with geodesic edges, with vertex set $S$ and edge set $\mathcal E$. Let $(Y,d_Y)$ be a geodesic space and $f\colon S\to Y$ with $d_K(a,b)\le d_Y(fa,fb)\le Ld_K(a,b)$ for some $L\ge1$. Then $K$ embeds into $Y\times\ell_2(\mathcal E)$, with the $\ell_2$-product metric, with distortion at most $\sqrt2(L+1)(2L+1)$.
\end{lemma}

\begin{proof}
For each edge $e=[a,b]$ of length $\ell_e$ fix a constant-speed geodesic $\gamma_e\colon[0,\ell_e]\to Y$ from $f(a)$ to $f(b)$, so of speed $d_Y(fa,fb)/\ell_e\in[1,L]$. For $p\in e$ at distance $s$ from $a$ put $\Phi(p)=(\gamma_e(s),h(p)\,\one_e)$; on vertices $\Phi=(f,0)$. Write $\Phi=(\Phi_Y,\Phi_2)$.

If $p,p'$ lie on the same edge at positions $s,s'$, then $d_K(p,p')=|s-s'|$, the $Y$-components are at distance between $|s-s'|$ and $L|s-s'|$, and $|h(p)-h(p')|\le|s-s'|$. So $d_K(p,p')\le\|\Phi p-\Phi p'\|\le\sqrt{L^2+1}\,d_K(p,p')$.

Let $p,p'$ lie on different edges, put $h=h(p)$, $h'=h(p')$ and $\eta=h+h'$, let $u,w$ be the endpoints nearest to $p,p'$, and put $r=d_K(u,w)$. Then $d_K(p,p')\le\eta+r$. The point $\Phi_Y(p)$ is within $Lh$ of $f(u)$ along $\gamma_e$, and likewise for $p'$, so $d_Y(\Phi_Yp,\Phi_Yp')\ge r-L\eta$. Moreover $\|\Phi_2p-\Phi_2p'\|=(h^2+h'^2)^{1/2}\ge\eta/\sqrt2$, because different edges give orthogonal vectors. If $r\ge2L\eta$, then $\|\Phi p-\Phi p'\|\ge r/2\ge d_K(p,p')/3$, since $d_K(p,p')\le r+\eta\le\frac32r$. Otherwise $d_K(p,p')<(2L+1)\eta$ and $\|\Phi p-\Phi p'\|\ge\eta/\sqrt2>d_K(p,p')/(\sqrt2(2L+1))$. For the upper bound choose endpoints $u',w'$ realising~\eqref{eq:graphdist}. Then $d_Y(\Phi_Yp,\Phi_Yp')\le L\,d_K(p,u')+L\,d_K(u',w')+L\,d_K(w',p')=L\,d_K(p,p')$ and $\|\Phi_2p-\Phi_2p'\|\le h+h'\le d_K(p,p')$.

Altogether $d_K(p,p')/(\sqrt2(2L+1))\le\|\Phi p-\Phi p'\|\le(L+1)d_K(p,p')$.
\end{proof}

If $Y$ is a CAT(0) space or an Alexandrov space of nonnegative curvature, then so is $Y\times\ell_2(\mathcal E)$~\cite[Proposition~6.4]{EMN25}, and it is geodesic.

\begin{theorem}\label{thm:E}
Let $K$ be either $K(E_q)$, or $K(\sqrt{\mathcal E})$ for the space $\sqrt{\mathcal E}$ of~\cite[Theorem~4.6]{EMN25}, or the following proper example: the complete metric graphs $K(M_m(\F_q),\varrho_q)$, $m\ge1$, joined in a chain by bridges $[0_m,0_{m+1}]$ of lengths $\ell_m\ge1$. Then:
\begin{enumerate}[label=(\alph*)]
\item $K$ is a geodesic space that embeds bi-Lipschitzly into a CAT(0) space and into an Alexandrov space of nonnegative curvature, and it does not coarsely embed on average into Hilbert space. So Question~4.10 has a negative answer. The third example is moreover proper.
\item $K$ has sharp metric cotype $2$, Enflo type $2$ and Markov type $2$. So Question~4.13 has a positive answer, also when Enflo type is strengthened to Markov type.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) For $K(E_q)$, apply Lemma~\ref{lem:bulge} with $L=1$ to the isometric embeddings of Theorem~\ref{thm:D}(a),(b); their targets are geodesic, being ultralimits of geodesic spaces. For $K(\sqrt{\mathcal E})$ use the bi-Lipschitz embeddings of~\cite[Theorem~4.6]{EMN25}, rescaled so that they do not contract distances; rescaling preserves both classes~\cite[Observation~6.3]{EMN25}, and the targets are geodesic by~\cite[Definitions~6.1 and~6.2]{EMN25}.

For the chain, the vertex metric is $\varrho_q$ inside each cluster, and $d_K(A,B)=\varrho_q(A,0)+T_{mm'}+\varrho_q(0,B)$ for $A\in M_m(\F_q)$, $B\in M_{m'}(\F_q)$, $m<m'$, where $T_{mm'}=\sum_{j=m}^{m'-1}\ell_j$; a path between vertices of one cluster that leaves the cluster passes twice through $0_m$, so it is not shorter than the edge. Send $A\in M_m(\F_q)$ to the point of $(\prod_j\V(\F_q^{2j}))_{\ell_2}\times\R$, pointed at the $x_{\Gamma_0}$, with $x_{\Gamma_A}$ in the factor $j=m$, $x_{\Gamma_0}$ in the other factors, and $t_m=\sum_{j<m}\ell_j$ in $\R$. Inside a cluster this is isometric, and across clusters the squared distance is $\varrho_q(A,0)^2+T_{mm'}^2+\varrho_q(0,B)^2$, which lies between $d_K(A,B)^2/3$ and $d_K(A,B)^2$. The same construction with the isometric embeddings of Theorem~\ref{thm:D}(b) of each $M_j(\F_q)$ into an Alexandrov space $Z_j$ of nonnegative curvature gives an embedding of distortion at most $\sqrt3$ into $(\prod_jZ_j)_{\ell_2}\times\R$, which is an Alexandrov space of nonnegative curvature~\cite[Proposition~6.4]{EMN25}. Both targets are geodesic, so Lemma~\ref{lem:bulge} applies. The chain is locally finite with edge lengths at least $1$, so it is proper and geodesic.

In all three cases $K$ contains, as closed subsets with the restricted metric, either $E_q$, or $\sqrt{\mathcal E}$, or all the $(M_m(\F_q),\varrho_q)$. The proof of Theorem~\ref{thm:D}(c), respectively~\cite[Theorem~4.6]{EMN25}, uses only measures on these subsets, so $K$ does not coarsely embed on average into Hilbert space.

(b) These invariants are inherited by subsets and preserved under bi-Lipschitz maps, up to constants. Sharp metric cotype $2$ holds for CAT(0) spaces~\cite{EMN19}, and Markov type $2$ holds for Alexandrov spaces of nonnegative curvature~\cite{Ohta09}, so $K$ inherits both from its two targets. Enflo type $2$ is inherited from the CAT(0) side by Remark~\ref{rem:enflo}.
\end{proof}

\begin{remark}\label{rem:enflo}
As noted in~\S\ref{subsec:intro-emn}, known facts already answer Question~4.13 as literally stated; we recall the argument. Theorem~\ref{thm:E}(b) concerns the stronger Markov-type reading. That CAT(0) spaces have Enflo type $2$ is recorded in~\cite[Table~1 and the paragraph after it]{EMN19} and in~\cite[Remark~4.1]{Naor14}, with reference to~\cite{Ohta09b}. Every CAT(0) space has Enflo's roundness $2$: for points $x,y,z,w$ and the midpoint $m$ of $x,z$, the CAT(0) inequality bounds $d(y,m)^2$ by $\frac12d(y,x)^2+\frac12d(y,z)^2-\frac14d(x,z)^2$, and similarly for $w$; together with $d(y,w)^2\le2d(y,m)^2+2d(m,w)^2$ this gives
\[
d(x,z)^2+d(y,w)^2\le d(x,y)^2+d(y,z)^2+d(z,w)^2+d(w,x)^2.
\]
Enflo's induction over the cube~\cite{Enflo69} turns roundness $2$ into Enflo type $2$ with constant $1$. Since CAT(0) spaces also have sharp metric cotype $2$~\cite{EMN19}, any geodesic CAT(0) space containing a bi-Lipschitz copy of $\sqrt{\mathcal E}$, for instance the CAT(0) target of~\cite[Theorem~4.6]{EMN25}, has the properties required in Question~4.13. Such spaces need not have Markov type $2$: CAT(0) spaces containing bi-Lipschitz copies of bounded-degree expanders, such as the cones of~\cite{Kondo12,MN15}, have no nontrivial Markov type. It is asserted in~\cite[\S4.2]{EMN25}, citing unpublished work of Austin and Naor, that Alexandrov spaces of nonnegative curvature are Markov $2$-convex. For $E_q$ itself, Markov $2$-convexity holds by Remark~\ref{rem:D}(i).
\end{remark}

We now make precise the claim about Blumenthal's theorem in~\S\ref{subsec:intro-emn}: by Theorems~\ref{thm:D} and~\ref{thm:E} respectively, neither its geodesic hypothesis nor the isometric nature of the embeddings can be dropped, even for coarse embeddability on average. Conversely, a geodesic space that embeds isometrically into both classes satisfies both comparison inequalities along its own geodesics, since these are geodesics of each target, so Blumenthal's theorem applies to it.

\subsection{Extrapolation for every CAT(0) space: Question~4.18}
\begin{question}[{\cite[Question~4.18]{EMN25}}]\label{q:emn418}
Is it true that for any CAT(0) space $X$, any $p,q\in[1,\infty)$ and a regular graph $G$, $\gamma_p(G,X)\le f_{p,q}(\gamma_q(G,X))$ for some monotonous non-decreasing functions $f_{p,q}\colon[1,\infty)\to[1,\infty)$?
\end{question}

For Banach spaces this is the extrapolation of Matou\v{s}ek~\cite{Matousek97} (for general $q$ see~\cite[Lemma~5.5]{BLMN05}) and de Laat--de la Salle~\cite{dLdlS21} (see also~\cite{Mimura15,Cheng16}), with $\gamma_p\lesssim_{p,q}\gamma_q^{\max(1,p/q)}$. For the class of all Hadamard spaces it is~\cite[Theorem~4.15]{EMN25}. For an arbitrary metric target $X$ and a $d$-regular graph $G$ with Cheeger constant $h(G)$, Altschuler, Dodos, Tikhomirov and Tyros prove an extrapolation with constants depending on $d$ and $h(G)$~\cite[Theorem~1.2 and Theorem~4.5]{ADTT}.\footnote{In~\cite{ADTT} Question~4.18 is called Question~1.18, with reference to a forthcoming companion paper of Eskenazis, Mendel and Naor.} Testing~\eqref{eq:poincare} on maps with two values gives $d/h(G)\le2\gamma_q(G,X)$ whenever $X$ has at least two points, so their theorem implies the bound of Question~4.18 for each fixed degree; the constants deteriorate as $d\to\infty$, and they ask whether the dependence on $d$ and $h(G)$ is needed~\cite[Remark~1.3]{ADTT}.

\begin{theorem}\label{thm:F}
Let $X$ be a CAT(0) space and $G$ a finite connected regular graph.
\begin{enumerate}[label=(\roman*)]
\item If $0<q\le p<\infty$ and $p\ge1$, then $\gamma_p(G,X)\le\bigl[2^{p+1}5^{p/2}(p/q)^q\gamma_q(G,X)\bigr]^{p/q}$.
\item If $1\le p\le q<\infty$, then $\gamma_p(G,X)\le5^{q/2}2^q(q/p)^q2^{q/p-1}\gamma_q(G,X)$.
\end{enumerate}
\end{theorem}

In the notation of Question~4.18 one may take $f_{p,q}(\gamma)=C_{p,q}\gamma^{\max(1,p/q)}$: the exponents are those of the Banach case and the constants do not depend on the graph. Consequently, for each CAT(0) space $X$, being an $X$-expander with one power $p\in[1,\infty)$ is equivalent to being one with every power in $[1,\infty)$; this individual-space form of~\cite[Corollary~4.16]{EMN25} does not require Hadamard expanders to exist.

Both sides of~\eqref{eq:poincare} are continuous in the points and the completion of a CAT(0) space is CAT(0)~\cite[Chapter~II.3]{BH}, so we may and do assume that $X$ is complete. For $a>0$ let $P_a(r,\xi)=(r^a,\xi)$ be the radial power map of a Euclidean cone; on the cone, $d((r,\xi),(s,\eta))^2=(r-s)^2+4rs\sin^2(\theta/2)$ with $\theta=\min(\angle(\xi,\eta),\pi)$.

\begin{lemma}\label{lem:cones}
Let $T$ be a Euclidean cone, $y=(r,\xi)$, $y'=(s,\eta)$ and $M=\max(r,s)$.
\begin{enumerate}[label=(\roman*)]
\item For $0<a\le1$, $d(P_ay,P_ay')\le\sqrt{1+4^{1-a}}\,d(y,y')^a\le\sqrt5\,d(y,y')^a$.
\item For $\beta\ge1$, $d(P_\beta y,P_\beta y')\le\beta M^{\beta-1}d(y,y')$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $d=d(y,y')$. (i) $|r^a-s^a|\le|r-s|^a\le d^a$, and $4(rs)^a\sin^2(\theta/2)\le4(rs\sin^2(\theta/2))^a\le4(d^2/4)^a$. (ii) $|r^\beta-s^\beta|\le\beta M^{\beta-1}|r-s|$ and $(rs)^\beta\le rs\,M^{2\beta-2}$, so $d(P_\beta y,P_\beta y')^2\le\beta^2M^{2\beta-2}\bigl((r-s)^2+4rs\sin^2(\theta/2)\bigr)$.
\end{proof}

\begin{lemma}\label{lem:tangentcone}
For every $b\in X$ and $q>0$, $\gamma_q(G,T_bX)\le\gamma_q(G,X)$.
\end{lemma}

\begin{proof}
The points $(t,[x]_b)$ with $x\in X\setminus\{b\}$, together with the apex, are dense in $T_bX$, and both sides of~\eqref{eq:poincare} are continuous, so it suffices to treat $F\colon V\to T_bX$ with values of this form. Cone homotheties multiply all distances by the same factor, so we may assume $F(v)=(t_v,[x_v]_b)$ with $t_v\le d(b,x_v)$. Then $F(v)=\Log_b(y_v)$ for the point $y_v\in[b,x_v]$ at distance $t_v$ from $b$. Apply~\eqref{eq:poincare} in $X$ to $v\mapsto\lambda[b,y_v]$, divide by $\lambda^q$ and let $\lambda\to0$, using~\eqref{eq:tangent-limit}.
\end{proof}

Lemma~\ref{lem:tangentcone} also follows from~\cite[Proposition~5.8]{Toyoda16}, by which $T_bX$ embeds isometrically into the ultralimit $\lim_\omega(X,nd,b)$, together with Lemma~\ref{lem:poincare-basic}(iii), whose proof works for every exponent $q>0$ in place of~$2$.

\begin{lemma}\label{lem:centring}
Let $Z$ be a Hadamard space, $z_v\in Z$ for $v\in V$ with barycentre $\beta$, and $p\ge1$. Then $\E_vd(z_v,\beta)^p\le\E_{u,v}d(z_u,z_v)^p$.
\end{lemma}

\begin{proof}
For each $z$, Jensen's inequality and the $W_1$-contraction of barycentres (Section~\ref{sec:bary}) give $\E_vd(z,z_v)^p\ge(\E_vd(z,z_v))^p\ge d(z,\beta)^p$. Put $z=z_u$ and average over $u$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:F}]
Let $f\colon V\to X$ be nonconstant and put $\Pi=\E_{u,v}d(f(u),f(v))^p$ and $\mathcal E_p=\E_{uv\in E}d(f(u),f(v))^p$. Let $b$ be the barycentre of $f_\#(\mathrm{unif}_V)$, $Y=T_bX$ and $F=\Log_b\circ f$. Then $|F(v)|=d(b,f(v))$, the barycentre of $F_\#(\mathrm{unif}_V)$ is the apex (Section~\ref{sec:bary}), $F$ is $1$-Lipschitz, and $\gamma_q(G,Y)\le\gamma_q(G,X)$ by Lemma~\ref{lem:tangentcone}. Put $\mathcal A=\E_v|F(v)|^p$ and $\mathcal B=\E_{u,v}d(F(u),F(v))^p$. By Lemma~\ref{lem:centring} in $X$, $\mathcal A\le\Pi$; by the triangle inequality, $\Pi\le2^p\mathcal A$; and Lemma~\ref{lem:centring} in $Y$ shows that $\mathcal B\ge\mathcal A\ge2^{-p}\Pi$. Let $g=P_{p/q}\circ F$, so $|g|^q=|F|^p$ and $\E_v|g(v)|^q=\mathcal A\le\Pi$. Since $G$ is regular, $\E_{uv\in E}\max(|F(u)|,|F(v)|)^p\le2\mathcal A$ and $\E_{u,v}\max(|g(u)|,|g(v)|)^q\le2\mathcal A$.

(i) $q\le p$. By Lemma~\ref{lem:cones}(ii) with $\beta=p/q$ and H\"older's inequality with exponents $p/(p-q)$ and $p/q$,
\begin{align*}
\E_{uv\in E}d(g(u),g(v))^q&\le(p/q)^q\,\E_{uv\in E}\bigl[\max(|F(u)|,|F(v)|)^{p-q}d(F(u),F(v))^q\bigr]\\
&\le(p/q)^q(2\Pi)^{(p-q)/p}\mathcal E_p^{q/p}.
\end{align*}
By Lemma~\ref{lem:cones}(i) applied to $F=P_{q/p}\circ g$, we have $d(F(u),F(v))^p\le5^{p/2}d(g(u),g(v))^q$, so $\E_{u,v}d(g(u),g(v))^q\ge5^{-p/2}\mathcal B\ge5^{-p/2}2^{-p}\Pi$. The $q$-Poincar\'e inequality for $g$ in $Y$ gives
\[
5^{-p/2}2^{-p}\Pi\le\gamma_q(G,X)(p/q)^q(2\Pi)^{(p-q)/p}\mathcal E_p^{q/p},
\]
that is, $\Pi\le[2^{p+1}5^{p/2}(p/q)^q\gamma_q(G,X)]^{p/q}\mathcal E_p$, since $2^p\cdot2^{1-q/p}\le2^{p+1}$. This part did not use $q\ge1$.

(ii) $p\le q$. By Lemma~\ref{lem:cones}(i) with $a=p/q$, $\E_{uv\in E}d(g(u),g(v))^q\le5^{q/2}\mathcal E_p$. By Lemma~\ref{lem:cones}(ii) applied to $F=P_{q/p}\circ g$ and H\"older's inequality with exponents $q/(q-p)$ and $q/p$,
\[
2^{-p}\Pi\le\mathcal B\le(q/p)^p(2\Pi)^{1-p/q}\bigl(\E_{u,v}d(g(u),g(v))^q\bigr)^{p/q},
\]
so $\E_{u,v}d(g(u),g(v))^q\ge2^{-q}(p/q)^q2^{1-q/p}\Pi$. The $q$-Poincar\'e inequality for $g$ in $Y$ gives
\[
2^{-q}(p/q)^q2^{1-q/p}\Pi\le5^{q/2}\gamma_q(G,X)\mathcal E_p,
\]
which is (ii).
\end{proof}

\begin{remark}\label{rem:EMNprop82}
In~\cite[Proposition~8.2]{EMN25} the case $p\ge q$ for the class of all Hadamard spaces is proved by applying the $q$-Poincar\'e inequality to maps into a single tangent cone; Lemma~\ref{lem:tangentcone} lets that argument work for an individual space. For $p<q$, \cite{EMN25} uses metric transforms~\cite[Proposition~8.1]{EMN25}, which leave $X$; the proof above stays in $T_bX$. The case $p<1$ for an individual space is not covered by Theorem~\ref{thm:F}.
\end{remark}
\section{Vector buildings as Hadamard targets}\label{sec:targets}

Lubotzky and Zelmanov~\cite[Examples~4.I, 4.IV and~4.VI]{LZ08} observed that, for any field $F$ with extensions of infinitely many degrees, the degree filtration of $F[t]/(f)$ and similar filtrations of matrix algebras are almost invariant under the standard generators. They used this to show that the $\F_p$-linear representations of $\SL_d(\F_p[t])$ are not uniform dimension expanders, and that the same holds over every field $F$ for $\EL_d(\Z\langle x,y\rangle)$. In this section we build weighted flags in vector buildings from these filtrations and use them to show that the Cayley graphs of the corresponding finite groups have Poincar\'e constants with respect to vector buildings that grow at a quadratic rate; for $\SL_3$ over $\F_2$, \cite[\S5.2]{GHmiddle} obtains a linear rate from a single subspace. Throughout, Cayley graphs $\Cay(Q,S)$ have edges $\{g,gs\}$; for a multiset $S$ they are regular multigraphs, and~\eqref{eq:poincare} is read with multiplicities.

\subsection{The shift-flag theorem}\label{subsec:shiftflag}
\begin{theorem}\label{thm:shiftflag}
Let $k$ be a finite field with $q$ elements, $R$ a finitely generated associative unital $k$-algebra, and $X\ni1$ a finite subset that generates $R$ as a ring. Let $n\ge3$, and let $S=\{e_{ij}(r)^{\pm1}:i\ne j,\ r\in X\}\subseteq\EL_n(R)$. Let $W$ be a simple left $R$-module with $\dim_kW=D\ge2$, and let $0=P_0\subset P_1\subset\dots\subset P_D=W$ be a complete flag of $k$-subspaces with $rP_a\subseteq P_{a+1}$ for all $r\in X$ and $a<D$. Let $X_0=\{r\in X:rP_a\subseteq P_a\text{ for all }a\}$ and $\varphi=|X\setminus X_0|/|X|$. Let $G_W$ be the image of $\EL_n(R)$ in $\GL_k(W^n)$. Then
\[
\gamma(\Cay(G_W,S),\V(W^n))\ge\frac{(n/3)(D^3-D)-2(D-1)^2\log_q2}{2\varphi(D-1)}=\frac{n}{6\varphi}D(D+1)-\frac{(D-1)\log_q2}{\varphi}.
\]
\end{theorem}

\begin{proof}
\emph{Generation and transitivity.} Products $e_{ij}(r)e_{ij}(r')=e_{ij}(r+r')$ and commutators $[e_{ij}(r),e_{jl}(r')]=e_{il}(rr')$ for distinct $i,j,l$ show that $S$ generates $\EL_n(R)$, because $X$ generates $R$ as a ring. The image $\bar R$ of $R$ in $\End_k(W)$ is simple artinian, so $\bar R\cong M_m(\Delta)$ with $\Delta=\End_R(W)$ a finite division ring, hence a field, and $W\cong\Delta^m$. So $G_W=\EL_n(M_m(\Delta))$. This group contains all elementary transvections of $\GL_{nm}(\Delta)$: those between different blocks directly, and those inside a block as commutators of two transvections through a third block. Hence $G_W=\SL_{nm}(\Delta)$, which acts transitively on $W^n\setminus0$.

\emph{The witness.} We have $\varphi>0$: otherwise every $r\in X$ preserves $P_1$, hence so does the ring $R$ generated by $X$, and $P_1$ is a proper nonzero submodule of the simple module $W$, because $D\ge2$. Let $x$ be the level point of $F_a=P_a^n$, $0\le a\le D$, so $\dim F_a=na$. Generators $e_{ij}(r)^{\pm1}$ with $r\in X_0$ preserve every $F_a$ and fix $x$. Let $s=e_{ij}(\varepsilon r)$ with $r\in X\setminus X_0$, $\varepsilon=\pm1$, and $1\le a,b\le D-1$. Then $\dim(F_a\cap sF_b)$ is the dimension of the space of $v\in F_b$ with $v_l\in P_a$ for $l\ne i$ and $v_i+\varepsilon rv_j\in P_a$. If $a>b$, every $v\in F_b$ qualifies, because $rP_b\subseteq P_{b+1}\subseteq P_a$; the dimension is $nb$. If $a<b$, the coordinates $v_l$, $l\ne i$, range over $P_a$, and then $v_i$ ranges over the coset $P_a-\varepsilon rv_j$ of $P_a$ inside $P_b$; the dimension is $na$. If $a=b$, we need $v_l\in P_a$ for $l\ne i$, $v_i\in P_a$ and $rv_j\in P_a$; since $\{w\in P_a:rw\in P_a\}\supseteq P_{a-1}$, the dimension is at least $na-1$. By Lemma~\ref{lem:dist}(ii), $d(x,sx)^2\le2(D-1)$, and hence $\E_{s\in S}d(x,sx)^2\le2\varphi(D-1)$.

\emph{Random elements.} Let $g\in G_W$ be uniform. By transitivity, each nonzero $w\in F_a$ lies in $gF_b$ with probability $(q^{nb}-1)/(q^{nD}-1)$, so
\[
\E\,q^{\dim(F_a\cap gF_b)}=1+\frac{(q^{na}-1)(q^{nb}-1)}{q^{nD}-1}.
\]
If $a+b\le D$ the fraction is at most $1$. If $c=n(a+b-D)>0$, then $c\ge3$, and the right side divided by $q^c$ is at most $q^{-c}+q^{nD}/(q^{nD}-1)\le\frac18+\frac{64}{63}<2$, because $nD\ge6$ (recall $n\ge3$ and $D\ge2$). By Jensen's inequality, $\E\dim(F_a\cap gF_b)\le\max(0,n(a+b-D))+\log_q2$. Since $\min(a,b)-\max(0,a+b-D)=\min(\min(a,b),D-\max(a,b))$ and $\sum_{a,b=1}^{D-1}\min(\min(a,b),D-\max(a,b))=(D^3-D)/6$, Lemma~\ref{lem:dist}(ii) gives
\[
\E_gd(x,gx)^2\ge\tfrac n3(D^3-D)-2(D-1)^2\log_q2.
\]
Lemma~\ref{lem:poincare-basic}(i) completes the proof.
\end{proof}

For the identity used above, note that $\min(\min(a,b),D-\max(a,b))$ is the number of integers $c\ge1$ with $c\le\min(a,b)$ and $\max(a,b)\le D-c$. Summing over $a,b$ first gives $\sum_{c\ge1}(D+1-2c)_+^2$, the sum of the squares of the positive integers below $D$ of the same parity as $D-1$; it equals $(D^3-D)/6$, by induction from $D-2$ to $D$.

Property~(T) of $\EL_n(R)$ for $n\ge3$ and every finitely generated ring $R$~\cite{EJZ10} implies that the graphs $\Cay(G_W,S)$ form an expander family as $W$ varies~\cite[Proposition~3.3.1]{Lubotzky94}. Since their diameters are $O(\log|G_W|)$, Lemma~\ref{lem:poincare-basic}(ii) gives the upper bound $\gamma_{\Had}=O(\log^2|G_W|)$.

\begin{corollary}[function fields]\label{cor:ff}
Let $p$ be a prime, $n\ge3$, and $f\in\F_p[t]$ irreducible of degree $D\ge2$. For $G_f=\Cay(\SL_n(\F_p[t]/(f)),\{e_{ij}(1)^{\pm1},e_{ij}(t)^{\pm1}\})$,
\[
\gamma_{\Had}(G_f)\ge\gamma(G_f,\V(\F_p^{nD}))\ge\tfrac n3D(D+1)-2(D-1).
\]
The graphs $G_f$ are bounded-degree expanders with $\gamma_{\Had}(G_f)=\Theta(\log^2|G_f|)$; by~\cite[Theorem~1.4]{dlS19} and~\cite{Lafforgue08} they are super-expanders.
\end{corollary}

\begin{proof}
Apply Theorem~\ref{thm:shiftflag} with $R=\F_p[t]$, $X=\{1,t\}$, $W=\F_p[t]/(f)$ and $P_a$ the classes of polynomials of degree less than $a$; here $\varphi=\frac12$ and $\log_p2\le1$. The group $\SL_n(\F_p[t])$ has property~(T)~\cite{EJZ10}; alternatively, it is a lattice in $\SL_n(\F_p((1/t)))$~\cite[\S0.6]{BP89}, so~\cite[Theorems~1.4.15 and~1.7.1]{BHV08} apply. For super-expansion, Lafforgue's argument~\cite{Lafforgue08} applies to $\SL_n(\F_p[t])$, $n\ge3$, which has de la Salle's strong Banach property~(T)~\cite[Theorem~1.4]{dlS19}.
\end{proof}

These graphs have girth at most $4$, since $e_{12}(1)$ and $e_{13}(1)$ commute. For $p=3$ their girth is $3$. Hence the Gromov--Kondo cones of Remark~\ref{rem:sharp}, which need girth comparable to the diameter, do not apply to them.

\begin{corollary}[unbounded rank]\label{cor:ur}
Let $p$ be a prime and $k\ge2$, let $\sigma\in M_k(\F_p)$ be the cyclic shift $e_l\mapsto e_{l+1}$ (indices mod $k$), and let $E_{11}$ be the first matrix unit. For $G_k=\Cay(\SL_{3k}(\F_p),\{e_{ij}(I)^{\pm1},e_{ij}(\sigma)^{\pm1},e_{ij}(E_{11})^{\pm1}\})$, viewed as block matrices,
\[
\gamma_{\Had}(G_k)\ge\tfrac32k(k+1)-3(k-1)\log_p2,
\]
which is of order $\log|G_k|$. The $G_k$ form an expander family.
\end{corollary}

\begin{proof}
Apply Theorem~\ref{thm:shiftflag} with $R=\F_p\langle x,y\rangle$, $X=\{1,x,y\}$, $W=\F_p^k$ with $x\mapsto\sigma$, $y\mapsto E_{11}$, and $P_a=\spn(e_1,\dots,e_a)$. Since $\sigma^aE_{11}\sigma^{-b}=E_{1+a,1+b}$, the image of $R$ is $M_k(\F_p)$, so $W$ is simple. Here $\sigma P_a\subseteq P_{a+1}$, the elements $1$ and $E_{11}$ preserve every $P_a$, and $\varphi=\frac13$. Expansion follows from property~(T) of $\EL_3(\F_p\langle x,y\rangle)$~\cite{EJZ10}; this is an instance of Kassabov's method for unbounded-rank expanders~\cite{Kassabov07}.
\end{proof}

The trivial upper bound is $O(\log^2|G_k|)$, and we do not know the true order. For the two-sided marking below we obtain a lower bound of the same order. It does not follow from Corollary~\ref{cor:ur} by comparing word lengths: the one-sided flag $P_a=\spn(e_1,\dots,e_a)$ is not shifted boundedly by $\sigma^{-1}$, and $|e_{ij}(\sigma^{-1})|\ge\sqrt{k/2}$ in the generators of Corollary~\ref{cor:ur}. Indeed, let $x$ be the level point of $F_a=P_a^3$ and $s'=e_{ij}(\sigma^{-1})$. For $1\le b\le a\le k-1$ the space $s'F_b$ contains the vector with $e_1$ in coordinate $j$ and $\sigma^{-1}e_1=e_k$ in coordinate $i$, which is not in $F_a$, so $\dim(F_a\cap s'F_b)\le3b-1$. Lemma~\ref{lem:dist}(ii) gives $d(x,s'x)^2\ge k(k-1)$, while each generator of Corollary~\ref{cor:ur} moves $x$ by at most $\sqrt{2(k-1)}$, by the proof of Theorem~\ref{thm:shiftflag}.

\begin{corollary}[two-sided marking]\label{cor:ur2}
With $p,k,\sigma$ as above, index the basis of $\F_p^k$ by $\Z/k$, let $E_{00}$ be the matrix unit at $0$, and let $G_k'$ be the Cayley graph of $\SL_{3k}(\F_p)$ with respect to
\[
\{e_{ij}(I)^{\pm1},\ e_{ij}(\sigma)^{\pm1},\ e_{ij}(\sigma^{-1})^{\pm1},\ e_{ij}(E_{00})^{\pm1}\}.
\]
Then
\[
\gamma_{\Had}(G_k')\ge\frac{k^3-k-2(k-1)^2\log_p2}{6k}.
\]
\end{corollary}

\begin{proof}
Order $\Z/k$ as $0,1,-1,2,-2,\dots$ and let $P_a$ be spanned by the first $a$ basis vectors in this order. The index set of $P_a$ is an interval around $0$, so $\sigma^{\pm1}P_a\subseteq P_{a+2}$ (with $P_b=\F_p^k$ for $b\ge k$), while $I$ and $E_{00}$ preserve every $P_a$. Let $x$ be the level point of $F_a=P_a^3$ in $\V(\F_p^{3k})$. Every generator $s$ satisfies $s^{\pm1}F_a\subseteq F_{a+2}$, so $d(x,sx)^2\le12k$ by Lemma~\ref{lem:shift}, and half of the generators fix $x$; so $\E_sd(x,sx)^2\le6k$. The estimate for random elements in the proof of Theorem~\ref{thm:shiftflag} applies verbatim ($n=3$, $D=k$, and $\SL_{3k}(\F_p)$ is transitive on nonzero vectors), giving $\E_gd(x,gx)^2\ge k^3-k-2(k-1)^2\log_p2$.
\end{proof}

\subsection{All global function fields}
\begin{theorem}\label{thm:allff}
Let $K$ be a global function field with constant field $\F_q$ and genus $g$, let $S\ne\emptyset$ be a finite set of places, $D_S=\sum_{v\in S}v$, $d_S=\deg D_S$, and $O_S$ the ring of $S$-integers. Let $\mathcal G=\SL_N$ with $N\ge3$, or $\mathcal G=\Sp_{2N}$ with $N\ge2$, and $M=N$, respectively $M=2N$. Let $\Sigma$ be any finite symmetric generating set of $\mathcal G(O_S)$, and let $A\ge1$ be such that all matrix entries of elements of $\Sigma$ lie in the Riemann--Roch space $L(AD_S)$. For a prime $\mathfrak p$ of $O_S$ of degree $D=\dim_{\F_q}O_S/\mathfrak p$, put $J=\lfloor(D-1)/d_S\rfloor+1$ and $G_{\mathfrak p}=\Cay(\mathcal G(O_S/\mathfrak p),\Sigma\bmod\mathfrak p)$. Then
\[
\gamma_{\Had}(G_{\mathfrak p})\ge\gamma(G_{\mathfrak p},\V(\F_q^{MD}))\ge\frac{(d_S/3)\bigl((J-1)^3-(J-1)\bigr)-2(g+1)(J-1)^2}{D\,A^2}.
\]
In particular $\gamma_{\Had}(G_{\mathfrak p})\ge J^2/(3A^2)-O_{g,d_S}(J)$, which is of order $D^2$. The $G_{\mathfrak p}$ are bounded-degree expanders, so $\gamma_{\Had}(G_{\mathfrak p})=\Theta(\log^2|G_{\mathfrak p}|)$.
\end{theorem}

\begin{proof}
Write $\ell_a=\dim L(aD_S)$. By Riemann's theorem and the bound $\ell(E)\le\deg E+1$ for divisors of nonnegative degree~\cite[\S1.4]{Stichtenoth09}, $ad_S-g+1\le\ell_a\le ad_S+1$ for $a\ge0$.

\emph{Filtration.} Let $\varrho\colon O_S\to O_S/\mathfrak p\cong\F_{q^D}$ be the reduction. If $ad_S<D$, then $\varrho$ is injective on $L(aD_S)$: a nonzero $h\in L(aD_S)\cap\mathfrak p$ would have a zero divisor of degree at least $D$ and a pole divisor of degree at most $ad_S$. Let $P_a=\varrho(L(aD_S))$ for $0\le a\le J-1$ and $P_J=O_S/\mathfrak p$, and let $x$ be the level point of $F_a=P_a^M$ in $\V(V)$, $V=(O_S/\mathfrak p)^M$, an $\F_q$-space of dimension $MD$. Put $m_a=\dim F_a=M\ell_a$ for $a<J$ and $m_J=MD$.

\emph{Generators.} Since $L(AD_S)L(aD_S)\subseteq L((a+A)D_S)$, every $s\in\Sigma$ satisfies $sF_a\subseteq F_{\min(a+A,J)}$, and so does $s^{-1}\in\Sigma$. Lemma~\ref{lem:shift} gives $d(x,sx)^2\le A^2MD$.

\emph{Random elements.} The reduction $\mathcal G(O_S)\to\mathcal G(O_S/\mathfrak p)$ is onto, since $\mathcal G(\F_{q^D})$ is generated by root elements and these lift. The group $\mathcal G(\F_{q^D})$ is transitive on $V\setminus0$. As in the proof of Theorem~\ref{thm:shiftflag}, $\E\dim(F_a\cap gF_b)\le\max(0,m_a+m_b-MD)+\log_q2$ for uniform $g$; when $c=m_a+m_b-MD\ge1$ use $q^{-c}+q^{MD}/(q^{MD}-1)\le\frac12+\frac43<2$. The summands of Lemma~\ref{lem:dist}(ii) are nonnegative, so we may keep only $1\le a,b\le J-2$:
\[
\E_gd(x,gx)^2\ge2\sum_{a,b=1}^{J-2}\Bigl(\min\bigl(m_{\min(a,b)},MD-m_{\max(a,b)}\bigr)-\log_q2\Bigr).
\]
From $D\ge(J-1)d_S+1$ and the bounds on $\ell_a$, $MD-m_{\max(a,b)}\ge Md_S(J-1-\max(a,b))$ and $m_{\min(a,b)}\ge Md_S\min(a,b)-M(g-1)^+$. Using $\sum_{a,b=1}^{J-2}\min(\min(a,b),J-1-\max(a,b))=((J-1)^3-(J-1))/6$,
\[
\E_gd(x,gx)^2\ge\frac{Md_S}{3}\bigl((J-1)^3-(J-1)\bigr)-2(J-2)^2\bigl(M(g-1)^++\log_q2\bigr).
\]
Divide by $A^2MD$ and use $(g-1)^++\log_q2/M\le g+1$. Since $D\le Jd_S$, the ratio is at least $J^2/(3A^2)-O_{g,d_S}(J)$.

\emph{Expansion.} $\mathcal G(O_S)$ is a lattice in $\prod_{v\in S}\mathcal G(K_v)$, a product of simple groups of rank at least $2$ over local fields~\cite{Harder69}, \cite[Chapter~I]{Margulis91}, \cite[\S0.6]{BP89}. Hence it has property~(T)~\cite[Theorems~1.4.15, 1.5.3 and~1.7.1, and Proposition~1.7.8]{BHV08}, is finitely generated, and its quotients $G_{\mathfrak p}$ form an expander family~\cite[Proposition~3.3.1]{Lubotzky94}. The upper bound follows from Lemma~\ref{lem:poincare-basic}(ii). \emph{Unbounded orders.} The orders $|G_{\mathfrak p}|$ are unbounded, since $O_S$ has primes of unbounded degree. To see this, take $h\in O_S\setminus\F_q$; it exists because $\ell_a\ge2$ for large $a$, and it is transcendental over $\F_q$, since $\F_q$ is the constant field. For a monic irreducible $\pi\in\F_q[u]$, the function $\pi(h)$ is nonconstant, so it has a zero; $h$ is regular there, because $\pi(h)$ has a pole wherever $h$ has one. For distinct $\pi$ and $\varpi$ these zero sets are therefore disjoint, since $\gcd(\pi,\varpi)=1$. Moreover $\pi(h)$ is a unit of $O_S$ only if all its zeros lie in $S$. Hence $\pi(h)$ is a nonunit for all but at most $|S|$ such $\pi$. For each of these, $\pi(h)$ lies in some prime $\mathfrak p$, and $u\mapsto h$ induces $\F_q[u]/(\pi)\hookrightarrow O_S/\mathfrak p$, so $\deg\mathfrak p\ge\deg\pi$. As $\deg\pi$ can be arbitrarily large, so can $\deg\mathfrak p$.
\end{proof}

The conclusion holds for every finite generating set, either because any such set has entries in some $L(AD_S)$ or by comparison of word lengths with a fixed one. Thus the filtration argument of~\S\ref{subsec:shiftflag} is not tied to $\F_p[t]$: it works over every global function field and for every set $S$ of places.

\subsection{Quotient cubes}\label{subsec:qcubes}
Let $q=2^r$ and let $C\subseteq\F_q^N$ be an $\F_q$-linear code of dimension $k$, viewed as a space of functions $[N]\to\F_q$. Put $C^*=\Hom_{\F_q}(C,\F_q)$, an $\F_2$-space of dimension $rk$, and let $Q(C)=\Cay(C^*,S_C)$ with the multiset of generators $S_C=\{c\,\mathrm{ev}_P:P\in[N],\ c\in\F_q^\times\}$ of size $n=N(q-1)$, where $\mathrm{ev}_P(\varphi)=\varphi(P)$.

\begin{lemma}\label{lem:qcube}
\begin{enumerate}[label=(\roman*)]
\item $Q(C)$ is the quotient cube $\Cay(\F_2^n/V,\{e_i+V\})$ for a subspace $V$ whose dual code $V^\perp=\{(\tr_{\F_q/\F_2}(c\varphi(P)))_{(P,c)}:\varphi\in C\}$ has dimension $rk$ and minimum distance $\frac q2d(C)$.
\item $\gamma_H(Q(C))=(q-1)N/(q\,d(C))$.
\end{enumerate}
\end{lemma}

\begin{proof}
The $\F_2$-linear map $\F_2^n\to C^*$, $e_{(P,c)}\mapsto c\,\mathrm{ev}_P$, is onto, since the $\mathrm{ev}_P$ span $C^*$ over $\F_q$; let $V$ be its kernel. Every $\F_2$-linear functional on $C^*$ is $\xi\mapsto\tr(\xi(\varphi))$ for a unique $\varphi\in C$, and composing gives the description of $V^\perp$. For $z\ne0$, exactly $q/2$ elements $c\in\F_q^\times$ have $\tr(cz)=1$, so the weight of the codeword of $\varphi$ is $\frac q2\mathrm{wt}(\varphi)$. This proves (i). The eigenvalue of the abelian Cayley graph at the character of $\varphi\ne0$ is $\frac1n[(q-1)(N-\mathrm{wt}\varphi)-\mathrm{wt}\varphi]=1-q\,\mathrm{wt}(\varphi)/((q-1)N)$, which proves (ii).
\end{proof}

\begin{theorem}[Schur-product criterion]\label{thm:schur}
Let $C_1,C_2\subseteq\F_q^N$ be codes of dimensions $k_1\le k_2$ with $C_1*C_2:=\spn\{\varphi_1\varphi_2\}\subseteq C$, such that $\varphi_1\varphi_2\ne0$ whenever $\varphi_i\in C_i\setminus0$. Then $\gamma_{\Had}(Q(C))\ge\gamma(Q(C),\V(\F_q^{k_1+k_2}))>k_1-1$.
\end{theorem}

\begin{proof}
For $\xi\in C^*$ let $\mathsf M(\xi)\colon C_1\to C_2^*$, $\mathsf M(\xi)(\varphi_1)(\varphi_2)=\xi(\varphi_1\varphi_2)$. The map $\xi\mapsto\mathsf M(\xi)$ is additive, so Proposition~\ref{prop:cocycle} (abelian group, trivial actions) bounds the Poincar\'e constant below by $\E_\xi\rank\mathsf M(\xi)/\E_{s\in S_C}\rank\mathsf M(s)$. Each $\mathsf M(c\,\mathrm{ev}_P)(\varphi_1)(\varphi_2)=c\varphi_1(P)\varphi_2(P)$ has rank at most $1$. For $\varphi_1\ne0$, multiplication by $\varphi_1$ is injective on $C_2$, so a uniform $\xi$ vanishes on the $k_2$-dimensional space $\varphi_1C_2$ with probability $q^{-k_2}$. Hence $\E_\xi|\ker\mathsf M(\xi)|=1+(q^{k_1}-1)q^{-k_2}<2$, and by Jensen's inequality $\E\dim\ker\mathsf M(\xi)<\log_q2\le1$, that is, $\E\rank\mathsf M(\xi)>k_1-1$.
\end{proof}

\begin{corollary}[algebraic-geometry codes]\label{cor:AG}
There are binary codes $V_n^\perp\subseteq\F_2^n$, $n\to\infty$, of rate at least $2/63-o(1)$ and relative distance at least $16/63$, such that
\[
\gamma_H(\F_2^n/V_n)<2\quad\text{and}\quad\gamma_{\Had}(\F_2^n/V_n)\ge n/756-1.
\]
\end{corollary}

\begin{proof}
By the Garcia--Stichtenoth tower over $\F_{64}$~\cite{GS95} there are curves over $\F_{64}$ with $N+1$ rational points $P_0,\dots,P_N$ and genus $g$, with $N\to\infty$ and $N/g\to7$; take those with $g\le N/6$. Let $a=\lfloor N/4\rfloor$, $C_1=C_2=C_L(P_1+\dots+P_N,aP_0)$ and $C=C_L(P_1+\dots+P_N,2aP_0)$. A nonzero function in $L(2aP_0)$ has at most $2a<N$ zeros among the $P_i$~\cite[\S2.2]{Stichtenoth09}. Hence $C$ has dimension $\ell(2aP_0)\ge2a-g+1$ and minimum distance at least $N/2$, products of nonzero codewords of $C_1$ and $C_2$ are nonzero, and $C_1*C_2\subseteq C$ because $L(aP_0)^2\subseteq L(2aP_0)$. Lemma~\ref{lem:qcube} gives $n=63N$, rate and distance as stated, and $\gamma_H\le63N/(64\cdot N/2)<2$. Theorem~\ref{thm:schur} with $k_1=\ell(aP_0)\ge N/4-g$ yields $\gamma_{\Had}>N/4-g-1\ge N/12-1=n/756-1$.
\end{proof}

Every quotient cube satisfies $\gamma_{\Had}(\F_2^n/V)\le n/2$. Indeed, by Remark~\ref{rem:enflo} and Enflo's induction, $\E_xd(f(x),f(x+y))^2\le\sum_{j\in\operatorname{supp}y}\E_xd(f(x),f(x+e_j))^2$ for $f\colon\F_2^n\to X$ and $y\in\F_2^n$; averaging over $y$ gives the factor $n/2$. Hence Corollary~\ref{cor:AG} is sharp up to a constant factor. Eskenazis, Mendel and Naor ask~\cite[Question~22]{EMN19} whether $\gamma(\F_2^n/V_n,X)\lesssim1$ for every CAT(0) space $X$, where $V_n$ are polars of asymptotically good codes as in~\cite{KN06}; a positive answer would have produced Hadamard expanders through the zigzag constructions of Mendel and Naor. For the polars $V_n$ of Corollary~\ref{cor:AG} this bound fails, already for the single Hadamard space $(\prod_k\V(\F_{64}^{2k}))_{\ell_2}$. Whether some family of asymptotically good codes has the property remains open; codes with large Schur-product structure are excluded by Theorem~\ref{thm:schur}.

\begin{corollary}[product codes]\label{cor:product}
Let $C_1\subseteq\F_2^{N_1}$ be an $[N_1,m,d_1]$ code without zero coordinates, with generator matrix columns $s_1,\dots,s_{N_1}\in\F_2^m$. Then $Q(C_1\otimes C_1)\cong\Cay(M_m(\F_2),\{s_as_b^{\mathsf T}\})$, $\gamma_H=N_1^2/(2d_1^2)$, and $\gamma_{\Had}>m-1$.
\end{corollary}

\begin{proof}
The codewords of $C_1\otimes C_1$ are the arrays $(s_a^{\mathsf T}Xs_b)_{a,b}$, $X\in M_m(\F_2)$, so its dual is identified with $M_m(\F_2)$ and $\mathrm{ev}_{(a,b)}$ with $s_as_b^{\mathsf T}$ (up to transposition). The minimum distance of $C_1\otimes C_1$ is $d_1^2$~\cite[Chapter~18, \S2]{MS77}, and Lemma~\ref{lem:qcube}(ii) gives $\gamma_H$. Apply Theorem~\ref{thm:schur} to $C_1'=\{(a,b)\mapsto\varphi(a)\}$ and $C_2'=\{(a,b)\mapsto\psi(b)\}$, $\varphi,\psi\in C_1$: here $C_1'*C_2'=C_1\otimes C_1$, and a product is nonzero at $(a_0,b_0)$ if $\varphi(a_0)\psi(b_0)\ne0$. Concretely $\mathsf M(X)=X$, and the witness is $X\mapsto x_{\Gamma_X}\in\V(\F_2^{2m})$.
\end{proof}

For an asymptotically good $C_1$ of rate $R_1$, the code $C_1\otimes C_1$ is asymptotically good and $\gamma_{\Had}>R_1\sqrt n-1$, $n=N_1^2$.

\begin{proposition}[BCH codes]\label{prop:bch}
Let $n=2^r-1$, $q=2^r$, $1\le t<q$, and let $\mathrm{BCH}(n,2t+1)\subseteq\F_2^n$ be the narrow-sense primitive binary BCH code of designed distance $2t+1$. Assume that it has redundancy exactly $rt$, equivalently that the cyclotomic cosets of $1,3,\dots,2t-1$ modulo $n$ are distinct and of size $r$. This holds if $2t\le2^{r/2}$. Indeed, multiplication by $2$ modulo $2^r-1$ rotates the $r$ binary digits cyclically, and the binary supports of the odd $j\le2t-1$ lie in $[0,B)$ with $2B-1\le r$ and contain $0$. If a rotation by $0<i<r$ mapped one such support onto another, some digit $b<B$ would go to $0$, so $i=r-b\ge B$, and the digit $0$ would go to $i\ge B$, which is impossible. Then $Q_{r,t}=\Cay(\F_2^n/\mathrm{BCH}(n,2t+1),\{e_i\})$ satisfies $\gamma_{\Had}(Q_{r,t})\ge t-2t^3/2^r$.
\end{proposition}

\begin{proof}
Let $\alpha$ generate $\F_q^\times$. The syndrome map $c\mapsto(S_1,S_3,\dots,S_{2t-1})$, $S_j=\sum_ic_i\alpha^{ij}$, identifies $\F_2^n/\mathrm{BCH}(n,2t+1)$ with a subgroup of $\F_q^t$, and under the hypothesis with all of $\F_q^t$; so the syndrome of a uniform vertex is uniform. Define $S_{2j}=S_j^2$ recursively and let $\mathsf H(\xi)=(S_{a+b+1})_{a,b=0}^{t-1}\in M_t(\F_q)$. Since squaring is additive in characteristic $2$, $\mathsf H$ is additive, and Proposition~\ref{prop:cocycle} applies. For the generator $e_i$ and $\beta=\alpha^i$ we have $S_m=\beta^m$ for all $m$, so $\mathsf H=\beta vv^{\mathsf T}$ with $v=(1,\beta,\dots,\beta^{t-1})$, of rank $1$. Each $S_m$, $m=2^em'$ with $m'$ odd, is $S_{m'}^{2^e}$, of degree at most $2t-1$ in the free variables, so $\det\mathsf H$ is a polynomial of degree at most $t(2t-1)$. It is not zero: at the syndrome of an error pattern with distinct nonzero nodes $\beta_1,\dots,\beta_t$ we have $\mathsf H=W^{\mathsf T}\operatorname{diag}(\beta_l)W$ with $W$ a Vandermonde matrix, so $\det\mathsf H=\det(W)^2\prod_l\beta_l\ne0$. By the Schwartz--Zippel lemma, $\Pr(\det\mathsf H(\xi)=0)\le t(2t-1)/q$, so $\E\rank\mathsf H\ge t-t^2(2t-1)/q$.
\end{proof}

Here $|\F_2^n/\mathrm{BCH}|=2^{rt}$ and the degree is $n<2^r$, so $\gamma_{\Had}(Q_{r,t})\ge(1-o(1))\log_n|V(Q_{r,t})|$ as $r\to\infty$ with $t=o(2^{r/2})$.

\subsection{The characteristic dichotomy and bounded rank}\label{subsec:dichotomy}
\begin{theorem}\label{thm:dichotomy}
\begin{enumerate}[label=(\alph*)]
\item If $k$ has characteristic $0$, then $\gamma(G,\V(k^M))\le2\gamma_H(G)$ for every $M\ge2$ and every finite connected regular graph $G$.
\item Let $k$ have characteristic $p>0$ and let $m\ge2$. The bilinear forms graph $H_m=\Cay(M_m(\F_p),R_1)$ has $\gamma_H(H_m)<p/(p-1)\le2$, while $\gamma(H_m,\V(k^{2m}))>m-1$. Moreover the expanders $G_f$ of Corollary~\ref{cor:ff} satisfy
\[
\gamma(G_f,\V(k^{nD}))\ge\tfrac n3D(D+1)-2(D-1).
\]
\end{enumerate}
\end{theorem}

\begin{proof}
(a) A finite configuration of weighted flags is determined up to isometry by its jump values and the dimensions of the pairwise intersections of jump subspaces (Lemma~\ref{lem:dist}(i)). The existence of flags in $K^M$ with prescribed intersection dimensions is an existential first-order sentence in the language of rings, since $\dim(A\cap B)=\dim A+\dim B-\rank[A\,|\,B]$ and rank conditions are expressed by minors. It transfers from $k$ to $\bar k$ (Corollary~\ref{cor:grass}(iii)), and then to $\C$, because the theory of algebraically closed fields of characteristic $0$ is complete~\cite[\S3.2]{Marker02}. Restriction of scalars $\C^M=\R^{2M}$ sends weighted flags to weighted flags with the same jump values and doubles every intersection dimension, so it is a $\sqrt2$-homothety $\V(\C^M)\to\V(\R^{2M})$. Let $Y=\SL_{2M}(\R)/\mathrm{SO}(2M)$. Its Tits boundary is the spherical building of $\SL_{2M}(\R)$ with its standard metric~\cite[\S II.10]{BH}, \cite[\S3.6]{Eberlein96}, \cite[\S5]{KL97}, so $\V(\R^{2M})$ is the Euclidean cone over $\partial_TY$. For rays $c,c'$ from a base point $o$, $t^{-1}d(c(at),c'(bt))\to(a^2+b^2-2ab\cos\angle(c(\infty),c'(\infty)))^{1/2}$~\cite[Proposition~II.9.8]{BH}, so this cone embeds isometrically into every asymptotic cone of $Y$. By Lemma~\ref{lem:IN} with $\iota_b=\mathrm{id}$, $\gamma(G,Y)\le2\gamma_H(G)$; by Lemma~\ref{lem:poincare-basic}(iii) the same holds for the asymptotic cones, hence for every finite subset of $\V(k^M)$.

(b) The first two statements are Lemma~\ref{lem:bilinear} and the argument of Remark~\ref{rem:D}(iii), using $\V(\F_p^{2m})\subseteq\V(k^{2m})$ (Corollary~\ref{cor:grass}(iii)): the rank-one generators move $x_{\Gamma_0}$ by $\sqrt2$, and $\E\rank A>m-1$. The last statement is Corollary~\ref{cor:ff} with the same base change.
\end{proof}

Thus neither characteristic-$0$ linear algebra nor asymptotic cones of symmetric spaces yield a Hadamard target on which expanders have unbounded Poincar\'e constants, whereas vector buildings over fields of positive characteristic and unbounded rank yield such targets for expanders with property~(T). In bounded rank they do not, by Theorem~\ref{thm:boundedrank} below.

\begin{proposition}\label{prop:pinch}
Let $T=C(Y)$ be a Euclidean cone and $\Phi\colon T\to H$ a positively homogeneous map into a Hilbert space with $a|x-y|\le|\Phi x-\Phi y|\le b|x-y|$. Then there is $\iota\colon T\to H\oplus\R$ with $|\iota(v)|=|v|$, $\Lip(\iota)\le1$ and $|\iota(v)-\iota(w)|\ge(a/2b)^2|v-w|$.
\end{proposition}

\begin{proof}
For $u\in Y$ (so $|u|=1$) we have $|\Phi(u)|\in[a,b]$. Let $h(u)=\Phi(u)/|\Phi(u)|$, and measure distances in $Y$ by the chordal metric $|u-u'|$ of $T$. Then $|h(u)-h(u')|\le2|\Phi(u)-\Phi(u')|/a\le(2b/a)|u-u'|$. For the lower bound, put $s=|\Phi(u)|/|\Phi(u')|$; then $b|h(u)-h(u')|\ge|\Phi(u)|\,|h(u)-h(u')|=|\Phi(u)-\Phi(su')|\ge a|u-su'|\ge\frac a2|u-u'|$, where the last step holds because $\min_{s>0}|u-su'|^2$ equals $\sin^2\theta\ge\frac14|u-u'|^2$ if $\theta=\angle(u,u')\le\pi/2$ and equals $1\ge\frac14|u-u'|^2$ otherwise. With $\varepsilon=a/2b$ and a unit vector $w\perp H$, the map $h_\varepsilon=\sqrt{1-\varepsilon^2}\,w+\varepsilon h$ takes values in the unit sphere and satisfies $\varepsilon^2|u-u'|\le|h_\varepsilon(u)-h_\varepsilon(u')|\le|u-u'|$. Put $\iota(tu)=t\,h_\varepsilon(u)$. Since $d(tu,t'u')^2=(t-t')^2+tt'|u-u'|^2$ in $T$, and the same identity holds for unit vectors in $H\oplus\R$, $\iota$ has the stated properties.
\end{proof}

\begin{theorem}[bounded rank]\label{thm:boundedrank}
For every $n$ there is $K(n)<\infty$ such that $\gamma(G,X)\le2K(n)^2\gamma_H(G)$ for every complete Euclidean building $X$ of dimension at most $n$, of any thickness, simplicial or not, and every finite connected regular graph $G$. For buildings of type $\tilde A_2$ one can take $K=\sqrt8$, so $\gamma(G,X)\le16\gamma_H(G)$.
\end{theorem}

\begin{proof}
The tangent cone $T_xX$ at each point is the Euclidean cone over the space of directions, which is a spherical building of dimension less than $n$~\cite[\S4]{KL97}, \cite{Parreau00}, \cite[\S II.10A]{BH}; if it is reducible, the cone is a product of cones over irreducible spherical buildings and a Euclidean factor, and a product of radial maps is radial with distortion the maximum of the factors. By Lemma~\ref{lem:IN} it suffices to construct, for each finite Coxeter system $(W,S)$, a map as in Proposition~\ref{prop:pinch} on the cone over any spherical building $\Sigma$ of type $(W,S)$, with constants depending only on $(W,S)$. There are finitely many types of rank at most $n$. Since $T_xX$ is built from the completed space of directions, we note that such maps, defined on the cone over the directions represented by geodesics, extend by uniform continuity to $T_xX$ with the same constants.

Let $\{e_v\}$, indexed by the vertices of $\Sigma$, be unit vectors with $\ip{e_v}{e_w}=\frac12$ for $v\ne w$; for instance $e_v=(\omega+o_v)/\sqrt2$ with $\omega,o_v$ orthonormal. Each $x\in C(\Sigma)$ is uniquely $x=\sum_v\mu_v(x)\hat v$ with $\mu_v\ge0$ supported on the vertices of the smallest simplex containing $x/|x|$, where $\hat v$ is the unit vector of $v$. Put $\Phi(x)=\sum_v\mu_v(x)e_v$. All pairs of distinct vertices have the same inner product, so on every apartment $\Phi$ is the same map up to an isometry of the span of the $e_v$; and any two points lie in a common apartment, which is convex. Let $A$ be the Coxeter complex, with vertex set $V(A)$. On each chamber cone $\Phi$ is linear, so it is $b_W$-Lipschitz along segments, $b_W$ being the largest norm of these finitely many linear maps. For $x,y$ in one apartment, $|x-y|\le|V(A)|^{1/2}\|\Delta\mu\|_2$ with $\Delta\mu=\mu(x)-\mu(y)$, while $|\Phi x-\Phi y|^2=\frac12\|\Delta\mu\|_2^2+\frac12(\sum_v\Delta\mu_v)^2$. So $a_W=(2|V(A)|)^{-1/2}$ works.

For $\tilde A_2$, the vertex links are generalised triangles with edges of length $\pi/3$. Since $\ip{e_v}{e_w}=\frac12=\cos(\pi/3)$, $\Phi$ is a linear isometry on every chamber cone; it is therefore radial and $1$-Lipschitz, with no pinching needed. In one apartment cone (the plane with six vertex directions), at most four coefficients $\mu_v$ differ, so $|x-y|\le2\|\Delta\mu\|_2\le2\sqrt2|\Phi x-\Phi y|$. At points whose space of directions is not a generalised triangle, the tangent cone is the product of $\R$ with a cone over a discrete set of points at mutual distance $\pi$, or $\R^2$. Sending the rays of such a cone to orthonormal directions has distortion $\sqrt2$.
\end{proof}

In the language of~\cite{IN05,IKN12}, the radial maps above bound the Izeki--Nayatani invariant of every tangent cone $T$ of $X$ at its apex: $\delta(T,0)\le1-K(n)^{-2}$~\cite[Proposition~4.3]{IKN12}. For the buildings of $\PGL_{n+1}(\Q_r)$, a bound of this kind, uniform in $r$, is stated in~\cite[Proposition~4.4]{IKN12}. Izeki, Kondo and Nayatani use it in~\cite[Theorem~4.5]{IKN12}. For buildings of bounded dimension and bounded thickness, whose links form finitely many isometry types, a bound $\gamma(G,X)\le C\gamma_H(G)$ also follows from the Izeki--Nayatani inequality and Toyoda's theorem~\cite{Toyoda10}, which bounds the Izeki--Nayatani invariant away from $1$ uniformly over complete CAT(0) spaces whose tangent cones are products of cones over a Gromov--Hausdorff precompact family of CAT(1) spaces. Theorem~\ref{thm:boundedrank} goes further in two respects: it gives the explicit constant for $\tilde A_2$, and it is uniform in the thickness, so it covers infinite residue fields and non-discrete buildings. The explicit bound stated in~\cite[Proposition~4.4]{IKN12} needs correction for large $n$; see Theorem~\ref{thm:distortion} and Remark~\ref{rem:IKN}.

\subsection{Sharp Euclidean distortion of vector buildings}
For a cone $T$, let $c_2(T)$ be its Euclidean distortion and $D_{\mathrm{rad}}(T)$ the radial distortion of~\cite[Definition~4.1]{IKN12}: the infimum of the distortions of maps $\iota$ into a Hilbert space with $\iota(tu)=t\iota(u)$, $|\iota(u)|=1$ for unit $u$, and $\Lip(\iota)\le1$. Clearly $c_2\le D_{\mathrm{rad}}$.

\begin{theorem}\label{thm:distortion}
\begin{enumerate}[label=(\roman*)]
\item For every field $k$ and $n\ge2$, $c_2(\V(k^n))\le2\cos(\pi/2n)\sqrt{n(n-1)/2}<\sqrt2\,n$ and $D_{\mathrm{rad}}(\V(k^n))\le2n$.
\item There is an absolute constant $c>0$ such that $c_2(\V(k^n))\ge c\,n$ for every field $k$ of positive characteristic and every $n\ge2$.
\item Let $Y$ be the Bruhat--Tits building of $\PGL_n$ over a field with a discrete valuation whose residue field $\kappa$ has positive characteristic. Then $\gamma(G,Y)\le8n^2\gamma_H(G)$ for every finite connected regular graph $G$. If $n\ge6$, there is a $24$-regular graph $G$ with $\gamma_H(G)\le\gamma_*$ and $\gamma(G,Y)\ge n^2/72$, where $\gamma_*$ is an absolute constant.
\end{enumerate}
\end{theorem}

\begin{proof}
(i) Choose orthonormal vectors $e_v$ indexed by the vertices of $\Delta(k^n)$. In apartment coordinates the type-$j$ vertex of a subspace spanned by the lines $I$ is $\omega_v=\one_I-(j/n)\one$, of norm $\sqrt{j(n-j)/n}\le\sqrt n/2$, and each chamber cone is the simplicial cone spanned by the $\omega_v$ of its $n-1$ vertices. Define $\Phi(\sum t_v\omega_v)=\sum t_ve_v$ for $t_v\ge0$ on each chamber cone; this is well defined and positively homogeneous. For the standard chamber the Gram matrix of $\omega_1,\dots,\omega_{n-1}$ is $\min(i,j)-ij/n$, the inverse of the Cartan matrix of type $A_{n-1}$, whose smallest eigenvalue is $1/(4\cos^2(\pi/2n))$. So $\Phi$ is $2\cos(\pi/2n)$-Lipschitz on each chamber cone, and hence on $\V(k^n)$: two points lie in a common apartment, and the segment between them crosses finitely many chamber cones, on each of which $\Phi$ is linear. If $x$ lies in the cone of a chamber $c$ and $y$ in that of $c'$, take an apartment containing both chambers and write $x-y=\sum_{v\in c\cup c'}\Delta_v\omega_v$; then $|\Phi x-\Phi y|^2=\sum\Delta_v^2$ and, by Cauchy--Schwarz over the at most $2(n-1)$ vertices, $|x-y|\le\sqrt{n(n-1)/2}\,|\Phi x-\Phi y|$. This gives the bound on $c_2$. For $D_{\mathrm{rad}}$, let $F=\Phi/2$ on the unit sphere of the cone, a $1$-Lipschitz map with $|F|\le1$, and $\psi(u)=(F(u)/\sqrt2,\sqrt{1-|F(u)|^2/2})$, extended radially. Since $a\mapsto\sqrt{1-a^2/2}$ is $2^{-1/2}$-Lipschitz on $[0,1]$, $\psi$ is $1$-Lipschitz in the chordal metric, and $|\psi(u)-\psi(u')|\ge|\Phi(u)-\Phi(u')|/(2\sqrt2)\ge|u-u'|/(2n)$. As in the proof of Proposition~\ref{prop:pinch}, the radial extension is $1$-Lipschitz with inverse constant $2n$.

(ii) The group $\EL_3(\Z[y])$ has property~(T)~\cite{EJZ10}. For every prime $p$ and every irreducible $f\in\F_p[t]$ of degree $D$, the map $y\mapsto t$ induces a surjection onto $\SL_3(\F_p[t]/(f))$, which sends $S_0=\{e_{ij}(1)^{\pm1},e_{ij}(y)^{\pm1}\}$ to the generating set of Corollary~\ref{cor:ff}. Hence all the graphs $G_f$ of Corollary~\ref{cor:ff} for $\SL_3$ have $\gamma_H(G_f)\le\gamma_*$ for an absolute constant $\gamma_*$~\cite[Proposition~3.3.1]{Lubotzky94}, while $\gamma(G_f,\V(\F_p^{3D}))\ge D^2-D+2$ by Corollary~\ref{cor:ff} with $n=3$. If $\V(\F_p^{3D})$ embedded into a Hilbert space with distortion $c_2$, then $\gamma(G,\V(\F_p^{3D}))\le c_2^2\gamma_H(G)$ for every $G$, so $c_2(\V(\F_p^{3D}))^2\ge(D^2-D+2)/\gamma_*$. By Corollary~\ref{cor:grass}(iii),(iv), $c_2(\V(k^n))\ge c_2(\V(\F_p^{3\lfloor n/3\rfloor}))$. For $n\ge6$ we have $D=\lfloor n/3\rfloor\ge2$, as Corollary~\ref{cor:ff} requires. Then $D^2-D+2\ge D^2/2\ge n^2/72$, which gives (ii). For $2\le n\le5$ the trivial bound $c_2\ge1$ suffices after shrinking $c$.

(iii) The tangent cone of $Y$ at a vertex is $\V(\kappa^n)$. At a point in the interior of a simplex it is the product of a Euclidean factor with the cone over the link of the simplex, which is a join of spherical buildings of type $A_{n_i-1}$ over $\kappa$ with $\sum n_i\le n$; so the tangent cone is a product of cones $\V(\kappa^{n_i})$ and a Euclidean factor~\cite[\S II.10A]{BH}. By (i) and Lemma~\ref{lem:IN}, $\gamma(G,Y)\le2(2n)^2\gamma_H(G)$. For the lower bound, a ball of small radius around a vertex of $Y$ is isometric to a ball around the apex of $\V(\kappa^n)$~\cite[Theorem~I.7.16]{BH}, and Poincar\'e constants are invariant under the homotheties of the cone, so $\gamma(G,Y)\ge\gamma(G,\V(\kappa^n))$. Let $p=\operatorname{char}\kappa$, $D=\lfloor n/3\rfloor\ge2$, and let $G$ be the graph of Corollary~\ref{cor:ff} for $\SL_3(\F_p[t]/(f))$ with $\deg f=D$, as in the proof of (ii). Then $\gamma_H(G)\le\gamma_*$ and, by Corollary~\ref{cor:grass}(iii),(iv), $\gamma(G,Y)\ge D^2-D+2\ge D^2/2\ge n^2/72$.
\end{proof}

\begin{remark}[on {\cite[Proposition~4.4]{IKN12}}]\label{rem:IKN}
Izeki, Kondo and Nayatani state that the radial distortion of every tangent cone of the Euclidean building $Y_{n,r}$ of $\PGL_{n+1}(\Q_r)$ is at most $\sqrt{n+2}$ for $n$ even, with a similar bound for $n$ odd, uniformly in the prime $r$, and that consequently $\delta(T)\le(n+1)/(n+2)$ for every such tangent cone $T$, $n$ even. The vertex tangent cone of $Y_{n,r}$ is $\V(\F_r^{n+1})$, whose radial distortion is at least $c(n+1)$ by Theorem~\ref{thm:distortion}(ii). Hence the distortion bound fails for all $n$ beyond some threshold $n_0$. We have not computed $n_0$, which depends on the Kazhdan constant of $\EL_3(\Z[y])$ through the constant $\gamma_*$ in the proof of Theorem~\ref{thm:distortion}(ii). The bound on $\delta$ also fails for large $n$, since $\delta(T)\ge\delta(T,0)$ and the last paragraph of this remark gives $1-\delta(T,0)\le C/(n+1)^2$ for the vertex tangent cones. Theorem~\ref{thm:distortion} establishes the correct order, $D_{\mathrm{rad}}\asymp c_2\asymp n$, uniformly in $r$. The rate of~\cite[\S3.3(a)]{GHideas} is compatible with the bound asserted in~\cite[Proposition~4.4]{IKN12}.

The proof in~\cite{IKN12} bounds the distortion ratio over pairs of vertices of an apartment, and this does not control the ratio at other pairs of points. For instance, read the map of that proof as sending the vertices of an apartment to unit vectors at mutual distance $d_{\min}$, which equals $2/\sqrt{n+2}$ for $n$ even, extended linearly over each chamber cone and normalised radially. Let $u$ be the normalised sum of the vertex vectors of a chamber, so that $-u$ is the corresponding point of the opposite chamber. A direct computation gives $|\iota(u)-\iota(-u)|=2/\sqrt{n^2+2}$, while $d(u,-u)=2$. For every even $n\ge4$ the ratio $\sqrt{n^2+2}$ therefore exceeds the bound $\sqrt{n+2}=2/d_{\min}$.

In~\cite[Theorem~4.5]{IKN12}, Izeki, Kondo and Nayatani prove fixed-point properties of random groups for buildings of bounded rank, and their proof uses only some bound $\delta<1$ depending on the rank~\cite[Corollary~3.8]{IKN12}. Theorem~\ref{thm:distortion}(i) and Theorem~\ref{thm:boundedrank} supply such a bound, so that theorem is unaffected. Naor and Silberman obtained fixed-point theorems for random groups acting on all Euclidean buildings by a different method~\cite{NaorSilberman11}.

Finally, let $Y$ be as in Theorem~\ref{thm:distortion}(iii), with residue field $\kappa$ of characteristic $p>0$, and let $T=\V(\kappa^n)$ be its vertex tangent cone. Then $\frac1{4n^2}\le1-\delta(T,0)\le\frac C{n^2}$ with $C$ absolute. The lower bound follows from Theorem~\ref{thm:distortion}(i) and~\cite[Proposition~4.3]{IKN12}. For the upper bound we may assume $n\ge6$, since $1-\delta\le1$. Let $D=\lfloor n/3\rfloor$, let $G=G_f$ be the graph of Corollary~\ref{cor:ff} for $\SL_3$ with $\deg f=D$, let $x$ be the level point of the degree flag in $\V(\F_p^{3D})\subseteq T$ (Corollary~\ref{cor:grass}(iii),(iv)), and let $\mu$ be the uniform measure on the orbit of $x$. This embedding maps the apex to the apex and has convex image, and by irreducibility the barycentre of $\mu$ is the apex, as in the proof of Theorem~\ref{thm:bridge}(b). Every map $\varphi$ as in the definition of $\delta(\mu)$, that is, $1$-Lipschitz on the support of $\mu$ with $|\varphi(v)|=|v|$, satisfies
\[
\int|\varphi|^2d\mu-\Bigl|\int\varphi\,d\mu\Bigr|^2=\tfrac12\E_{g,h}|\varphi(gx)-\varphi(hx)|^2\le\tfrac12\gamma_H(G)\,\E_sd(x,sx)^2,
\]
while $\int|\varphi|^2d\mu=|x|^2\ge\frac14\E_gd(x,gx)^2$. Hence $1-\delta(\mu)\le2\gamma_*/R(x)\le2\gamma_*/(D^2-D+2)\le144\gamma_*/n^2$.
\end{remark}

\subsection{Dimension expanders}
Let $Q$ be a finite group with symmetric generating set $S$, and $V$ a $k[Q]$-module of dimension $M\ge2$ over a field $k$. For a subspace $W$ put $\partial_SW=\dim(W+\sum_{s\in S}sW)-\dim W$ and $\delta_W(g)=\dim W-\dim(W\cap gW)$. The module $V$ is an \emph{$\varepsilon$-dimension expander} if $\partial_SW\ge\varepsilon\dim W$ whenever $1\le\dim W\le M/2$. Let $R(x)$ be the orbit ratio of Lemma~\ref{lem:poincare-basic}(i) for $x\in\V(V)$, and $o$ the apex.

A weighted flag $x$ with jump subspaces $F_1\subsetneq\dots\subsetneq F_r\subsetneq V$ of dimensions $m_a$ and gaps $c_a>0$ has, in an adapted frame, centred level function $u(L)=\sum_ac_a[L\subseteq F_a]-\mathrm{const}$. Expanding as in the proof of Lemma~\ref{lem:dist},
\begin{equation}\label{eq:flagdist}
\begin{gathered}
d(x,gx)^2=2\sum_{a,b}c_ac_bK_{ab}(g),\qquad K_{ab}(g)=m_{\min(a,b)}-\dim(F_a\cap gF_b)\ge0,\\
|x|^2=\sum_{a,b}c_ac_b\Bigl(m_{\min(a,b)}-\frac{m_am_b}{M}\Bigr).
\end{gathered}
\end{equation}

\begin{theorem}\label{thm:bridge}
\begin{enumerate}[label=(\alph*)]
\item If $V$ and $V^*$ are $\varepsilon$-dimension expanders, $0<\varepsilon\le1$, then $R(x_W)\le|S|/\varepsilon$ for every subspace $0\ne W\ne V$, and $R(x)\le288|S|/\varepsilon^2$ for every $x\in\V(V)\setminus\{o\}$.
\item If $V$ is irreducible, $1\le\dim W\le M/2$ and $\partial_SW\le\varepsilon\dim W$, then $R(x_W)\ge1/(2\varepsilon)$.
\end{enumerate}
\end{theorem}

\begin{proof}
(b) A $Q$-fixed point of $\V(V)$ is a $Q$-invariant weighted flag, and by irreducibility only $o$ is one. The barycentre of the orbit $Qx$ is fixed, hence equals $o$, and~\eqref{eq:pairs-var} gives $\E_gd(x,gx)^2\ge2|x|^2$. For $x=x_W$ with $j=\dim W$ we have $|x_W|^2=j(M-j)/M\ge j/2$ and $d(x_W,gx_W)^2=2\delta_W(g)$. Each $\delta_W(s)=\dim(W+sW)-\dim W\le\partial_SW\le\varepsilon j$. Hence $R(x_W)\ge(j/2)/(\varepsilon j)$.

(a), Grassmann points. Let $j=\dim W$. Then $\E_g\delta_W(g)\le\min(j,M-j)$. If $j\le M/2$, subadditivity of dimension modulo $W$ gives $\sum_s\delta_W(s)\ge\partial_SW\ge\varepsilon j$. If $j>M/2$, then $\delta_W(g)=\delta_{W^\perp}(g)$ for the contragredient action, so $\sum_s\delta_W(s)\ge\varepsilon(M-j)$. In both cases $R(x_W)\le|S|/\varepsilon$.

(a), weighted flags. Let $x_{\mathrm{lo}}$ and $x_{\mathrm{hi}}$ be the weighted flags formed by the $F_a$ with $m_a\le M/2$, respectively $m_a>M/2$, with the same gaps. In an adapted frame the centred level functions add, so $|x|^2\le2|x_{\mathrm{lo}}|^2+2|x_{\mathrm{hi}}|^2$; and since all $K_{ab}\ge0$, \eqref{eq:flagdist} gives $d(x,sx)^2\ge d(x_{\mathrm{lo}},sx_{\mathrm{lo}})^2+d(x_{\mathrm{hi}},sx_{\mathrm{hi}})^2$. By Corollary~\ref{cor:grass}(v), $x_{\mathrm{hi}}^\perp\in\V(V^*)$ is a weighted flag all of whose subspaces have dimension less than $M/2$, with the same norm and displacements. So it suffices to show that $\sum_sd(y,sy)^2\ge(\varepsilon^2/36)|y|^2$ for every weighted flag $y$ in an $\varepsilon$-dimension expander all of whose subspaces have dimension at most $M/2$. Indeed, this yields $\E_sd(x,sx)^2\ge\varepsilon^2|x|^2/(72|S|)$, while $\E_gd(x,gx)^2\le(2|x|)^2$, so $R(x)\le288|S|/\varepsilon^2$.

Let $y$ have subspaces $F_a$, dimensions $m_a\le M/2$ and gaps $c_a$. For $a\le b$ we have $K_{ab}(s)=\dim(F_b+s^{-1}F_a)-m_b$, so, since $S$ is symmetric and dimension modulo $F_b$ is subadditive,
\[
\sum_sK_{ab}(s)\ge\dim\Bigl(F_b+\sum_ssF_a\Bigr)-m_b\ge\dim\Bigl(F_a+\sum_ssF_a\Bigr)-m_b\ge(1+\varepsilon)m_a-m_b.
\]
Let $\theta_j=(1+\varepsilon/2)^j$, $B_j=\{a:\theta_j\le m_a<\theta_{j+1}\}$ and $C_j=\sum_{a\in B_j}c_a$. For $a\le b$ in the same block, $m_b<(1+\varepsilon/2)m_a$, so $\sum_sK_{ab}(s)\ge\frac\varepsilon2\theta_j$. Keeping only these terms of~\eqref{eq:flagdist} and using $\sum_{a\le b\in B_j}c_ac_b\ge C_j^2/2$,
\[
\sum_sd(y,sy)^2\ge\frac\varepsilon2\sum_j\theta_jC_j^2.
\]
On the other hand $|y|^2\le\sum_{a,b}c_ac_b\min(m_a,m_b)\le\sum_{i,j}C_iC_j\theta_{\min(i,j)+1}=(1+\frac\varepsilon2)\sum_{i,j}X_iX_j\varrho^{|i-j|}$ with $X_i=\theta_i^{1/2}C_i$ and $\varrho=(1+\varepsilon/2)^{-1/2}$. Since $\sum_{i,j}X_iX_j\varrho^{|i-j|}\le\frac{1+\varrho}{1-\varrho}\sum_iX_i^2$, and $1-\varrho\ge\varepsilon/6$ for $\varepsilon\le1$ (because $(1+\varepsilon/2)^{1/2}\ge1+\varepsilon/5$), we get $|y|^2\le\frac{18}\varepsilon\sum_j\theta_jC_j^2$. Combining the two bounds gives the claim.
\end{proof}

\begin{corollary}\label{cor:bridge}
If $\Cay(Q_j,S_j)$ is a Hadamard expander with $\gamma_{\Had}\le\gamma$, then for every field $k$ every irreducible $k[Q_j]$-module of dimension at least $2$ is a $1/(2\gamma)$-dimension expander with respect to $S_j$.
\end{corollary}

\begin{proof}
Otherwise Theorem~\ref{thm:bridge}(b) gives a point of some $\V(V)$ with $R(x_W)>\gamma$, while $R(x_W)\le\gamma(\Cay(Q_j,S_j),\V(V))\le\gamma$ by Lemma~\ref{lem:poincare-basic}(i).
\end{proof}

Thus Hadamard expanders have, over every field, the property that Wigderson suggested for expander families over $\C$, and possibly over finite fields (see~\cite[\S1]{LZ08}): their irreducible representations are uniform dimension expanders. In particular, through Corollary~\ref{cor:bridge}, the counterexamples of Lubotzky and Zelmanov~\cite[Examples~4.IV and~4.VI]{LZ08} are not Hadamard expanders (for quotients of $\SL_3(\F_2[x])$ this was observed in~\cite[\S5.3]{GHmiddle}); Corollaries~\ref{cor:ff} and~\ref{cor:ur} quantify this with weighted flags.

\begin{remark}[the exponent $2$ is attained]\label{rem:exp2}
Let $G_f$ be as in Corollary~\ref{cor:ff} with $n=3$, acting on $V=(\F_p[t]/(f))^3$ over $\F_p$, $M=3D$. The module $V$ is irreducible, since $\SL_3(\F_{p^D})$ is transitive on $V\setminus0$. Hence $V^*$ is irreducible too. The subspace $W=P_a^3$, $a=\lfloor D/2\rfloor$, has $\partial_SW\le3$, so $\varepsilon(V)\le1/a$. Conversely, $\delta_W$ is subadditive along words, being a Grassmann distance, so $\E_g\delta_W(g)\le\diam(G_f)\,\partial_SW$, and Theorem~\ref{thm:bridge}(b) gives $\E_g\delta_W(g)\ge\dim W/2$; hence $\varepsilon(V),\varepsilon(V^*)\ge1/(2\diam(G_f))\gtrsim1/D$ for fixed $p$. Consequently, Grassmann points have $R=O(D)$ by Theorem~\ref{thm:bridge}(a), while the degree flag has $R\ge D^2-D+2$; in particular, weighted flags are needed for the quadratic rate.
\end{remark}

\subsection{Coefficient algebras of polynomial growth}\label{subsec:polygrowth}
For coefficient algebras such as $\F_q[x,y]$, the complete flags of Theorem~\ref{thm:shiftflag} need not exist. The Krylov subspaces $P_a$ of a simple module, defined in Theorem~\ref{thm:polygrowth} below, still satisfy $rP_a\subseteq P_{a+1}$ for every $r\in X$, but they form a shorter flag. Grassmann points give a lower bound. In the notation of Theorem~\ref{thm:polygrowth}, the module $W^n$ is irreducible, since $G_W$ is transitive on $W^n\setminus0$ (see the proof of Theorem~\ref{thm:shiftflag}), and for $a\le L$ the subspace $P_a^n$ has dimension $nf(a)\le nD/2$ and satisfies $\partial_S(P_a^n)\le n(f(a+1)-f(a))$. Theorem~\ref{thm:bridge}(b), applied to the Grassmann point of $P_a^n$, therefore gives
\[
\gamma(\Cay(G_W,S),\V(W^n))\ge\frac{f(a)}{2(f(a+1)-f(a))}.
\]
If $L\ge\log_2D$, put $t=\log_2(D/2)/L$, so that $0<t<1$. Since $f(0)=1$ and $f(L)\le D/2$, some $a<L$ satisfies $f(a+1)\le2^tf(a)$, and $2^t-1\le t$ gives $\gamma(\Cay(G_W,S),\V(W^n))\ge L/(2\log_2(D/2))\ge L/(2\log_2D)$. Under polynomial or subexponential growth, $L/\log_2D$ tends to infinity with $D$ (see the proof of Corollary~\ref{cor:subexp}), so Theorem~\ref{thm:bridge} alone shows that the families below are not Hadamard expanders.

\begin{theorem}\label{thm:polygrowth}
Let $k=\F_q$, where $q$ is a power of the prime $p$, let $R$ be an associative unital $k$-algebra, and let $X\ni1$ be a finite subset that generates $R$ as a ring. For $a\ge0$ let $R_{\le a}$ be the $k$-span of the products of at most $a$ elements of $X$, the empty product being $1$, and put $\beta(a)=\dim_kR_{\le a}$. Let $n\ge3$, and let $S$ be the multiset of the elements $e_{ij}(r)^{\pm1}$ with $i\ne j$ and $r\in X$. Let $W$ be a simple left $R$-module with $\dim_kW=D\ge2$, and let $G_W$ be the image of $\EL_n(R)$ in $\GL_k(W^n)$, in which the image of $S$ is again taken with multiplicities. Fix $w_0\in W\setminus0$. For $a\ge0$ put $P_a=R_{\le a}w_0$ and $f(a)=\dim_kP_a$. Let $X_0=\{r\in X:rP_a\subseteq P_a\text{ for all }a\}$, $\varphi=|X\setminus X_0|/|X|$ and $L=\max\{a:f(a)\le D/2\}$. Then $\varphi>0$, and the following hold.
\begin{enumerate}[label=(\roman*)]
\item $\gamma(\Cay(G_W,S),\V(W^n))\ge(L+1)^2/(\varphi(\log_2D)^2)$.
\item If $\beta(a)\le C(a+1)^m$ for all $a\ge0$, where $C>0$ and $m>0$, then
\[
\gamma_{\Had}(\Cay(G_W,S))\ge\gamma(\Cay(G_W,S),\V(W^n))\ge\frac{\bigl((D/(2C))^{1/m}-1\bigr)_+^2}{\varphi(\log_2D)^2}.
\]
\end{enumerate}
\end{theorem}

When $q\ne p$, the set $X$ generates $R$ as a ring as soon as it generates $R$ as a $k$-algebra and contains an element $\zeta$ with $\F_q=\F_p(\zeta)$. Such an element acts on $W$ as a scalar, so $\zeta\in X_0$. Adding it to $X$ changes neither $R_{\le a}$ nor $P_a$, and it can only decrease $\varphi$.

\begin{lemma}\label{lem:pigeonhole}
Let $D\ge2$, and let $f\colon\{0,\dots,L\}\to\R$ be nondecreasing with $f(0)\ge1$ and $f(L)\le D/2$. Then there is an interval $I\subseteq\{0,\dots,L\}$ of integers with $|I|\ge(L+1)/\log_2D$ and $f(\max I)\le2f(\min I)$.
\end{lemma}

\begin{proof}
Put $a_0=0$. As long as $a_i\le L$, let $a_{i+1}$ be the least $a$ with $a_i<a\le L$ and $f(a)>2f(a_i)$, or $L+1$ if there is no such $a$, and put $I_i=\{a_i,\dots,a_{i+1}-1\}$. This stops with some $a_J=L+1$. The intervals $I_0,\dots,I_{J-1}$ partition $\{0,\dots,L\}$, and $f(\max I_i)\le2f(a_i)=2f(\min I_i)$ by the choice of $a_{i+1}$. Moreover $f(a_i)>2^if(0)\ge2^i$ for $1\le i<J$. If $J\ge2$, then $2^{J-1}<f(a_{J-1})\le f(L)\le D/2$, so $J<\log_2D$. If $J=1$, then $J\le\log_2D$ because $D\ge2$. Hence some $I_i$ has at least $(L+1)/\log_2D$ elements.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:polygrowth}]
\emph{Krylov subspaces.} Since $1\in X$, the space $R_{\le a+1}$ is spanned by $XR_{\le a}$ and contains $R_{\le a}$. Hence $P_{a+1}$ is spanned by $XP_a$, and $rP_a\subseteq P_{a+1}$ for $r\in X$. If $P_a=P_{a+1}$, then $P_a$ is invariant under $X$, hence under the ring $R$ that $X$ generates, and it contains $w_0$, so $P_a=W$. As $f(0)=\dim kw_0=1$, it follows that $f$ increases strictly until it reaches $D$, and $f(L+1)>D/2$. Moreover $f\le\beta$, since $P_a$ is the image of $R_{\le a}$. If $\varphi$ were $0$, then $P_0=kw_0$ would be a proper nonzero submodule, so $\varphi>0$. As in the proof of Theorem~\ref{thm:shiftflag}, $S$ generates $\EL_n(R)$, and $G_W$ is transitive on $W^n\setminus0$.

\emph{The witness.} Let $I$ be an interval as in Lemma~\ref{lem:pigeonhole}, and let $x\in\V(W^n)$ be the level point of the filtration formed by the subspaces $F_a=P_a^n$, $a\in I$, and $W^n$. These subspaces are proper, since $f(a)\le D/2$. By Lemma~\ref{lem:dist}(ii), $d(x,hx)^2=2\sum_{a,b\in I}K_{ab}(h)$ for $h\in G_W$, where $K_{ab}(h)=nf(\min(a,b))-\dim(F_a\cap hF_b)\ge0$.

\emph{Generators.} The computation of $\dim(F_a\cap sF_b)$ in the proof of Theorem~\ref{thm:shiftflag} uses only the inclusions $rP_b\subseteq P_{b+1}$. It shows that $e_{ij}(r)^{\pm1}$ fixes $x$ for $r\in X_0$, and that $s=e_{ij}(\varepsilon r)$ with $r\in X\setminus X_0$ and $\varepsilon=\pm1$ satisfies $K_{ab}(s)=0$ for $a\ne b$ and
\[
K_{aa}(s)=f(a)-\dim\{w\in P_a:rw\in P_a\}\le f(a)-f(a-1),
\]
with $f(-1)=0$. The sum over $a\in I$ telescopes, so $d(x,sx)^2\le2f(\max I)\le4f(\min I)$ and $\E_{s\in S}d(x,sx)^2\le4\varphi f(\min I)$.

\emph{Random elements.} As in the proof of Theorem~\ref{thm:shiftflag}, for uniform $h\in G_W$,
\[
\E\,q^{\dim(F_a\cap hF_b)}=1+\frac{(q^{nf(a)}-1)(q^{nf(b)}-1)}{q^{nD}-1}\le2,
\]
because $f(a)+f(b)\le D$. Jensen's inequality gives $\E\dim(F_a\cap hF_b)\le\log_q2\le1$, and therefore, since $n\ge3$,
\[
\E_hd(x,hx)^2\ge2\sum_{a,b\in I}\bigl(nf(\min(a,b))-1\bigr)\ge2(n-1)|I|^2f(\min I)\ge4|I|^2f(\min I).
\]

\emph{Conclusion.} By Lemma~\ref{lem:poincare-basic}(i), $\gamma(\Cay(G_W,S),\V(W^n))\ge|I|^2/\varphi$, which gives (i) by the choice of $I$. For (ii), $C(L+2)^m\ge\beta(L+1)\ge f(L+1)>D/2$, so $L+1>(D/(2C))^{1/m}-1$. Moreover $\gamma_{\Had}\ge\gamma(\cdot,\V(W^n))$, since $\V(W^n)$ is a Hadamard space (Proposition~\ref{prop:vb}).
\end{proof}

\begin{corollary}[polynomial rings]\label{cor:polyring}
Let $m\ge1$ and $n\ge3$, and let $R=\F_q[x_1,\dots,x_m]$ with $X=\{1,x_1,\dots,x_m\}$, to which an element $\zeta$ with $\F_q=\F_p(\zeta)$ is added if $q\ne p$. For a maximal ideal $\mathfrak m$ of $R$ with residue field $\F_{q^D}$, $D\ge2$, let $\alpha_l\in\F_{q^D}$ be the image of $x_l$, and let $S_{\mathfrak m}$ be the multiset of elementary matrices $e_{ij}(\pm1)$, $e_{ij}(\pm\alpha_l)$ and, if $q\ne p$, $e_{ij}(\pm\zeta)$ in $\SL_n(\F_{q^D})$. Then
\[
\gamma_{\Had}(\Cay(\SL_n(\F_{q^D}),S_{\mathfrak m}))\ge\frac{\bigl((D/2)^{1/m}-1\bigr)_+^2}{(\log_2D)^2},
\]
and these Cayley graphs form a family of bounded-degree expanders.
\end{corollary}

\begin{proof}
Here $\beta(a)=\binom{a+m}{m}\le(a+1)^m$. The module $W=R/\mathfrak m$ is simple, $G_W=\SL_n(\F_{q^D})$, and $S$ maps onto $S_{\mathfrak m}$. Theorem~\ref{thm:polygrowth}(ii) with $C=1$ and $\varphi\le1$ gives the bound. Since $S$ generates $\EL_n(R)$, which has property~(T) for $n\ge3$~\cite[Theorem~1.1]{EJZ10}, the finite quotients $\SL_n(\F_{q^D})$ of $\EL_n(R)$ with the images of $S$ form an expander family~\cite[Proposition~3.3.1]{Lubotzky94}.
\end{proof}

For $m\ge2$ the ring $R$ is not a Dedekind ring of arithmetic type, so Theorem~\ref{thm:allff} does not apply to these families. Theorem~\ref{thm:shiftflag} does not apply directly either: if $1$, $\alpha_1$ and $\alpha_2$ are linearly independent over $\F_q$, then no complete flag $0\subset P_1\subset P_2\subset\dots$ of $W$ satisfies $rP_a\subseteq P_{a+1}$ for all $r\in X$, since $P_2$ would contain $P_1+\alpha_1P_1+\alpha_2P_1$, which has dimension $3$.

\begin{corollary}[virtually nilpotent groups]\label{cor:nilpotent}
Let $\Lambda$ be an infinite finitely generated virtually nilpotent group with degree of polynomial growth $m$, let $T$ be a finite symmetric generating set, and let $R=\F_q[\Lambda]$ with $X=\{1\}\cup T$, to which $\zeta$ is added if $q\ne p$, as in Corollary~\ref{cor:polyring}. There is $C$ such that for $n\ge3$ and every simple $R$-module $W$ with $2\le D=\dim_kW<\infty$,
\[
\gamma_{\Had}(\Cay(G_W,S))\ge\frac{\bigl((D/(2C))^{1/m}-1\bigr)_+^2}{(\log_2D)^2}.
\]
For the integral Heisenberg group $\Lambda=H_3(\Z)$, which has $m=4$, the algebra $R$ has simple modules of unbounded dimension, and the corresponding graphs $\Cay(G_W,S)$ form an expander family that is not a Hadamard expander.
\end{corollary}

\begin{proof}
Here $\beta(a)$ is the number of elements of $\Lambda$ of word length at most $a$, so $\beta(a)\le C(a+1)^m$ by the theorem of Bass and Guivarc'h~\cite{Bass72,Guivarch73}, and Theorem~\ref{thm:polygrowth}(ii) gives the bound. For $H_3(\Z)$ and a prime $\ell\ne p$, the algebra $\F_q[H_3(\Z/\ell\Z)]$ is semisimple, the centre of $H_3(\Z/\ell\Z)$ acts nontrivially on some simple module, and every absolutely irreducible representation on which the centre acts nontrivially has dimension $\ell$. These simple modules are simple $R$-modules of dimension at least $\ell$. The group $\EL_n(R)$ has property~(T)~\cite[Theorem~1.1]{EJZ10}, and the expander property follows as in the proof of Corollary~\ref{cor:polyring}.
\end{proof}

\begin{corollary}[subexponential growth]\label{cor:subexp}
Suppose that $\log\beta(t)=o(t)$ as $t\to\infty$, in the setting of Theorem~\ref{thm:polygrowth}. Then
\[
\gamma(\Cay(G_W,S),\V(W^n))\to\infty\qquad\text{as }\dim_kW\to\infty,
\]
where $W$ ranges over the finite-dimensional simple $R$-modules. For example, let $q$ be odd, let $\Lambda$ be the first Grigorchuk group with its generating involutions $a,b,c,d$, and let $R=\F_q[\Lambda]$, which is generated as a ring by $1,a,b,c,d$ and, if $q\ne p$, an element $\zeta$ with $\F_q=\F_p(\zeta)$. Then $R$ has simple modules of unbounded dimension, and the corresponding graphs $\Cay(G_W,S)$ form an expander family that is not a Hadamard expander.
\end{corollary}

\begin{proof}
Put $t^*(y)=\min\{t:\beta(t)>y\}$. Since $\beta(L+1)\ge f(L+1)>D/2$, we have $L+1\ge t^*(D/2)$, so Theorem~\ref{thm:polygrowth}(i) gives $\gamma(\Cay(G_W,S),\V(W^n))\ge t^*(D/2)^2/(\log_2D)^2$. For every $\varepsilon>0$ we have $\beta(t)\le e^{\varepsilon t}$ for large $t$, hence $t^*(y)\ge(\ln y)/\varepsilon$ for large $y$, and therefore $t^*(D/2)/\log_2D\to\infty$.

For the example, $\beta(t)$ is the number of elements of $\Lambda$ of word length at most $t$, which grows subexponentially~\cite{Grigorchuk84}. The group $\Lambda$ is an infinite, finitely generated, residually finite $2$-group~\cite{Grigorchuk80}. A finitely generated residually finite group of exponent $2^k$ is finite, by Zelmanov's solution of the restricted Burnside problem for $2$-groups~\cite{Zelmanov91}. Hence $\Lambda$ has elements of order $2^k$ for every $k$, and such an element keeps its order in some finite quotient $Q$ of $\Lambda$, which is a $2$-group. Since $q$ is odd, $\F_q[Q]$ is semisimple, so if $h\in Q$ has order $2^k$, then $h^{2^{k-1}}$ acts nontrivially on some simple $\F_q[Q]$-module $W$. On $W$ the element $h$ has a primitive $2^k$-th root of unity as an eigenvalue, so $\dim W$ is at least the order of $q$ modulo $2^k$. This order tends to infinity with $k$, because $v_2(q^e-1)\le v_2(q^2-1)+v_2(e)$ for $e\ge1$. Each such $W$ is a simple $R$-module. As in the proof of Corollary~\ref{cor:polyring}, $\EL_n(R)$ has property~(T)~\cite[Theorem~1.1]{EJZ10}, so the graphs $\Cay(G_W,S)$ form an expander family.
\end{proof}

If the Krylov dimensions grow exponentially, that is, $f(a)\ge c\lambda^a$ for all $a\le L$, with $c>0$ and $\lambda>1$ independent of $W$, then $L\le\log_\lambda(D/(2c))$, and the bound of Theorem~\ref{thm:polygrowth}(i) is $O(1)$ as $D\to\infty$.

\subsection{A barrier for \texorpdfstring{$\SL_3(\F_p)$}{SL(3,Fp)}}
The families above use root groups that are not cyclic: in $\SL_n(\F_p[t]/(f))$ the root group $\{e_{ij}(c)\}$ is spanned additively by many generators, and the degree grows through commutators. For $\SL_3(\F_p)$ with its elementary generators the root groups are cyclic, and we show that this restricts the representations in whose vector buildings a witness can lie. We first reduce arbitrary maps to orbit maps.

\begin{proposition}\label{prop:maps-orbits}
Let $Q$ be a finite group with symmetric generating set $S$, $k$ a field, and $f\colon Q\to\V(k^M)$ any map. Let $Q$ act on $k^M\otimes k[Q]$ trivially on $k^M$ and by the right regular representation on $k[Q]$. Then there is $x_f\in\V(k^M\otimes k[Q])$ with $d(x_f,hx_f)^2=\sum_{g\in Q}d(f(g),f(gh))^2$ for all $h\in Q$. In particular the orbit ratio of $x_f$ equals the Poincar\'e ratio of $f$, and $\sup_{M,f}$ of the Poincar\'e ratios of maps $Q\to\V(k^M)$ equals the supremum of the orbit ratios $R(x)$ over all $k[Q]$-modules $V$ and $x\in\V(V)$.
\end{proposition}

\begin{proof}
Write $k^M\otimes k[Q]=\bigoplus_gV_g$ with $V_g=k^M\otimes\delta_g$. For points $y_g,z_g\in\V(V_g)$ choose frames $A_g$ adapted to both; then $\bigsqcup_gA_g$ is adapted to $\bigoplus_gy_g$ and $\bigoplus_gz_g$, and $d(\bigoplus y_g,\bigoplus z_g)^2=\sum_gd(y_g,z_g)^2$. Let $x_f=\bigoplus_gf(g)$, with $f(g)$ transported to $V_g$. The element $h$ maps $V_g$ onto $V_{gh^{-1}}$ compatibly with the identifications with $k^M$, so the $V_g$-component of $hx_f$ is $f(gh)$. Conversely, orbit maps are maps.
\end{proof}

Fix $x\in\V(V)$, written as an increasing filtration $(F_u)_{u\in\R}$ (in an adapted frame, $F_u$ is spanned by the lines of level at most $u$, the level being minus the value of the frame function). For $T\in\GL(V)$ and $t\ge0$ put
\[
R_t(T)=\int_\R\rank\bigl(\pi_{u+t}\circ T|_{F_u}\bigr)\,du,\qquad U(T)=2\int_0^\infty R_t(T)\,dt,
\]
where $\pi_v\colon V\to V/F_v$ is the projection; the integrand is a step function with compact support.

\begin{lemma}\label{lem:updown}
$d(x,Tx)^2=U(T)+U(T^{-1})$.
\end{lemma}

\begin{proof}
Let $A$ be a frame adapted to $x$ and $T^{-1}x$, and let $u_L,u_L'$ be the levels of $L\in A$ for $F_\bullet$ and $T^{-1}F_\bullet$. Then $F_u\cap T^{-1}F_{u+t}$ is spanned by the lines with $u_L\le u$ and $u'_L\le u+t$, so $\rank(\pi_{u+t}T|_{F_u})=\#\{L:u_L\le u<u_L'-t\}$, and integration gives $R_t(T)=\sum_L(u'_L-u_L-t)^+$ and $U(T)=\sum_L((u'_L-u_L)^+)^2$. The frame $TA$ is adapted to $x$, with levels $u'_L$, and to $Tx$, with levels $u_L$, so $U(T^{-1})=\sum_L((u_L-u'_L)^+)^2$. The multisets of levels of $x$ and $T^{-1}x$ agree, so the sum is $d(x,T^{-1}x)^2=d(Tx,x)^2$.
\end{proof}

\begin{lemma}\label{lem:powers}
For $j\ge1$ and $t\ge0$, $R_t(T^j)\le j\,R_{t/j}(T)$. If $P=\sum_{j=0}^{m-1}c_jT^j$, then $U(P)\le S_mU(T)$ with $S_m=\sum_{j=1}^{m-1}j^2$.
\end{lemma}

\begin{proof}
Fix $u$, put $K_0=F_u$ and $K_i=\{w\in K_{i-1}:T^iw\in F_{u+it/j}\}$. For $w\in K_{i-1}$ we have $T^{i-1}w\in F_{u+(i-1)t/j}$, so the map $w\mapsto\pi_{u+it/j}(T^iw)$ on $K_{i-1}$ factors through $\pi_{u+it/j}\circ T|_{F_{u+(i-1)t/j}}$, and $\operatorname{codim}_{K_{i-1}}K_i\le\rank(\pi_{u+it/j}T|_{F_{u+(i-1)t/j}})$. Since $T^jK_j\subseteq F_{u+t}$, the rank of $\pi_{u+t}T^j|_{F_u}$ is at most $\operatorname{codim}_{F_u}K_j$, hence at most the sum of these ranks. Integrating over $u$ and translating gives the first claim. For $P$, the rank of a sum is at most the sum of the ranks, the term $j=0$ vanishes because $F_u\subseteq F_{u+t}$, and so $R_t(P)\le\sum_{j=1}^{m-1}jR_{t/j}(T)$; integrating in $t$ yields $U(P)\le\sum_jj^2U(T)$.
\end{proof}

\begin{theorem}[algebra-span barrier]\label{thm:barrier}
Let $T\in\GL(V)$, $m=\dim k[T]$, and $P\in k[T]$ invertible. Then $d(x,Px)^2\le S_m\,d(x,Tx)^2$ for every $x\in\V(V)$.
\end{theorem}

\begin{proof}
The algebra $k[T]$ is spanned by $T^0,\dots,T^{m-1}$, and also by $T^0,T^{-1},\dots,T^{-(m-1)}$, since $T^{-1}\in k[T]$ and $k[T^{-1}]=k[T]$. Moreover $P^{-1}\in k[T]$. Lemma~\ref{lem:powers}, applied with $T$ and with $T^{-1}$, gives $U(P),U(P^{-1})\le S_m\min(U(T),U(T^{-1}))$. By Lemma~\ref{lem:updown}, $d(x,Px)^2=U(P)+U(P^{-1})\le S_m(U(T)+U(T^{-1}))=S_md(x,Tx)^2$.
\end{proof}

\begin{corollary}\label{cor:barrier}
Let $p\ge3$, let $\varrho$ be a representation of $\SL_3(\F_p)$ on a finite-dimensional vector space $V$ over any field, and let $m=\dim k[\varrho(e_{12}(1))]$. Then for $S=\{e_{ij}(\pm1)\}$ and every $x\in\V(V)$,
\[
\E_gd(x,gx)^2\le2592\,(m-1)m(2m-1)\,\E_{s\in S}d(x,sx)^2.
\]
\end{corollary}

\begin{proof}
All $e_{ij}(1)$ are conjugate, so $m$ does not depend on $(i,j)$. Since $e_{ij}(a)=e_{ij}(1)^a$, Theorem~\ref{thm:barrier} gives $d(x,e_{ij}(a)x)^2\le S_md(x,e_{ij}(1)x)^2$. Every element of the big cell $U^-TU^+$ is a product of $18$ root elements: three in each unipotent factor, and twelve for the torus, since $\operatorname{diag}(t,t^{-1})=w(t)w(-1)$ in $\SL_2$ with $w(t)=e_{12}(t)e_{21}(-t^{-1})e_{12}(t)$. The big cell has more than $|\SL_3(\F_p)|/2$ elements for $p\ge3$, so every element is a product of two elements of it, hence of $36$ root elements $r_i$. By the triangle inequality and Cauchy--Schwarz, $d(x,gx)^2\le36\sum_id(x,r_ix)^2\le36^2S_m\max_{i\ne j}d(x,e_{ij}(1)x)^2$, and the maximum is at most $\sum_{s\in S}d(x,sx)^2=12\,\E_sd(x,sx)^2$. Finally $36^2\cdot12\cdot S_m=2592(m-1)m(2m-1)$.
\end{proof}

By Proposition~\ref{prop:maps-orbits}, a vector-building witness against $\Cay(\SL_3(\F_p),S)$ is an orbit witness in some representation, and Corollary~\ref{cor:barrier} confines it to representations in which $\varrho(e_{12}(1))$ generates an algebra of dimension tending to infinity. In other words, $\Cay(\SL_3(\F_p),S)$ is an expander with respect to all vector buildings over $k$ if and only if the orbit ratios in the modules $k^M\otimes k[\SL_3(\F_p)]$ of Proposition~\ref{prop:maps-orbits} are uniformly bounded; by Theorem~\ref{thm:dichotomy}(a) this holds when $k$ has characteristic $0$. The regular representation has $m=p$, for which the bound is weaker than the general bound $|S|\diam^2=O(\log^2p)$ of Lemma~\ref{lem:poincare-basic}(ii).
\subsection{Tripod-free targets of low dimension}\label{subsec:tripodfree}
The tangent cones of the buildings in Theorem~\ref{thm:distortion} contain tripods, and by Remark~\ref{rem:IKN} their Izeki--Nayatani invariants tend to~$1$ as the rank grows. This subsection gives an explicit bound in the absence of tripods.

For a finitely supported probability measure $\mu$ on a Hadamard space $X$ with barycentre $b$, the Izeki--Nayatani invariant is
\[
\delta(\mu)=\inf_\varphi\frac{|\E_\mu\varphi|^2}{\E_\mu|\varphi|^2},
\]
where $\varphi$ runs over the maps $\operatorname{supp}\mu\to H$ into a Hilbert space with $|\varphi(y)|=d(y,b)$ and $|\varphi(y)-\varphi(y')|\le d(y,y')$; for a Dirac measure put $\delta(\mu)=0$. Then $\delta(X)=\sup_\mu\delta(\mu)$~\cite[Definition~6.1]{IN05}. If $\delta(X)<1$, then
\begin{equation}\label{eq:IN-delta}
\gamma(G,X)\le\frac{2\gamma_H(G)}{1-\delta(X)}
\end{equation}
for every finite connected regular graph $G$~\cite{IN05}. The proof is that of Lemma~\ref{lem:IN}, with $\iota_b\circ\Log_b$ replaced by a map $\varphi$ as above for $\mu=f_\#(\mathrm{unif}_V)$ with $|\E_\mu\varphi|^2\le\delta'\E_\mu|\varphi|^2$, $\delta'\in(\delta(X),1)$: then $\E_{u,v}|\varphi f(u)-\varphi f(v)|^2=2\E_\mu|\varphi|^2-2|\E_\mu\varphi|^2\ge2(1-\delta')\E_vd(f(v),b)^2$, while $\E_{u,v}d(f(u),f(v))^2\le4\E_vd(f(v),b)^2$.

Toyoda~\cite[Theorem~1.1]{Toyoda10} shows that $\sup\delta<1$ over every family of Hadamard spaces whose tangent cones are products of Euclidean cones over a Gromov--Hausdorff precompact family of CAT(1) spaces. Here we assume instead that there are no tripods and that the dimension is at most~$3$; no precompactness is needed, and Theorem~\ref{thm:tripodfree}(b) assumes no compactness at all. For a CAT(1) space $\Sigma$ write $\bar d=\min(d,\pi)$, and say that $\Sigma$ satisfies $(H_\varepsilon)$, for $\varepsilon\in(0,\pi)$, if it contains no three points pairwise at distance at least $\pi-\varepsilon$. By the triangle inequality, every metric space satisfies
\begin{equation}\label{eq:tripod}
\sum_{1\le i<j\le3}d(a_i,a_j)^2\le(4-\eta)\sum_{i=1}^3d(a_i,c)^2\qquad(a_1,a_2,a_3,c\in X)
\end{equation}
with $\eta=0$, and an isometric tripod with centre $c$ and equal legs gives equality. We say that $X$ satisfies the \emph{$\eta$-tripod inequality} if~\eqref{eq:tripod} holds with a given $\eta>0$.

\begin{theorem}\label{thm:tripodfree}
Let $X$ be a Hadamard space with $\gdim X\le3$.
\begin{enumerate}[label=(\alph*)]
\item Let $\varepsilon\in(0,\pi)$. Suppose that for every $b\in X$ the space $S_bX$ is compact and satisfies $(H_\varepsilon)$, that $S_v(S_bX)$ satisfies $(H_\varepsilon)$ for every $v\in S_bX$, and that every space of directions of $S_v(S_bX)$ has at most two points. Then $\delta(X)\le\cos^4(\varepsilon/2)$.
\item If $X$ satisfies the $\eta$-tripod inequality for some $\eta\in(0,4]$, then $\delta(X)\le(1-\eta/4)^2$.
\end{enumerate}
In both cases~\eqref{eq:IN-delta} bounds $\gamma(G,X)$ by a multiple of $\gamma_H(G)$ that depends only on $\varepsilon$, respectively $\eta$.
\end{theorem}

The proof uses a polar decomposition at the maximum of a balance function on the space of directions. A finitely supported probability measure $w=\sum_jw_j\delta_{\sigma_j}$ on a CAT(1) space $\Sigma$ is \emph{balanced} if
\[
B_w(v)=\sum_jw_j\cos\bar d(v,\sigma_j)\le0\qquad\text{for all }v\in\Sigma.
\]
A map $g\colon\operatorname{supp}w\to S(H)$ into the unit sphere of a Hilbert space is \emph{admissible} if $\angle(g(\sigma),g(\tau))\le\bar d(\sigma,\tau)$ for all $\sigma,\tau$. Put $D(w)=\min_g|\E_wg|^2$; the minimum exists, since it is the minimum of $\sum_{j,k}w_jw_kK_{jk}$ over the compact set of positive semidefinite matrices with $K_{jj}=1$ and $K_{jk}\ge\cos\bar d(\sigma_j,\sigma_k)$. Put $\beta(w)=-\sup_\Sigma B_w$. We call $\Sigma$ \emph{D-trivial} if $D(w)=0$ for every balanced $w$. These notions use only $\bar d$, so they make sense for any metric space. Toyoda's invariant $\tilde\delta(w)$~\cite[Definition~3.1]{Toyoda10} is defined in the same way, but with maps defined on all of $\Sigma$; so $D(w)\le\tilde\delta(w)$, and $\Sigma$ is D-trivial if $\tilde\delta(\Sigma)\le0$. By~\cite[Lemma~3.2]{Toyoda10}, $w$ is balanced if and only if the apex is the barycentre of $w$ in $C(\Sigma)$.

\begin{lemma}\label{lem:tcred}
Let $\mu$ be a finitely supported probability measure on a Hadamard space $X$ with barycentre $b$, not a Dirac measure. For $y\ne b$ write $\Log_by=t_y\sigma_y$ with $t_y>0$ and $\sigma_y\in S_bX$, and put $W=\sum_y\mu(y)t_y$ and $Z=\sum_y\mu(y)t_y^2$. Then $w=W^{-1}\sum_{y\ne b}\mu(y)t_y\delta_{\sigma_y}$ is balanced on $S_bX$, and $\delta(\mu)\le(W^2/Z)D(w)\le D(w)$.
\end{lemma}

\begin{proof}
Since $b$ minimises $z\mapsto\int d(z,y)^2\,d\mu(y)$, the first variation formula of Section~\ref{sec:bary} gives $\sum_{y\ne b}\mu(y)t_y\cos\angle(\xi,\sigma_y)\le0$ for every direction $\xi$ of a geodesic at $b$. By density, and since $\cos\angle$ is $1$-Lipschitz, this holds for every $\xi\in S_bX$. On $S_bX$ the metric is at most $\pi$, so $\bar d=\angle$ and $w$ is balanced. For admissible $g$ put $\Phi(t\sigma)=t\,g(\sigma)$. By the cone law of cosines, $|\Phi(t\sigma)-\Phi(s\tau)|^2=t^2+s^2-2ts\cos\angle(g\sigma,g\tau)\le d_{T_bX}(t\sigma,s\tau)^2$. By~\eqref{eq:tangent-limit}, $\varphi=\Phi\circ\Log_b$ is a competitor in the definition of $\delta(\mu)$. Moreover $|\E_\mu\varphi|^2=W^2|\E_wg|^2$, $\E_\mu|\varphi|^2=Z$, and $W^2\le Z$ by Cauchy--Schwarz.
\end{proof}

\begin{lemma}\label{lem:polar}
Let $w$ be balanced on a complete CAT(1) space $\Sigma$, and let $B_w$ attain its supremum $-\beta(w)$ at $v\in\Sigma$. Put $a(\sigma)=\bar d(v,\sigma)$ and $M=\E_w\sin a$. If $M>0$, let $\tilde w$ be the probability measure on $S_v\Sigma$ with mass $w(\sigma)\sin a(\sigma)/M$ at the direction $u(\sigma)$ of $[v,\sigma]$ for each $\sigma$ with $0<a(\sigma)<\pi$. Then $\tilde w$ is balanced, and
\[
D(w)\le\beta(w)^2+M^2D(\tilde w).
\]
In particular $D(w)\le\beta(w)^2$ if $S_v\Sigma$ is D-trivial; this also holds if $M=0$.
\end{lemma}

\begin{proof}
Geodesics of length less than $\pi$ in a CAT(1) space are unique, so $u(\sigma)$ is defined when $0<a(\sigma)<\pi$.

\emph{Balance.} Let $c$ be a geodesic from $v$ with direction $\xi$. If $0<a(\sigma)<\pi$, the first variation formula~\cite[Corollary~II.3.6]{BH} gives $\frac{d}{dt}\big|_{t=0^+}\cos\bar d(c(t),\sigma)=\sin a(\sigma)\cos\angle(\xi,u(\sigma))$. The remaining atoms have one-sided derivative $0$: for $\sigma=v$ because $\cos t=1-O(t^2)$; if $d(v,\sigma)>\pi$ because $\cos\bar d(\cdot,\sigma)=-1$ near $v$; and if $d(v,\sigma)=\pi$ because $-1\le\cos\bar d(c(t),\sigma)\le\cos(\pi-t)$. Since $v$ maximises $B_w$, we get $M\,\E_{\tilde w}\cos\angle(\xi,\cdot)\le0$ for every geodesic direction $\xi$, hence by density for every $\xi\in S_v\Sigma$.

\emph{Polar maps.} Let $h\colon\operatorname{supp}\tilde w\to S(H')$ be admissible, with $H'\perp e_0$, and put $g(\sigma)=\cos a(\sigma)\,e_0+\sin a(\sigma)\,h(u(\sigma))$, where the second term is absent if $\sin a(\sigma)=0$. We show that $g$ is admissible. If $\bar d(\sigma,\sigma')=\pi$ there is nothing to prove. If $a=\pi$, then $g(\sigma)=-e_0$ and $\angle(g\sigma,g\sigma')=\pi-a'\le d(\sigma,\sigma')$, since $d(v,\sigma)\ge\pi$; if $a=0$ the angle is $a'=\bar d(\sigma,\sigma')$. Let $0<a,a'<\pi$, $d=d(\sigma,\sigma')<\pi$ and $\theta=\angle_v(u,u')\ge\angle(hu,hu')$. Then $\cos\angle(g\sigma,g\sigma')\ge\cos a\cos a'+\sin a\sin a'\cos\theta=\cos\tilde d$, where $\tilde d$ is the third side of the spherical triangle with sides $a,a'$ and angle $\theta$. If $a+a'+d<2\pi$, CAT(1) angle comparison gives $d\ge\tilde d$. Otherwise $d\ge2\pi-a-a'\ge\tilde d$, because a spherical triangle has perimeter at most $2\pi$. In both cases $\angle(g\sigma,g\sigma')\le d$.

\emph{Mean.} $\E_wg=(\E_w\cos a)e_0+M\,\E_{\tilde w}h=-\beta(w)e_0+M\,\E_{\tilde w}h$, with orthogonal summands.
\end{proof}

\begin{lemma}\label{lem:MS}
If $\Sigma$ satisfies $(H_\varepsilon)$, then $\beta(w)\le\cos^2(\varepsilon/2)$ for every balanced $w$ on $\Sigma$.
\end{lemma}

\begin{proof}
Since $B_w\le-\beta(w)$ everywhere, $\beta(w)\le-\E_wB_w=-\sum_{j,k}w_jw_k\cos\bar d(\sigma_j,\sigma_k)$. Call a pair $j\ne k$ far if $\bar d(\sigma_j,\sigma_k)\ge\pi-\varepsilon$. By $(H_\varepsilon)$ the far graph on $\operatorname{supp}w$ has no triangle, so by the theorem of Motzkin and Straus~\cite{MotzkinStraus65} the mass $m_f=\sum_{(j,k)\text{ far}}w_jw_k$ of its ordered pairs is at most $1/2$. Far pairs contribute at most $1$, and all other pairs, including $j=k$, contribute at most $\cos\varepsilon$. Hence $\beta(w)\le m_f+(1-m_f)\cos\varepsilon\le(1+\cos\varepsilon)/2=\cos^2(\varepsilon/2)$.
\end{proof}

\begin{lemma}\label{lem:circle}
For $L\ge2\pi$ the circle $S^1_L$ of length $L$ is D-trivial; the map can be taken into $S^1\subset\C$.
\end{lemma}

\begin{proof}
Let $w$ be balanced, with atoms $\sigma_1,\dots,\sigma_m$ in cyclic order and gaps $\alpha_j>0$, $\sum\alpha_j=L$. The set $P=\{g\in\R^m:0\le g_j\le\alpha_j,\ \sum g_j=2\pi\}$ is nonempty, convex and compact. For $g\in P$ send $\sigma_j$ to $e^{i\phi_j}$ with $\phi_j=\sum_{i<j}g_i$. If $j<k$, $G=g_j+\dots+g_{k-1}$ and $A=\alpha_j+\dots+\alpha_{k-1}$, then $G\le A$ and $2\pi-G\le L-A$, so the image angle $\min(G,2\pi-G)$ is at most $d(\sigma_j,\sigma_k)$, and the map is admissible. Let $m(g)=\sum_jw_je^{i\phi_j}$. For $v\in S^1_L$ let $\theta_v(x)\in[-\pi,\pi]$ be the signed length of a shortest arc from $v$ to $x$, clipped to $[-\pi,\pi]$, and let $\psi_v\colon S^1_L\to S^1$ send $x$ to $e^{i\theta_v(x)}$. This map has degree~$1$, collapses the arc opposite $v$ to $-1$, is isometric elsewhere, and its gaps $g(v)$ lie in $P$ and depend continuously on $v$. Since $\cos\theta_v(\sigma_j)=\cos\bar d(v,\sigma_j)$, rotating $\psi_v$ so that $\sigma_1\mapsto1$ gives $m(g(v))=p(v)\,(B_w(v)+iI(v))$ with $p(v)=e^{-i\theta_v(\sigma_1)}$ and $I(v)=\sum_jw_j\sin\theta_v(\sigma_j)$. If $m$ had no zero on $P$, then $u=m/|m|$ would be null-homotopic on $P$, so $u\circ g$ would have degree~$0$. But $u(g(v))/(-p(v))=-(B_w+iI)/|B_w+iI|$ has nonnegative real part, since $B_w\le0$, so it is never $-1$. Hence $u\circ g\simeq-p$, which has degree $1$, a contradiction.
\end{proof}

\begin{lemma}\label{lem:dim1}
Let $\Lambda$ be a complete CAT(1) space with $\gdim\Lambda\le1$ satisfying $(H_\varepsilon)$, whose spaces of directions have at most two points. Then $\Lambda$ is D-trivial.
\end{lemma}

\begin{proof}
\emph{No branching.} Two geodesics $c,c'$ of length $s<\pi/2$ leaving $x$ in the same direction coincide. Otherwise, after shortening them, $c(s)\ne c'(s)$, and $f=d(x,\cdot)$ is convex on $\gamma=[c(s),c'(s)]$, with $f=s$ at both ends; moreover $x\notin\gamma$, since otherwise $c$ and $c'$ would make angle $\pi$ at $x$. If $f$ is minimal at an endpoint, say $c(s)$, then $f\equiv s$ on $\gamma$ by convexity, so by the first variation formula $\gamma$ makes angle $\pi/2$ with $[c(s),x]$ at $c(s)$. This is impossible, since $S_{c(s)}\Lambda$ is a CAT(1) space with at most two points, so its distinct points are at distance $\pi$. If $f$ is minimal at an interior point $q$, then $[q,x]$ makes angle $\pi$ with both directions of $\gamma$ at $q$, giving three directions at $q$. So every ball of radius less than $\pi/2$ is a point, an arc ending at its centre, or an arc through its centre, and, $\Lambda$ being complete, each component of $\Lambda$ is a point, a closed arc, a ray, a line or a circle.

\emph{Classification.} Points in different components are at distance at least $\pi$, so by $(H_\varepsilon)$ there are at most two components, and if there are two, each has diameter less than $\pi-\varepsilon$. An arc of length at least $2(\pi-\varepsilon)$ contains three points pairwise at distance at least $\pi-\varepsilon$, so arcs have length less than $2\pi$, and rays and lines do not occur. Circles have length at least $2\pi$ by the CAT(1) condition and less than $3\pi$ by $(H_\varepsilon)$. So $\Lambda$ is (a) a circle of length $L\in[2\pi,3\pi)$, (b) an arc of length $\ell<2\pi$, or (c) two arcs at distance at least $\pi$, each of diameter less than $\pi-\varepsilon$; here points are arcs of length $0$.

\emph{Embedding into circles.} Case (a) is Lemma~\ref{lem:circle}: only $\bar d$ matters, and it agrees with the truncated intrinsic metric of the circle. In case (b), embed the arc $[0,\ell]$ isometrically into a circle $S^1_{L'}$ with $L'\ge2\ell+2\pi$; then $\bar d$ is unchanged on the arc. Let $v$ lie outside the arc, nearer the end $\ell$, at distances $t_R\le t_L$ from the two ends. Then $t_L\ge(L'-\ell)/2\ge\ell/2+\pi$, so for $\sigma$ in the arc $d(v,\sigma)=\min(t_R+\ell-\sigma,t_L+\sigma)\ge\ell-\sigma=d(\ell,\sigma)$, because $\ell/2<\pi$. Hence $B_w(v)\le B_w(\ell)\le0$, and symmetrically near the end $0$. So $w$ is balanced on $S^1_{L'}$, and Lemma~\ref{lem:circle} applies there. In case (c), place the two arcs on a circle with gaps of length at least $2\pi$ between them. A point $v$ in a gap is within distance less than $\pi$ of at most one arc. If it is within distance $\pi$ of none, then $B_w(v)=-1$. Otherwise, let $e$ be the nearer end of that arc. Then $d(v,\sigma)\ge d(e,\sigma)$ for $\sigma$ in that arc, and $\bar d=\pi$ from both $v$ and $e$ to the other arc, so $B_w(v)\le B_w(e)\le0$. Again Lemma~\ref{lem:circle} applies.
\end{proof}

\begin{lemma}\label{lem:Heps}
Let $X$ satisfy the $\eta$-tripod inequality, and let $\cos^2(\varepsilon/2)>1-\eta/4$. Let $b\in X$, let $\Sigma^\omega$ be an ultrapower of $\Sigma=S_bX$, and let $v\in\Sigma^\omega$. Then $S_bX$, $S_v(\Sigma^\omega)$ and every space of directions of $S_v(\Sigma^\omega)$ satisfy $(H_\varepsilon)$.
\end{lemma}

\begin{proof}
Inequality~\eqref{eq:tripod} involves four points, so it passes to subsets, rescalings and ultralimits. If three points of a CAT(1) space $\Lambda$ are pairwise at distance at least $\pi-\varepsilon$, the corresponding points at distance~$1$ from the apex $o$ of $C(\Lambda)$ satisfy $\sum_{i<j}d(a_i,a_j)^2\ge12\cos^2(\varepsilon/2)>3(4-\eta)=(4-\eta)\sum_id(a_i,o)^2$. So it suffices to embed the relevant cones isometrically, apex to base point, into ultralimits of rescalings of $X$. First, $C(S_bX)$ embeds into $\lim_\omega(X,n\,d,b)$ by $(s,\xi)\mapsto[(c_\xi(s/n))]$, extended to the completion, since angles are strict limits of comparison angles~\cite[Proposition~II.3.1]{BH}. Second, $C(\Sigma^\omega)$ is the ultrapower of $C(\Sigma)$ based at the apex, since cone distances depend continuously on $\bar d$; it therefore embeds into an ultrapower of $\lim_\omega(X,n\,d,b)$. Third, for a CAT(1) space $\Lambda$ and $v\in\Lambda$, $C(S_v\Lambda)$ embeds into $\lim_\omega(C(\Lambda),n\,d,(1,v))$ by $(s,\xi)\mapsto[(1,c_\xi(s/n))]$, extended to the completion, because Alexandrov angles in CAT(1) spaces are strict limits of comparison angles~\cite[Proposition~II.3.1]{BH}. Applying the third step to $\Lambda=\Sigma^\omega$ and then to $\Lambda=S_v(\Sigma^\omega)$ gives the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:tripodfree}]
By Lemma~\ref{lem:tcred} it suffices to bound $D(w)$ for balanced $w$ on $\Sigma=S_bX$. By Kleiner's definition, $\gdim\Sigma\le2$ and $\gdim S_v\Sigma\le1$.

(a) Since $\Sigma$ is compact, $B_w$ attains its supremum at some $v$. By Lemma~\ref{lem:dim1}, $S_v\Sigma$ is D-trivial, so $D(w)\le\beta(w)^2$ by Lemma~\ref{lem:polar}, and $\beta(w)\le\cos^2(\varepsilon/2)$ by Lemma~\ref{lem:MS}.

(b) Pass to an ultrapower $\Sigma^\omega$. It is a complete CAT(1) space~\cite[Corollary~II.3.10]{BH} containing $\Sigma$ isometrically. Along a maximising sequence, $B_w$ attains $\sup_\Sigma B_w$ at a point $v\in\Sigma^\omega$, and $w$ remains balanced on $\Sigma^\omega$, while $\beta(w)$ and $D(w)$ do not change. Moreover $\gdim\Sigma^\omega\le2$: $T_bX=C(\Sigma)$ embeds isometrically into $\lim_\omega(X,n\,d,b)$ (proof of Lemma~\ref{lem:Heps}), so $\gdim T_bX\le3$ by~\ref{G:top}, \ref{G:scale} and~\ref{G:ultra}; the cone $C(\Sigma^\omega)$ is the ultrapower of $T_bX$ based at the apex, so $\gdim C(\Sigma^\omega)\le3$ by~\ref{G:ultra}, and $\Sigma^\omega$ is its space of directions at the apex. Let $\varepsilon<\varepsilon_*$, where $\cos^2(\varepsilon_*/2)=1-\eta/4$. By Lemma~\ref{lem:Heps}, $S_v(\Sigma^\omega)$ and its spaces of directions satisfy $(H_\varepsilon)$. As $\gdim S_v(\Sigma^\omega)\le1$, these spaces of directions are discrete CAT(1) spaces, so their distinct points are at distance $\pi$, and by $(H_\varepsilon)$ each has at most two points. Hence $S_v(\Sigma^\omega)$ satisfies the hypotheses of Lemma~\ref{lem:dim1}, and as in (a) we get $D(w)\le\cos^4(\varepsilon/2)$, using Lemma~\ref{lem:MS} on $\Sigma$. Letting $\varepsilon\to\varepsilon_*$ gives $D(w)\le(1-\eta/4)^2$.
\end{proof}

\begin{remark}[other dimensions]\label{rem:otherdim}
The dimension bound enters only through Lemma~\ref{lem:dim1}. So the conclusion of Theorem~\ref{thm:tripodfree}(a) holds in any dimension if each $S_bX$ is compact and satisfies $(H_\varepsilon)$ and each $S_v(S_bX)$ is D-trivial. Subsets of a Hilbert sphere with the angle metric are D-trivial: if $w$ is balanced, then $m=\E_w\sigma$ satisfies $\ip{\sigma}{m}\le0$ on $\operatorname{supp}w$, so $|m|^2\le0$. So are the circles of Lemma~\ref{lem:circle}. Spherical joins of D-trivial CAT(1) spaces are D-trivial. Indeed, write the points of $\Sigma_1*\Sigma_2$ as $(x,y,\theta)$, $\theta\in[0,\pi/2]$, with $\cos d=\cos\theta\cos\theta'\cos\bar d(x,x')+\sin\theta\sin\theta'\cos\bar d(y,y')$~\cite[Definition~I.5.13]{BH}. Evaluating $B_w$ on $\Sigma_1$ and on $\Sigma_2$ shows that a balanced $w$ induces balanced measures proportional to $\sum_kw_k\cos\theta_k\delta_{x_k}$ and $\sum_kw_k\sin\theta_k\delta_{y_k}$; if $g_1,g_2$ are admissible maps with mean~$0$ for them, then $(x,y,\theta)\mapsto\cos\theta\,g_1(x)\oplus\sin\theta\,g_2(y)$ is admissible with mean~$0$. In particular the suspensions $S^0*S^1_L$, $L\ge2\pi$, are D-trivial. In dimension~$4$ the spaces $S_v(S_bX)$ have geometric dimension at most~$2$. They are D-trivial when they are CAT(1) $2$-spheres or finite planar piecewise spherical complexes (Theorems~\ref{thm:spheres} and~\ref{thm:planar}); the general case is open, see Section~\ref{sec:open}. We know no space satisfying the hypotheses of Theorem~\ref{thm:tripodfree} with $\delta(X)>0$, and no example in which the theorem gives a bound that does not already follow from~\cite{Toyoda10} or from D-triviality of the spaces $S_bX$.
\end{remark}

In dimension~$4$ the relevant spaces include CAT(1) $2$-spheres. Cutting and pasting along geodesics of length $\pi$ produces many of them, by the following theorem. Its proof uses a consequence of Reshetnyak's majorisation theorem~\cite{Reshetnyak68}.

\begin{lemma}\label{lem:majorize}
Let $c$ be a local geodesic from $p$ to $q$ in a CAT(1) space $Y$ with $\ell(c)+d(p,q)<2\pi$. Then $c$ is the geodesic $[p,q]$. In particular, every other local geodesic from $p$ to $q$ has length at least $2\pi-d(p,q)$.
\end{lemma}

\begin{proof}
The closed curve $c\cup[q,p]$ has length less than $2\pi$, so there are a convex region $\Omega\subset S^2$ and a $1$-Lipschitz map $F\colon\Omega\to Y$ whose restriction to $\partial\Omega$ parametrises $c\cup[q,p]$ by arc length. If the arc $c'\subset\partial\Omega$ corresponding to $c$ were not locally a great-circle arc near some interior point, convexity of $\Omega$ would give two nearby points of $c'$ joined by a chord in $\Omega$ shorter than the arc between them, and $F$ would shorten $c$ between the corresponding points, contradicting local minimality. So $c'$ and, likewise, the arc corresponding to $[q,p]$ are great-circle arcs with common endpoints and total length less than $2\pi$. Hence they coincide, and $c=[p,q]$. For $p=q$ the same argument shows $\ell(c)=0$.
\end{proof}

\begin{theorem}\label{thm:lune}
Let $\Sigma'$ be a CAT(1) piecewise spherical metric on $S^2$ with finitely many cone points. Let $s\subset\Sigma'$ be a geodesic segment of length $\pi$ with endpoints $x,y$ whose relative interior contains no cone point. For $\vartheta\in(0,\pi)$, let $\Sigma$ be obtained by cutting $\Sigma'$ along $s$ and gluing in a spherical lune $\mathcal L$ of angle $\vartheta$, a bigon bounded by two great semicircles. Then $\Sigma$ is CAT(1).
\end{theorem}

\begin{proof}
\emph{Reduction.} Refine a geodesic triangulation of $\Sigma'$ so that $s$ is a union of edges, and cut $\mathcal L$ into small spherical triangles. Then $\Sigma$ is a piecewise spherical complex with finitely many shapes. At interior points of the two sides of $\mathcal L$ the gluing is smooth, and at $x$ and $y$ the cone angle increases by $\vartheta$. So the link condition holds, and by~\cite[Theorem~II.5.4]{BH} it suffices to show that every closed geodesic $\zeta$ of $\Sigma$ (in particular, every isometrically embedded circle) has length $\ell(\zeta)\ge2\pi$. The map $\Sigma\to\Sigma'$ collapsing $\mathcal L$ onto $s$, sending a point of $\mathcal L$ to the point of $s$ at the same distance from $x$, is $1$-Lipschitz, so $d_\Sigma\ge d_{\Sigma'}$ under the obvious identification.

\emph{Facts.} (i) If $\zeta$ meets a side of $\mathcal L$ at an interior point without entering the interior of $\mathcal L$, then it runs along that side and continues only through $x$ or $y$. (ii) A geodesic arc entering the interior of $\mathcal L$ through one side leaves it through the other; one entering it at $x$ is a meridian of $\mathcal L$ and reaches $y$. (iii) $d_{\Sigma'}(x,y)=\pi$, and $d_{\Sigma'}(u,u')<\pi$ for $u,u'\in s$ unless $\{u,u'\}=\{x,y\}$.

\emph{Case A: $\zeta$ passes through $x$ and $y$.} Then $\ell(\zeta)\ge2d_\Sigma(x,y)\ge2d_{\Sigma'}(x,y)=2\pi$.

\emph{Case B: $\zeta$ avoids $y$, say.} Call the traversals of the interior of $\mathcal L$ by $\zeta$, and the visits of $\zeta$ to $x$, \emph{events}. There are finitely many of them: visits to $x$ are isolated, and away from small neighbourhoods of them $\zeta$ stays at positive distance from $\{x,y\}$, where each traversal has length bounded below by the width of $\mathcal L$. If there is no event, $\zeta$ avoids $\mathcal L$ by (i), so it is a closed geodesic of $\Sigma'$ and $\ell(\zeta)\ge2\pi$. Otherwise the events cut $\zeta$ into sub-paths $\zeta_1,\dots,\zeta_r$ whose interiors avoid $\mathcal L$, $x$ and $y$. By (i), each $\zeta_i$ is a local geodesic of $\Sigma'$ with endpoints on $s$ minus $y$, and it is not contained in $s$. By Lemma~\ref{lem:majorize} in $\Sigma'$ and by (iii), $\ell(\zeta_i)\ge2\pi-d_{\Sigma'}(\zeta_i(0),\zeta_i(1))$. This is at least $2\pi$ if $\zeta_i$ is a loop at $x$, and greater than $\pi$ otherwise. So $\ell(\zeta)>2\pi$ if $r\ge2$, and $\ell(\zeta)\ge2\pi$ if $r=1$ and the event is a visit to $x$. If $r=1$ and the event is a single traversal of length $\lambda$ from a point at distance $t_0$ from $x$ to a point at distance $t_1$, then $\lambda\ge|t_1-t_0|$, since the distance from $x$ is $1$-Lipschitz on $\mathcal L$, and $|t_1-t_0|$ is the $\Sigma'$-distance between the endpoints of $\zeta_1$. Hence $\ell(\zeta)=\lambda+\ell(\zeta_1)\ge2\pi$.
\end{proof}

\begin{corollary}\label{cor:lunesphere}
Insert lunes of angles $\vartheta_1,\dots,\vartheta_k\in(0,\pi)$ into the round sphere $S^2$ along pairwise disjoint half great circles. The result is CAT(1).
\end{corollary}

\begin{proof}
By induction on $k$: the next cut lies in the round part of the previous sphere, its endpoints are at distance $\pi$ there (at least $\pi$ by the collapse to $S^2$), so it is a geodesic of length $\pi$ without cone points in its interior, and Theorem~\ref{thm:lune} applies.
\end{proof}

\begin{remark}\label{rem:lune}
With a single lune, Corollary~\ref{cor:lunesphere} gives the suspension $S^0*S^1_{2\pi+\vartheta_1}$, which is CAT(1) by the join theorem~\cite[Corollary~II.3.15]{BH} and D-trivial by Remark~\ref{rem:otherdim}. Inoue~\cite[\S8]{Inoue08} inserts bigons of angle at most $\pi/2$ into polars of right-angled hyperbolic polyhedra, whose closed geodesics are longer than $2\pi$. Theorem~\ref{thm:lune} needs no such strict inequality, and its bound is attained: the suspension $S^0*S^1_L$ has closed geodesics of length exactly $2\pi$ through its two cone points.
\end{remark}

\subsection{Spheres of directions}\label{subsec:spheres}
This subsection shows that $\delta(X)=0$ when every space of directions of $X$ is a CAT(1) $2$-sphere (Corollary~\ref{cor:spheres}); no tripod hypothesis is needed. Izeki and Nayatani~\cite{IN05} proved $\delta=0$ for Hadamard manifolds and trees, and that $\delta$ of a product is the largest $\delta$ of its factors~\cite[Proposition~6.5]{IN05}. By the semicontinuity of $\delta$ under ultralimits~\cite[Proposition~4.2]{IKN09}, $\delta=0$ passes to ultralimits, as Pansu observed for asymptotic cones of symmetric spaces~\cite[Exemple~51]{Pansu}. Otherwise the known bounds are $\delta<1$: explicit ones for the building of $\mathrm{PSL}_3(\Q_2)$~\cite{IN05} and for CAT(0) cube complexes, where $\delta\le1/2$~\cite[Theorem~1.4]{FT12}, and bounds under compactness or precompactness assumptions~\cite{Toyoda10,Toyoda16}.

A \emph{CAT(1) $2$-sphere} is a length metric $d$ on $S^2$ that induces its topology and is CAT(1); no regularity is assumed. A space of directions $S_bX$ is a CAT(1) $2$-sphere if, with the angle metric, it is isometric to $(S^2,\bar d)$ for such a $d$.

\begin{theorem}\label{thm:spheres}
For every CAT(1) $2$-sphere $S$ the Euclidean cone $C(S)$ satisfies $\delta(C(S))=0$. In particular $S$ is D-trivial.
\end{theorem}

\begin{corollary}\label{cor:spheres}
Let $X$ be a Hadamard space all of whose spaces of directions are CAT(1) $2$-spheres, for instance a CAT(0) piecewise Euclidean or piecewise hyperbolic $3$-manifold with finitely many shapes. Then $\delta(X)=0$, and $\gamma(G,X)\le2\gamma_H(G)$ for every finite connected regular graph $G$.
\end{corollary}

\begin{proof}
By Lemma~\ref{lem:tcred} and Theorem~\ref{thm:spheres}, $\delta(\mu)=0$ for every finitely supported $\mu$ on $X$; then apply~\eqref{eq:IN-delta}. For such a $3$-manifold the spaces of directions are spherical cone metrics on $S^2$, and they are CAT(1) because $X$ is CAT(0)~\cite[Theorem~II.5.2]{BH}.
\end{proof}

The proof of Theorem~\ref{thm:spheres} realises $C(S)$ as an asymptotic cone of a Hadamard manifold when $S$ is smooth with curvature less than $1$ and closed geodesics longer than $2\pi$, and passes to general $S$ by approximation. Three facts from the literature enter.
\begin{enumerate}[label=(L\arabic*)]
\item\label{F:ultra} For complete CAT(0) spaces $X_n$ and a nonprincipal ultrafilter~$\omega$, the ultralimit satisfies $\delta(X_\omega)\le\lim_\omega\delta(X_n)$~\cite[Proposition~4.2]{IKN09}. Hence $\delta(Y)\le\liminf\delta(X_n)$ whenever proper CAT(0) spaces $(X_n,x_n)$ converge to $(Y,y)$ in the pointed Gromov--Hausdorff sense.
\item\label{F:Schlenker} A $C^\infty$ metric on $S^2$ with Gauss curvature less than $1$ all of whose closed geodesics are longer than $2\pi$ is the pull-back by a diffeomorphism of the third fundamental form of a $C^\infty$ strictly convex surface in $\mathbb H^3$~\cite{Schlenker96}, \cite[Theorem~0.2]{Schlenker06}.
\item\label{F:CHRT} Every CAT(1) $2$-sphere $(S^2,d)$ carries Riemannian metrics $d_n$, $C^\infty$ for smooth structures diffeomorphic to the standard one, with Gauss curvature at most $1$, such that $d_n\to d$ uniformly on $S^2\times S^2$ and $\limsup_n|A|_{d_n}\le|A|_d$ for every compact $A\subset S^2$, where $|\cdot|$ is two-dimensional Hausdorff measure~\cite[Proposition~A.1]{PaperH}. They are constructed as in the smoothing theorem of Chowdhury, Hu, Romney and Tsou~\cite[Theorem~1.4 and \S7]{CHRT25}; \cite[Appendix~A]{PaperH} proves the area inequality and checks the vertex-angle condition on which the curvature bound depends.
\end{enumerate}

\begin{proposition}\label{prop:filling}
Let $\mathcal K\subset\mathbb H^3$ be a compact convex body with $C^\infty$ strictly convex boundary, and let $\mathrm{III}$ be the third fundamental form of $\partial\mathcal K$, with length metric $d_{\mathrm{III}}$. There is a $C^\infty$ Hadamard $3$-manifold $M$ such that $(M,\lambda^{-1}d,o)$ converges to $C(S^2,d_{\mathrm{III}})$ in the pointed Gromov--Hausdorff sense as $\lambda\to\infty$, for every $o\in M$.
\end{proposition}

\begin{proof}
Fix $\tau>0$ so small that $\mathcal K_0=\{x\in\mathcal K:d(x,\partial\mathcal K)\ge\tau\}$ has $C^\infty$ strictly convex boundary, with first fundamental form $I_0$, shape operator $B_0>0$ and Levi-Civita connection $\nabla^0$. In the hyperboloid model write $\mathbf x$ for the position vector and $N_0$ for the outward unit normal of $\partial\mathcal K_0$. The parallel surface $\cosh\tau\,\mathbf x+\sinh\tau\,N_0$ is $\partial\mathcal K$, with outward normal $\sinh\tau\,\mathbf x+\cosh\tau\,N_0$, so
\[
\mathrm{III}=I_0\bigl((\sinh\tau+\cosh\tau B_0)\,\cdot\,,(\sinh\tau+\cosh\tau B_0)\,\cdot\,\bigr).
\]
Choose $\phi\in C^\infty([0,\infty),[0,\tau])$ with $\phi'\ge0$, $\phi(r)=r$ for $r\le r_1<\tau$ and $\phi\equiv\tau$ for $r\ge r_2$. Let $a,b$ solve $a'=\sinh\phi$, $b'=\cosh\phi$, $a(0)=1$, $b(0)=0$, put $J_r=a(r)+b(r)B_0$, and equip $\partial\mathcal K_0\times[0,\infty)$ with
\[
g=dr^2+I_0(J_r\,\cdot\,,J_r\,\cdot\,).
\]
The normal exponential map of $\partial\mathcal K_0$ is a diffeomorphism from $\partial\mathcal K_0\times[0,\infty)$ onto $\mathbb H^3\smallsetminus\operatorname{int}\mathcal K_0$, and for $r\le r_1$ the metric $g$ is the hyperbolic metric in these coordinates. So gluing $\mathcal K_0$ along $r=0$ gives a $C^\infty$ manifold $M\cong\R^3$. It is complete, since $r$ is the distance to $\mathcal K_0$.

\emph{Curvature.} By the Codazzi equation $(\nabla^0_UB_0)V=(\nabla^0_VB_0)U$ the operator $J_r$ is Codazzi for $I_0$, so the Levi-Civita connection $\nabla^r$ of $g_r=I_0(J_r\cdot,J_r\cdot)$ is $J_r^{-1}\nabla^0J_r$. The level sets $\{r=\mathrm{const}\}$ have shape operator $W=J^{-1}J'$. Three consequences follow, with $\kappa$ an eigenvalue of $B_0$.
\begin{itemize}
\item The radial curvature operator $U\mapsto R(U,\partial_r)\partial_r=-J''J^{-1}U$ has the eigenvalues
\[
-\frac{\phi'(\cosh\phi+\kappa\sinh\phi)}{a+b\kappa}\le0.
\]
\item The Codazzi defect of the level sets vanishes:
\[
(\nabla^r_UW)V-(\nabla^r_VW)U=(ab'-a'b)J^{-2}\bigl((\nabla^0_UB_0)V-(\nabla^0_VB_0)U\bigr)=0,
\]
so $R(U,V)\partial_r$ has no component along the level sets.
\item By the Gauss equation and $K_{I_0}=\det B_0-1$, the tangential sectional curvature is
\[
\frac{K_{I_0}-\det J'}{\det J}=\frac{\det B_0-1-\det(\sinh\phi+\cosh\phi\,B_0)}{\det J}=-\frac{\det(\cosh\phi+\sinh\phi\,B_0)}{\det J}<0.
\]
\end{itemize}
The curvature operator is therefore diagonal in the frame $e_1\wedge e_2,\ e_1\wedge\partial_r,\ e_2\wedge\partial_r$, where $e_1,e_2$ are $g_r$-orthonormal eigenvectors of $B_0$, with nonpositive entries, and $M$ is a Hadamard manifold.

\emph{Asymptotic cone.} For $r\ge r_2$ we have $J_r=rA+C_0$ with $A=\sinh\tau+\cosh\tau B_0$ positive definite and $C_0$ commuting with $A$, so $(r-c)A\le J_r\le(r+c)A$ for a constant $c$, and $(r-c)^2\,\mathrm{III}\le g_r\le(r+c)^2\,\mathrm{III}$. On $\{r\ge r_*\}$ with $r_*\ge\max(r_2,2c)$ the metric $g$ is $(1\pm c/r_*)^2$-bi-Lipschitz to the cone metric $dr^2+r^2\,\mathrm{III}$, and $\{r\le r_*\}$ has bounded diameter. Taking $r_*=\sqrt\lambda$ gives the convergence.
\end{proof}
\begin{lemma}\label{lem:conelimit}
If compact CAT(1) spaces $S_n$ converge to a compact CAT(1) space $S$ in the Gromov--Hausdorff sense for the metrics $\bar d$, then $\delta(C(S))\le\liminf\delta(C(S_n))$. If $\delta(C(S))=0$, then $S$ is D-trivial.
\end{lemma}
\begin{proof}
Since $|d_C((t,\sigma),(s,\tau))^2-d_C((t,\sigma'),(s,\tau'))^2|=2ts|\cos\bar d(\sigma,\tau)-\cos\bar d(\sigma',\tau')|$ for the cone metric $d_C$, the pointed cones $(C(S_n),o)$ converge to $(C(S),o)$. The cones are proper CAT(0) spaces~\cite[Theorem~II.3.14]{BH}, and~\ref{F:ultra} gives the first claim. For the second, let $w$ be balanced on $S$. By~\cite[Lemma~3.2]{Toyoda10} the apex is the barycentre of $\mu=\sum_jw_j\delta_{(1,\sigma_j)}$. A competitor $\varphi$ for $\delta(\mu)$ satisfies $|\varphi(1,\sigma_j)|=1$ and $|\varphi(1,\sigma_j)-\varphi(1,\sigma_k)|\le2\sin(\bar d(\sigma_j,\sigma_k)/2)$, that is, $\varphi$ is an admissible map, and $\delta(\mu)=D(w)$.
\end{proof}
\begin{lemma}\label{lem:systole}
Let $\mathrm{sys}(d_n)$ be the length of a shortest closed geodesic of the metric $d_n$ of~\ref{F:CHRT}. Then $\liminf_n\mathrm{sys}(d_n)\ge2\pi$.
\end{lemma}
\begin{proof}
Suppose that $\mathrm{sys}(d_n)\le2\pi-\theta$ for some $\theta>0$ and infinitely many $n$. Then the injectivity radius of $d_n$ is less than $\pi$, while conjugate points along $d_n$-geodesics occur only at distance at least $\pi$ because the curvature is at most $1$. By Klingenberg's lemma~\cite[Lemma~5.6]{CE75} there is a closed geodesic $\gamma_n$ of length $\ell_n=2\,\mathrm{inj}(d_n)\le2\pi-\theta$ that is the union of two minimising geodesics between two points. In particular $\gamma_n$ is simple, so it bounds two discs, and by Gauss--Bonnet the integral of the curvature over each of them is $2\pi$. As the curvature is at most $1$, each disc has $d_n$-area at least $2\pi$.

Geodesic arcs of length at most $\mathrm{inj}(d_n)$ are minimising, so the loops $\hat\gamma_n(u)=\gamma_n(\ell_nu)$, $u\in\R/\Z$, satisfy $d_n(\hat\gamma_n(u),\hat\gamma_n(v))=\ell_n|u-v|$ whenever $|u-v|\le1/2$. Pass to a subsequence along which $\ell_n\to\ell\le2\pi-\theta$ and $\hat\gamma_n$ converges uniformly to a loop $\hat\gamma$. Since $d_n\to d$ uniformly, $d(\hat\gamma(u),\hat\gamma(v))=\ell|u-v|$ whenever $|u-v|\le1/2$. If $\ell>0$, then $\hat\gamma|_{[0,1/2]}$ and $\hat\gamma|_{[1/2,1]}$ are distinct geodesics of length $\ell/2<\pi$ with the same endpoints, which is impossible in the CAT(1) space $(S^2,d)$. So $\hat\gamma$ is constant, equal to some $z$. For small $s>0$ the closed ball $\bar B_s=\bar B(z,s)$ is convex, hence contractible, so $S^2\smallsetminus\bar B_s$ is connected by Alexander duality; and $|\bar B_s|_d\to0$ as $s\to0$, since $(S^2,d)$ has finite area~\cite[Theorem~1.5]{CHRT25}. For large $n$ we have $\gamma_n\subset\bar B_s$, so the complementary disc of $\gamma_n$ that misses $S^2\smallsetminus\bar B_s$ lies in $\bar B_s$. Then $2\pi\le\limsup_n|\bar B_s|_{d_n}\le|\bar B_s|_d$ by the area inequality of~\cite[Proposition~A.1]{PaperH}, which is false for small $s$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:spheres}]
First let $h$ be a $C^\infty$ metric on $S^2$ with curvature less than $1$ all of whose closed geodesics are longer than $2\pi$. By~\ref{F:Schlenker}, $h$ is the third fundamental form of $\partial\mathcal K$ for a convex body $\mathcal K$ as in Proposition~\ref{prop:filling}, up to a diffeomorphism. The resulting Hadamard manifold $M$ has $\delta(M)=0$~\cite{IN05}, and $\delta$ is invariant under rescaling, so~\ref{F:ultra} gives $\delta(C(S^2,d_h))=0$.

For a general CAT(1) $2$-sphere $S$, take $d_n$ as in~\ref{F:CHRT}. By Lemma~\ref{lem:systole} the numbers $R_n=(1+1/n)\max(1,2\pi/\mathrm{sys}(d_n))$ tend to $1$, and $R_nd_n$ has curvature at most $R_n^{-2}<1$ and closed geodesics longer than $2\pi$. By the first step, $C(S^2,R_nd_n)$ is an asymptotic cone of a Hadamard manifold. Hence it is CAT(0), so $(S^2,R_nd_n)$ is CAT(1)~\cite[Theorem~II.3.14]{BH}, and $\delta(C(S^2,R_nd_n))=0$. Since $(S^2,R_nd_n)\to S$ in the Gromov--Hausdorff sense, Lemma~\ref{lem:conelimit} finishes the proof.
\end{proof}

Some $2$-dimensional spaces of directions that are not spheres reduce to Theorem~\ref{thm:spheres}.

\begin{theorem}\label{thm:planar}
Let $\Sigma$ be a piecewise spherical complex of dimension at most~$2$ with finitely many cells, which is CAT(1) and embeds topologically in $S^2$. Then $\Sigma$ is D-trivial.
\end{theorem}

\begin{corollary}\label{cor:planar}
Every Hadamard space $X$ all of whose spaces of directions are CAT(1) $2$-spheres or complexes as in Theorem~\ref{thm:planar} satisfies $\delta(X)=0$. Examples are CAT(0) piecewise Euclidean $3$-manifolds with boundary and with finitely many shapes, and locally finite $2$-dimensional CAT(0) piecewise Euclidean complexes with finitely many shapes all of whose vertex links are planar.
\end{corollary}

\begin{proof}
As for Corollary~\ref{cor:spheres}. In the $2$-dimensional case the spaces of directions are the vertex links, the suspensions of finite sets at interior points of edges, and circles of length $2\pi$ at interior points of faces; all of them are planar.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:planar}]
\emph{Transfer.} Suppose $\Sigma\subset\hat S$ with $\bar d_{\hat S}=\bar d_\Sigma$ on $\Sigma$, and every $v\in\hat S$ has a point $\varpi(v)\in\Sigma$ with $\bar d(\varpi(v),\sigma)\le\bar d(v,\sigma)$ for all $\sigma\in\Sigma$. Then $B_w(v)\le B_w(\varpi(v))$, so a balanced $w$ on $\Sigma$ is balanced on $\hat S$. The admissibility conditions are the same in both spaces, so D-triviality of $\hat S$ implies that of $\Sigma$.

If $\Sigma$ is disconnected, join its components by finitely many pairwise disjoint arcs of length $2\pi$ in $S^2$ that meet $\Sigma$ only at their endpoints and form a tree. The resulting complex is connected, planar and CAT(1), it induces $\bar d_\Sigma$ on $\Sigma$, and sending each point of an added arc to its nearer endpoint is a map $\varpi$ as above. So we may assume that $\Sigma$ is connected. We construct a CAT(1) $2$-sphere $\hat S\supset\Sigma$ as above; Theorem~\ref{thm:spheres} then applies.

\emph{Construction.} Fix an embedding $\Sigma\subset S^2$; it is tame by the Schoenflies theorem. The complementary regions $U_1,\dots,U_m$ are open discs, and the boundary of $U_i$ is traced by a closed edge path $\gamma_i$ in $\Sigma$ of length $\ell_i$. At each vertex visit of $\gamma_i$ let $\beta\ge0$ be the angle of $\Sigma$ between the incoming and the outgoing edge on the side away from $U_i$: the sum of the angles at the vertex of the faces between them, which is $0$ at the end of an edge that bounds no face, and $\pi$ if the two edges lie in different components of the link. Fix $T\ge\pi$. The collar $A_i$ is built from two kinds of piece:
\begin{itemize}
\item over each edge of $\gamma_i$, a flat rectangle $[0,\ell_e]\times[0,T]$;
\item at each visit with $\beta<\pi$, a flat circular sector of angle $\pi-\beta$ and radius $T$.
\end{itemize}
These pieces are glued in cyclic order along their sides of length $T$, as in the Euclidean exterior of a polygon. Gluing $A_i$ to $\Sigma$ along $\gamma_i$ makes every boundary point of $\Sigma$ an interior point. The outer boundary $O_i$ of $A_i$ has geodesic curvature $0$ on rectangles and $1/T$ on sector arcs, seen from $A_i$. Glue to $O_i$ the ball $Q_i$ of radius $r_c\in(\pi/2,\pi)$ about one apex of the spherical suspension of a circle of length $|O_i|/\sin r_c$; its metric is $dy^2+(\sin y/\sin r_c)^2du^2$, where $y\in[0,r_c]$ is the distance to the apex and $u$ is arc length on $O_i$. Its boundary has geodesic curvature $\cot r_c<0$, seen from $Q_i$. Choose $\cot r_c\le-1/T$ and $|O_i|\ge2\pi\sin r_c$. Then $\hat S=\Sigma\cup\bigcup_i(A_i\cup Q_i)$ is homeomorphic to $S^2$.

\emph{$\hat S$ is CAT(1).} The pieces have curvature at most $1$. Along every seam the two geodesic curvatures have sum at most $0$, so no positive curvature is concentrated there. Every link is a circle of length at least $2\pi$: at a visit with $\beta<\pi$ the angles add up to $\beta+\pi/2+(\pi-\beta)+\pi/2$, each visit contributes at least $\pi$, and the apex of $Q_i$ has angle $|O_i|/\sin r_c\ge2\pi$. Hence $\hat S$ is locally CAT(1) by the Gluing Theorem of Burago and Buyalo~\cite{BB99}, and it is CAT(1) if every closed geodesic $\zeta$ has length $L\ge2\pi$~\cite[\S3]{Bowditch95}. Let $t$ be the distance to $\gamma_i$ on $A_i$; it is $C^1$ across the sides of length $T$ and convex along geodesics in $A_i$, strictly in sectors. A geodesic can run along $O_i$ only on rectangles, where both geodesic curvatures of the seam are nonpositive, and it leaves such a segment only at an end, tangentially into $Q_i$.
\begin{itemize}
\item If $\zeta\subset\Sigma$, then $L\ge2\pi$ because $\Sigma$ is CAT(1).
\item If $\zeta$ meets $\Sigma$ and the interior of some $A_i$, it crosses $A_i$ twice between $t=0$ and $t=T$, so $L\ge2T$.
\item If $\zeta\subset A_i\smallsetminus\gamma_i$, then $t$ is constant on $\zeta$. So $\zeta$ is a parallel of $\gamma_i$, possibly $O_i$, and avoids the sectors. Hence there are no sectors, and $\gamma_i$ is a closed local geodesic of $\Sigma$ of length $\ell_i=L\ge2\pi$.
\item If $\zeta\subset Q_i$ contains no segment of $O_i$, it is a closed local geodesic of the spherical suspension of a circle of length $|O_i|/\sin r_c\ge2\pi$, which is CAT(1).
\item Otherwise $\zeta$ avoids $\Sigma$ and contains an arc in $Q_i$ that meets $O_i$ only at its ends. Along a geodesic in $Q_i$, $\chi=\cos y$ satisfies $\chi''+\chi=0$. Such an arc starts and ends at $\chi=\cos r_c<0$, so it has length at least $2r_c>\pi$, and $L>2\pi$ if there are two arcs. With one arc, developing it on $S^2$ shows that its length is $2\pi-2\arctan(\tan(\pi-r_c)\sin\alpha)$, where $\alpha\in[0,\pi/2]$ is the angle at which it meets $O_i$; this is $2\pi$ if $\alpha=0$. If $\alpha>0$, the rest of $\zeta$ is a chord in $A_i$ from the end of the arc to its start. Write points of $A_i\smallsetminus\gamma_i$ as $(u,t)$ with $u$ the foot point on $O_i$. Then $u$ is strictly monotone along the chord, so in the universal cover of $A_i\smallsetminus\gamma_i$ the chord and the arc of $O_i$ that it sweeps bound a flat disc with angles $\alpha$ at both ends. Gauss--Bonnet on this disc, together with the radius $T$ of the sector arcs, shows that the chord has length at least $2T\sin\alpha$. So $L\ge2\pi+2\sin\alpha\,(T-\tan(\pi-r_c))\ge2\pi$.
\end{itemize}

\emph{Transfer conditions.} The foot-point map $A_i\to\gamma_i$, given by $(s,t)\mapsto s$ on rectangles and constant on sectors, is $1$-Lipschitz onto $\gamma_i$ with its arc length. A path between points of $\Sigma$ that enters $A_i$ and leaves without reaching $Q_i$ can therefore be replaced by a path in $\Sigma$ that is no longer. A path through $Q_i$ has length at least $2T\ge2\pi$. So $\bar d_{\hat S}=\bar d_\Sigma$ on $\Sigma$. For $\varpi$, use the foot point on $A_i$ and any point on $Q_i$, which lies at distance at least $\pi$ from $\Sigma$.
\end{proof}
\begin{corollary}\label{cor:singlecone} Let $S$ be a CAT(1) $2$-sphere all of whose closed geodesics (closed curves that are locally length-minimizing) are longer than $2\pi$. Then $C(S)$ is the asymptotic cone of a single Hadamard $3$-manifold, namely of a smooth convex spacelike hypersurface of Minkowski space. \end{corollary}
\begin{proof} By~\cite[Theorem~A]{PaperH}, $S$ is the dual metric of a compact convex body in $\mathbb H^3$, and~\cite[Corollary~D]{PaperH} gives the hypersurface. \end{proof}
For such $S$, Corollary~\ref{cor:singlecone}, \cite{IN05} and~\ref{F:ultra} give $\delta(C(S))=0$ directly, without the limit over the metrics $R_nd_n$ in the proof of Theorem~\ref{thm:spheres}; the smoothing of $S$ enters instead through the proof of~\cite[Theorem~A]{PaperH}. A general CAT(1) $2$-sphere $S$ is the limit, for the metrics $\bar d$, of the spheres $\lambda S=(S^2,\lambda d)$ as $\lambda\downarrow1$; these are CAT(1), and their closed geodesics have length at least $2\pi\lambda>2\pi$, so Lemma~\ref{lem:conelimit} gives Theorem~\ref{thm:spheres} again.
\begin{corollary}\label{cor:A2} Let $\Gamma$ act properly and cocompactly by automorphisms on a thick Euclidean building of type $\tilde A_2$, or more generally on a connected, locally finite, finite-dimensional simplicial complex with the standard weights $m$ (every maximal simplex has weight~$1$) whose vertex links are connected and satisfy $\mu_1>1/2$, where $\mu_1$ is the first nonzero eigenvalue of the Laplacian of the link weighted by $m$ as in~\cite{IN05}, that is, of $f\mapsto f(y)-\sum_zm(x,y,z)f(z)/m(x,y)$ on the vertices $y$ of the link of the vertex~$x$, the sum running over the neighbours $z$ of $y$ in the link; for a $2$-dimensional complex in which every edge lies in a triangle, this is the normalised Laplacian of the link graph. Then every isometric action of $\Gamma$ on a Hadamard space $X$ as in Corollary~\ref{cor:spheres} or Corollary~\ref{cor:planar} has a fixed point. \end{corollary}
\begin{proof} By these corollaries $\delta(X)=0$, so every tangent cone of $X$ has $\delta=0$~\cite[Proposition~A.3]{Toyoda16} (numbering of arXiv:1102.0729v4). In both cases the action is cofinite with finite stabilisers, a building with such an action is locally finite, and $\Gamma$ is finitely generated. The fixed-point theorem of Izeki and Nayatani for such targets~\cite{IN05} (Theorem~5.4 in the numbering of arXiv:math/0410019) then applies. The links of a thick $\tilde A_2$ building of order $q\ge2$ are incidence graphs of projective planes of order $q$, and the standard weights give each vertex of a link weight $q+1$ and each edge weight~$1$. The incidence matrix $N$ of a projective plane of order $q$ satisfies $NN^{\top}=qI+J$, so the eigenvalues of the adjacency matrix of the link are $\pm(q+1)$ and $\pm\sqrt q$, and $\mu_1=1-\sqrt q/(q+1)>1/2$; for $q$ prime this is~\cite[Example~1]{IN05}. \end{proof}
\begin{remark}[sources]\label{rem:spheres}
Lemma~\ref{lem:tcred} combines~\cite[Lemma~6.2]{IN05} with the reduction in~\cite[Proposition~4.4]{Toyoda10}. Proposition~\ref{prop:filling} is the new ingredient, and we have not found it in the literature: it makes the metrics of~\ref{F:Schlenker} into bases of asymptotic cones of Hadamard manifolds, to which~\cite{IN05} and~\ref{F:ultra} apply. Lemma~\ref{lem:systole} is needed because~\cite{CHRT25} does not control closed geodesics. The slope calculus of Kapovich, Leeb and Millson~\cite[\S2.2 and Lemma~3.4]{KLM09} gives a direct proof that the Tits boundary $\partial_TM$ of a Hadamard manifold $M$ is D-trivial: if $w$ is balanced, then $f=\sum_jw_jb_{\sigma_j}$, where $b_\sigma$ is the Busemann function, has nonnegative asymptotic slopes, hence points $p$ with $|\nabla f(p)|=|\sum_jw_ju_p(\sigma_j)|$ arbitrarily small, where $u_p(\sigma)$ is the direction of the ray from $p$ to $\sigma$. Their lemma is stated for smooth functions; Busemann functions on Hadamard manifolds are $C^2$~\cite{HIH77}, which suffices for its proof. The maps $u_p$ are admissible because the Tits angle is the supremum of the angles at points; the same argument gives $D(w)\le(\sup B_w)_+^2$ for every $w$. Labeni~\cite[Conjecture~1.2.5 and \S4.2.4]{Labeni20} proposed to realise CAT(1) metrics on $S^2$ whose closed geodesics are longer than $2\pi$ as convex surfaces in de Sitter space, with a sketch of proof by polyhedral approximation. This is proved in~\cite{PaperH}, together with the higher-genus cases of Labeni's conjecture for curvature at most~$1$ (the case of curvature at most $-1$ is~\cite{Labeni22}); Corollary~\ref{cor:singlecone} is a consequence. Izeki and Nayatani proved Corollary~\ref{cor:A2} for Hadamard spaces whose tangent cones are closed convex cones in Hilbert spaces, for $\R$-trees and for their products~\cite{IN05} (Corollary~5.6 in the numbering of arXiv:math/0410019). Every group in Corollary~\ref{cor:A2} has property (T), by~\cite{IN05} applied to Hilbert spaces, so for finite-dimensional CAT(0) cube complexes, such as CAT(0) cubical $3$-manifolds, the conclusion of Corollary~\ref{cor:A2} also follows from~\cite{NR97}. If the spaces of Corollary~\ref{cor:spheres} were limits of Riemannian Hadamard manifolds, $\delta(X)=0$ would also follow from~\ref{F:ultra}; we do not know such an approximation in dimension~$3$.
\end{remark}

\section{Coarse embeddings of arithmetic expanders in positive characteristic}\label{sec:coarse}

High-girth expanders embed bi-Lipschitzly into Euclidean cones over the graphs (Remark~\ref{rem:sharp}), so they do not answer Question~19 of~\cite{EMN19}. In this section we show that the orbit maps of Section~\ref{sec:targets}, which witness the failure of Poincar\'e inequalities on average, are coarse embeddings. This covers congruence quotients of all finitely generated $S$-arithmetic groups in positive characteristic, including non-uniform lattices such as $\SL_3(\F_q[t])$ (see~\S\ref{subsec:shiftflag}).

\subsection{Setting}
Let $K,q,g,S,D_S,d_S,O_S$ be as in Theorem~\ref{thm:allff}. Let $\mathbf G\subseteq\SL_M$ be a linear algebraic $K$-group, cut out by polynomials $P_1,\dots,P_t$ with coefficients in $L(c_1D_S)$, that is, $\mathbf G(K)=\{x\in\SL_M(K):P_i(x)=0\text{ for all }i\}$. Let $\Gamma=\mathbf G(K)\cap\SL_M(O_S)$, and assume that it is generated by a finite symmetric set $\Sigma$. (In positive characteristic $\Gamma$ need not be finitely generated; for instance $\SL_2(\F_q[t])$ is not.) Let $A\ge1$ be such that the entries of all elements of $\Sigma$ lie in $L(AD_S)$, and let $e=\max(M,\max_i\deg P_i)$. For a nonzero ideal $\mathfrak a\subseteq O_S$ of degree $D=\dim_{\F_q}O_S/\mathfrak a$, let $G_{\mathfrak a}$ be the image of $\Gamma$ in $\SL_M(O_S/\mathfrak a)$, with the word metric $d_\Sigma$ of the image of $\Sigma$. Put $\ell=\lfloor(D-1)/d_S\rfloor$, let $P_a\subseteq O_S/\mathfrak a$ be the image of $L(aD_S)$, and let $x_{\mathfrak a}$ be the level point of the filtration $F_a=P_a^M$, $0\le a\le\ell$, $F_{\ell+1}=(O_S/\mathfrak a)^M$, in $\V_{\mathfrak a}=\V((O_S/\mathfrak a)^M)$, an $\F_q$-vector building of rank $MD-1$. As in the proof of Theorem~\ref{thm:allff}, reduction is injective on $L(aD_S)$ when $ad_S<D$, in particular for $a\le\ell$.

\begin{theorem}\label{thm:coarse}
There is a nondecreasing $\omega\colon[0,\infty)\to[0,\infty)$ with $\omega(s)\to\infty$, depending on $(K,S,\mathbf G,\Sigma)$ but not on $\mathfrak a$, such that the orbit maps $\phi_{\mathfrak a}(g)=g\,x_{\mathfrak a}$ satisfy
\[
\omega(d_\Sigma(g,h))\le(MD)^{-1/2}\,d(\phi_{\mathfrak a}(g),\phi_{\mathfrak a}(h))\le A\,d_\Sigma(g,h)\qquad(g,h\in G_{\mathfrak a})
\]
for every nonzero ideal $\mathfrak a$. Consequently, the box space $\bigsqcup_{\mathfrak a}\Cay(G_{\mathfrak a},\Sigma)$, over all nonzero ideals or any subfamily, coarsely embeds into a Hadamard space.
\end{theorem}

For $\kappa\in\GL_M(O_S/\mathfrak a)$ let $\nu(\kappa)$ be the least $a\le\ell$ such that all entries of $\kappa$ lie in $P_a$, and $\nu(\kappa)=\ell+1$ if there is none. Put $c_0=2g+1$.

\begin{lemma}\label{lem:degree}
Assume $\ell\ge4c_0$, and let $\kappa\in\GL_M(O_S/\mathfrak a)$ with $L=\nu(\kappa)\ge1$.
\begin{enumerate}[label=(\roman*)]
\item If $L\le\ell/6$, then $d(x_{\mathfrak a},\kappa x_{\mathfrak a})^2\ge(\ell-3L-c_0+2)L(L+1)\ge\ell L^2/4$.
\item If $L>\ell/6$, then $d(x_{\mathfrak a},\kappa x_{\mathfrak a})^2\ge\ell^2/36$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $x=x_{\mathfrak a}$ and let $\varrho$ denote reduction modulo $\mathfrak a$. For $v\in S$ and $c\ge c_0$ there is $h\in L(cv)$ with pole order exactly $c$ at $v$: since $(c-1)\deg v>2g-2$, the Riemann--Roch theorem gives $\dim L(cv)-\dim L((c-1)v)=\deg v\ge1$.

(i) Choose an entry $\kappa_{ij}\in P_L\setminus P_{L-1}$. Its lift $f\in L(LD_S)$ is unique, and $f\notin L((L-1)D_S)$, so $f$ has pole order exactly $L$ at some $v_0\in S$. Fix $b$ with $L+c_0-1\le b\le\ell-2L$ and $a$ with $b\le a\le b+L-1$. For each $c\in[a-L+1,b]$, so $c\ge c_0$, choose $h_c\in L(cv_0)\subseteq L(bD_S)$ with pole order exactly $c$ at $v_0$. The vectors $\kappa(\varrho(h_c)e_j)\in\kappa F_b$ have $i$-th coordinate $\varrho(fh_c)$. We claim that these $b-a+L$ vectors are linearly independent modulo $F_a$. Otherwise some nontrivial combination $u=f\sum_c\lambda_ch_c$ has $\varrho(u)\in P_a$, say $\varrho(u)=\varrho(w)$ with $w\in L(aD_S)$. The pole order of $u$ at $v_0$ is $L+\max\{c:\lambda_c\ne0\}\ge a+1$. But $u-w\in L((L+b)D_S)\cap\mathfrak a=0$, because $(L+b)d_S\le\ell d_S<D$; so $u=w\in L(aD_S)$, a contradiction. Since $a\ge b$, the $(a,b)$-term of Lemma~\ref{lem:dist}(ii) is $\dim\kappa F_b-\dim(F_a\cap\kappa F_b)\ge b-a+L$. Summing over $a\in[b,b+L-1]$ gives $L(L+1)/2$ for each of the $\ell-3L-c_0+2$ values of $b$. All these $a$ are at most $\ell$, so Lemma~\ref{lem:dist}(ii) yields the first inequality, and $L\le\ell/6$, $c_0\le\ell/4$ give the second.

(ii) Let $m=\min(L,\ell+1)$, so $m>\ell/6$. Some entry $\kappa_{ij}$ is not in $P_{L-1}$, hence not in $P_a$ for $a\le m-1$. The constant vector $e_j$ lies in $F_0\subseteq F_b$, and $\kappa e_j\notin F_a$. So every pair $0\le b\le a\le m-1$ contributes at least $1$ to the sum in Lemma~\ref{lem:dist}(ii), and $d(x,\kappa x)^2\ge m(m+1)>\ell^2/36$.
\end{proof}

The proof uses only the invertibility of $\kappa$, so Lemma~\ref{lem:degree} holds for all $\kappa\in\GL_M(O_S/\mathfrak a)$.

\begin{lemma}\label{lem:lift}
Let $\kappa\in G_{\mathfrak a}$ with $\nu(\kappa)\le L$, and suppose $(c_1+eL)d_S<D$. Then the entrywise lift $\tilde\kappa\in M_M(L(LD_S))$ of $\kappa$ lies in $\Gamma$. Hence $d_\Sigma(1,\kappa)\le F(L):=\max\{d_\Sigma(1,\gamma):\gamma\in\Gamma\cap M_M(L(LD_S))\}$, a maximum over a finite set.
\end{lemma}

\begin{proof}
Let $\gamma\in\Gamma$ reduce to $\kappa$. Then $\det\tilde\kappa-1\in L(MLD_S)$ and $\det\tilde\kappa\equiv\det\gamma=1\bmod\mathfrak a$; and $P_i(\tilde\kappa)\in L((c_1+L\deg P_i)D_S)$ with $P_i(\tilde\kappa)\equiv P_i(\gamma)=0\bmod\mathfrak a$. All these Riemann--Roch spaces meet $\mathfrak a$ trivially, by the degree bound. So $\det\tilde\kappa=1$ and $P_i(\tilde\kappa)=0$, that is, $\tilde\kappa\in\mathbf G(K)\cap\SL_M(O_S)=\Gamma$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:coarse}]
\emph{Upper bound.} Every $s\in\Sigma$ satisfies $sF_a\subseteq F_{\min(a+A,\ell+1)}$, and so does $s^{-1}\in\Sigma$. By Lemma~\ref{lem:shift}, $d(x_{\mathfrak a},sx_{\mathfrak a})^2\le A^2MD$, and the triangle inequality gives the upper bound.

\emph{Lower bound.} Let $\kappa=g^{-1}h$ and $\delta=(MD)^{-1/2}d(x_{\mathfrak a},\kappa x_{\mathfrak a})$. Note $D\le(\ell+1)d_S\le2\ell d_S$ for $\ell\ge1$. Let $\ell_1\ge\max(4c_0,c_1,1)$ be such that $c_1+e\sqrt\ell/3\le\ell$ for $\ell\ge\ell_1$, and assume $\ell\ge\ell_1$.

If $\delta^2<\ell/(72Md_S)$, then $d(x_{\mathfrak a},\kappa x_{\mathfrak a})^2<\ell^2/36$, so $\nu(\kappa)\le\ell/6$ by Lemma~\ref{lem:degree}(ii). If $\nu(\kappa)\ge1$, Lemma~\ref{lem:degree}(i) gives $\ell\nu(\kappa)^2/4\le2\ell d_SM\delta^2$, so $\nu(\kappa)\le\sqrt{8Md_S}\,\delta<\sqrt\ell/3$. In either case $(c_1+e\nu(\kappa))d_S\le\ell d_S<D$, and Lemma~\ref{lem:lift} yields $d_\Sigma(g,h)\le F(\sqrt{8Md_S}\,\delta)$, with $F$ extended to real arguments as a nondecreasing function.

If $\delta^2\ge\ell/(72Md_S)$, then $D\le(\ell+1)d_S\le72Md_S^2\delta^2+d_S$, and $d_\Sigma(g,h)\le\eta(72Md_S^2\delta^2+d_S)$, where $\eta(t)$ is the largest diameter of a graph $\Cay(G_{\mathfrak b},\Sigma)$ with $\deg\mathfrak b\le t$; it is finite because $O_S$ has finitely many ideals of each degree.

Let $H_0$ be the largest diameter of the finitely many $\Cay(G_{\mathfrak a},\Sigma)$ with $\ell<\ell_1$, and $\Psi(\delta)=\max(F(\sqrt{8Md_S}\,\delta),\eta(72Md_S^2\delta^2+d_S),H_0)$. Then $d_\Sigma(g,h)\le\Psi(\delta)$ for all $\mathfrak a$, and $\omega(s)=\inf\{t\ge0:\Psi(t)\ge s\}$ satisfies $\omega(d_\Sigma(g,h))\le\delta$ and $\omega(s)\to\infty$, since $\Psi$ is finite.

\emph{Box space.} Enumerate the ideals as $\mathfrak a_1,\mathfrak a_2,\dots$, with degrees $D_n$, and let
\[
Z=\R\times\Bigl(\prod\nolimits_n\bigl(\V_{\mathfrak a_n},(MD_n)^{-1/2}d,x_{\mathfrak a_n}\bigr)\Bigr)_{\ell_2},
\]
a Hadamard space~\cite[Proposition~6.4]{EMN25}. Send $g\in G_{\mathfrak a_n}$ to the point with first coordinate $n^2$, the point $\phi_{\mathfrak a_n}(g)$ in the $n$-th factor and the base points in the other factors. Inside each component the estimates above hold uniformly. Points in different components $n\ne m$ are at distance at least $|n^2-m^2|$, and at most $|n^2-m^2|$ plus $A$ times the sum of the two diameters. Since the components are finite and the distances between them tend to infinity in any box-space metric, this map is a coarse embedding.
\end{proof}

\begin{remark}[scope]\label{rem:scope}
(i) The proof uses that $\Gamma$ is the full group $\mathbf G(K)\cap\SL_M(O_S)$, because Lemma~\ref{lem:lift} lifts into it. For principal congruence subgroups $\Gamma(\mathfrak b)$ with a finite generating set $\Sigma_1$, the quotient $\Gamma(\mathfrak b)/(\Gamma(\mathfrak b)\cap\Gamma(\mathfrak a))$ is a subgroup of $G_{\mathrm{lcm}(\mathfrak a,\mathfrak b)}$, and the same proof applies to $\phi_{\mathrm{lcm}(\mathfrak a,\mathfrak b)}$: the lift of Lemma~\ref{lem:lift} is congruent to $1$ modulo $\mathfrak b$, so it lies in $\Gamma(\mathfrak b)$. The level cannot in general be replaced by $\mathfrak a$: for $\Gamma_1=\Gamma(t)\subseteq\SL_3(\F_q[t])$ and irreducible $f\ne t$, the maps $\phi_{(f)}$ are not uniformly coarse on the images $\Gamma_1/(\Gamma_1\cap\Gamma(f))$. Indeed, the image of $\Gamma_1$ modulo $f$ contains $e_{12}(1)$, which fixes $x_{(f)}$. Every lift of $e_{12}(1)$ to $\Gamma_1$ has $(1,2)$-entry $h$ with $h\equiv0\bmod t$ and $h\equiv1\bmod f$, so $\deg h\ge\deg f$. The word metric of $\Gamma_1$ dominates, up to constants, the distance in the Bruhat--Tits building of $\SL_3(\F_q((1/t)))$, so the word length of $e_{12}(1)$ in $\Gamma_1/(\Gamma_1\cap\Gamma(f))$, with respect to the image of a fixed finite generating set of $\Gamma_1$, tends to infinity with $\deg f$.

(ii) The theorem covers every $\mathbf G$, isotropic or not, so cocompact and non-uniform lattices are treated alike. For $\mathbf G=\SL_n$, $n\ge3$, every subgroup of finite index in $\SL_n(O_S)$ contains a principal congruence subgroup, by the solution of the congruence subgroup problem~\cite{BMS67}. Hence every finite quotient of $\SL_n(O_S)$ is a quotient of some $G_{\mathfrak a}$.
\end{remark}

\begin{corollary}\label{cor:dls}
Let $q$ be a prime power, $f_D\in\F_q[t]$ irreducible of degree $D$, and $S_D$ the image of $\{e_{ij}(c)^{\pm1},e_{ij}(t)^{\pm1}:c\in\F_q^\times\}$ in $G_D=\SL_3(\F_q[t]/(f_D))$. The box space $\bigsqcup_D\Cay(G_D,S_D)$, a family of super-expanders~\cite[Theorem~1.4]{dlS19}, \cite{Lafforgue08}, coarsely embeds into a Hadamard space. Moreover, for the orbit maps of Theorem~\ref{thm:coarse} one can take $\omega(s)\ge c\sqrt s-C'$ for constants $c>0$ and $C'\ge0$, and this is optimal for these maps.
\end{corollary}

\begin{proof}
Here $K=\F_q(t)$, $S=\{\infty\}$, $O_S=\F_q[t]$, $\mathbf G=\SL_3$, and $\Sigma$ generates $\SL_3(\F_q[t])$, since commutators produce $e_{ij}(ct^m)$ by induction on $m$; so Theorem~\ref{thm:coarse} applies. For the rate, the function $F$ of Lemma~\ref{lem:lift} satisfies $F(L)=O(L+1)$, because the word metric of $\SL_3(\F_q[t])$ is bounded by a multiple of the distance in the Bruhat--Tits building of $\SL_3(\F_q((1/t)))$ plus a constant~\cite[Theorem~A]{LMR00}, and that distance is $O(L+1)$ for matrices with entries of degree at most $L$. Moreover $\eta(u)=O(u+1)$, because the family is an expander family. Hence $\Psi(\delta)\le B(1+\delta^2)$ for a constant $B>0$, and $\omega(s)\ge B^{-1/2}\sqrt s-1$, since $\Psi(t)\ge s$ implies $(t+1)^2\ge1+t^2\ge s/B$. For optimality, let $\kappa=\operatorname{diag}(t,t^{-1},1)\in G_D$. A word of length $w<D-1$ in $S_D$ evaluated in $\SL_3(\F_q[t])$ has entries of degree at most $w<D$, and these are not reduced modulo $f_D$, while $t^{-1}\bmod f_D$ has degree $D-1$; so $d_{S_D}(1,\kappa)\ge D-1$. On the other hand, index the filtration by the polynomials of degree less than $a$ instead of at most $a$. This changes every level by $1$, so the level point $x$ is the same. A direct computation from Lemma~\ref{lem:dist}(ii) gives $d(x,\kappa x)^2=2D(D-1)$. Hence $(3D)^{-1/2}d(x,\kappa x)\asymp\sqrt D\asymp d_{S_D}(1,\kappa)^{1/2}$.
\end{proof}

In Corollary~\ref{cor:dls}, $\SL_3(\F_q[t])$ is a non-uniform lattice in $\SL_3(\F_q((1/t)))$. Lafforgue's argument~\cite[\S5]{Lafforgue08} applies to every lattice of $\SL_3$ over a non-archimedean local field, cocompact or not. Every congruence kernel of $\SL_3(\F_q[t])$ contains nontrivial unipotent elements of order $p=\operatorname{char}\F_q$; for the girth of its congruence quotients, see~\S\ref{subsec:shiftflag}.

\begin{remark}[random Cayley graphs]\label{rem:random}
Fix $n\ge2$ and $k\ge2$, and let $g_1,\dots,g_k\in\SL_n(\F_p)$ be uniform and independent. With probability tending to $1$ as $p\to\infty$, the graph $\Cay(\SL_n(\F_p),\{g_i^{\pm1}\})$ has girth at least $c\log p$ and is an expander~\cite[Theorems~1.2 and~8.3]{BGGT15}, hence has diameter at most $C\log p$, with $c,C>0$ depending on $n$ and $k$. The girth bound is~\cite[Theorem~4]{GHSSV09}, which is stated for the simple groups $\PSL_n(\F_p)$. It transfers to $\SL_n(\F_p)$, because the images of the $g_i$ in $\PSL_n(\F_p)$ are uniform and independent, and a relation among the $g_i$ in $\SL_n(\F_p)$ maps to a relation among their images, so the girth can only increase. By the cone construction of Remark~\ref{rem:sharp}~\cite[Lemma~3.9]{MN15}, such graphs embed into a Hadamard space with distortion bounded in terms of $n$ and $k$.
\end{remark}

None of these families answers that question. The natural candidates that remain include the congruence quotients $\SL_3(\Z/p\Z)$ (see~\S\ref{subsec:dichotomy}), the box spaces of the group $\Gb$ of Theorem~\ref{thm:A}, to which Corollary~\ref{cor:C} applies, and quotients of $\EL_3$ over noncommutative rings, such as the family of Corollary~\ref{cor:ur2}.
\section{Open problems}\label{sec:open}

\begin{enumerate}[leftmargin=*]
\item Does the group $\Gb$ of Theorem~\ref{thm:A} admit a metrically proper isometric action on some Hadamard space? By Corollary~\ref{cor:C}, a negative answer would give box spaces that do not coarsely embed into any CAT(0) space, answering Question~19 of~\cite{EMN19}. By Theorem~\ref{thm:A}, any such action is on a space of infinite geometric dimension. The same question is open for every residually finite torsion group with property~(T).
\item Do the finite quotients of $\Gb$ admit uniformly coarse embeddings, not necessarily equivariant, into Hadamard spaces of bounded geometric dimension? Theorem~\ref{thm:B} excludes equivariant ones. The usual passage from maps to actions goes through $L^2(Q,Y)$, as explained after Corollary~\ref{cor:C}; the class of spaces of geometric dimension at most $n$ is closed under ultralimits but not under $\ell^2$-products.
\item Question~4.17 of~\cite{EMN25}: does a Hadamard expander exist? Is $\Cay(\SL_3(\F_p),\{e_{ij}(\pm1)\})$, $p\to\infty$, an expander with respect to all vector buildings of positive characteristic (see~\S\ref{subsec:dichotomy})? By Theorem~\ref{thm:bridge}(b), a positive answer implies that the irreducible representations of these groups over fields of positive characteristic are uniform dimension expanders with respect to the elementary generators.
\item Is there a family of asymptotically good codes $V_n^\perp$ with $\gamma_{\Had}(\F_2^n/V_n)=O(1)$ (see the end of~\S\ref{subsec:qcubes})?
\item Is there a counterexample to Question~4.10 of~\cite{EMN25} with bounded geometry, or one that is a Riemannian manifold, or one that embeds into both classes as a convex subset?
\item Does Theorem~\ref{thm:F} extend to exponents $p<1$ for an individual CAT(0) space?
\item Is there, for every $\eta>0$, a constant $c(\eta)<1$ such that $\delta(X)\le c(\eta)$ for every Hadamard space $X$ satisfying the $\eta$-tripod inequality~\eqref{eq:tripod}? Theorem~\ref{thm:tripodfree}(b) gives $c(\eta)=(1-\eta/4)^2$ when $\gdim X\le3$. The same proof works in dimension~$4$ if every $2$-dimensional CAT(1) space that, together with its iterated spaces of directions, satisfies $(H_\varepsilon)$ is D-trivial.
\item Is every compact CAT(1) space of geometric dimension at most~$2$ that satisfies $(H_\varepsilon)$ D-trivial? A positive answer would give $\delta(X)=0$ for every Hadamard space $X$ with $\gdim X\le3$ that satisfies the $\eta$-tripod inequality and has compact spaces of directions, by Lemmas~\ref{lem:Heps} and~\ref{lem:tcred}. Theorems~\ref{thm:spheres} and~\ref{thm:planar} cover CAT(1) $2$-spheres and finite planar piecewise spherical complexes. The simplest open case is a thin M\"obius band whose core is a closed geodesic of length in $[2\pi,3\pi)$.
\item Which CAT(1) metrics on $S^{n-1}$, $n\ge4$, are D-trivial? By Remark~\ref{rem:spheres}, those that are Tits boundaries of Hadamard $n$-manifolds are.
\end{enumerate}

\appendix
\section{Formalisation in Lean}\label{app:lean}
\newcommand{\LeanRepoURL}{\url{https://github.com/tejasvi/kazhdan-cat0-lean}}\newcommand{\LeanZenodoDOI}{\href{https://doi.org/10.5281/zenodo.24797908}{\nolinkurl{doi:10.5281/zenodo.24797908}}}%
Most results of this paper are formalised in Lean~4. The code is available at \LeanRepoURL{} and is archived on Zenodo, \LeanZenodoDOI. The file \texttt{FORMALIZATION.md} there gives the key from the paper's numbering to the Lean statements with the status of each, the statement counts, the named hypotheses with their sources, the encoding choices, and the differences of proof from the text.

The formalisation covers the auxiliary results of Section~\ref{sec:prelim}; the fixed-point results of Section~\ref{sec:fixed}, among them Theorems~\ref{thm:A} and~\ref{thm:B}, Corollary~\ref{cor:C} and the results of Section~\ref{subsec:fp} from Theorem~\ref{thm:Aprime} to Corollary~\ref{cor:BCprime}; the vector buildings of Section~\ref{sec:vb}, including the Hadamard property of $\V(V)$; Theorem~\ref{thm:F} and most of Theorem~\ref{thm:D}; most results of Section~\ref{sec:targets}; and Theorem~\ref{thm:coarse} with its corollaries. The results of Section~\ref{subsec:fp} are proved relative to the inputs~\ref{S:basis}--\ref{S:kernel}, to Lemmas~\ref{lem:STV} and~\ref{lem:helly}, and, for property~(T) of $\Delta_2$, to the passage of property~(T) to subgroups of finite index~\cite[Theorem~1.7.1]{BHV08}. Corollary~\ref{cor:BCprime} also uses the bound on the geometric dimension of ultralimits~\cite[Lemma~11.1]{Lytchak05}, the theorem of Mimura and Sako~\cite{MS19} and the passage from property~(T) to expanders~\cite[Proposition~3.3.1]{Lubotzky94}. The parts not formalised, among them Theorem~\ref{thm:E}, Theorems~\ref{thm:dichotomy}(a) and~\ref{thm:boundedrank}, Proposition~\ref{prop:telescopic}, Sections~\ref{subsec:tripodfree} and~\ref{subsec:spheres}, Remark~\ref{rem:allprimes} and the claims made in remarks, are listed in \texttt{FORMALIZATION.md}.

\emph{Inputs and axioms.} Each published theorem used as an input, and each result of the preprints~\cite{OpenAIper,OpenAIrf} used in Section~\ref{subsec:fp}, enters as a named hypothesis: a Lean proposition, stated in the form in which the paper uses it, whose documentation cites its source. Results that use a hypothesis take it as an explicit argument, and none is an axiom. The Lean code does not construct the algebra of~\cite{OpenAIper,OpenAIrf}; its existence is itself a named hypothesis. For every proved statement, Lean's axiom check reports only the three standard axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}, and the code contains no \texttt{sorry}.

\section*{Acknowledgements}
Generative AI tools were used to write code, run analyses and draft text; the author directed the work and takes full responsibility for its content.

\bibliographystyle{amsplain}
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}